\documentclass[10pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{geometry}
\usepackage{amsmath,amssymb,amsthm,graphicx,booktabs,xcolor,array,siunitx,microtype}
\usepackage[font=small,labelfont=bf,labelsep=period,skip=7pt]{caption}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{ink}{HTML}{1A1A1A}
\definecolor{ink2}{HTML}{5C5C5C}
\definecolor{hair}{HTML}{CFCFCF}
\definecolor{cblue}{HTML}{257DE0}
\definecolor{corange}{HTML}{F47230}
\definecolor{caqua}{HTML}{00A383}
\definecolor{cgold}{HTML}{B07A00}
\usepackage[colorlinks=true,linkcolor=cblue!65!black,citecolor=cblue!65!black,urlcolor=cblue!65!black]{hyperref}
\tikzset{
  >={Stealth[length=4.5pt,width=3.6pt]},
  axis/.style={ink2,line width=0.5pt,->},
  guide/.style={hair,line width=0.5pt},
  curve/.style={line width=1.1pt,line cap=round},
  lab/.style={font=\footnotesize,text=ink,inner sep=1.5pt},
  note/.style={font=\footnotesize,text=ink2,inner sep=1.5pt},
  dot/.style={circle,fill=#1,draw=white,line width=0.5pt,inner sep=1.5pt},
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cV}{\mathcal{V}}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\tE}{\widetilde{E}}
\newcommand{\tF}{\widetilde{F}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Otil}{\widetilde{O}}
\newcommand{\Bc}{\overline{B}}
\newcommand{\Q}{\mathsf{Q}}
\newcommand{\Bf}{\mathsf{B}}
\newcounter{algoline}
\newenvironment{algolines}{\setcounter{algoline}{0}\begin{list}{\stepcounter{algoline}\small\arabic{algoline}:}{%
\setlength{\leftmargin}{2.2em}\setlength{\labelwidth}{1.6em}\setlength{\labelsep}{0.6em}%
\setlength{\itemsep}{1pt}\setlength{\parsep}{0pt}\setlength{\topsep}{2pt}\setlength{\partopsep}{0pt}}}{\end{list}}
\newenvironment{algobody}{\begin{list}{\stepcounter{algoline}\small\arabic{algoline}:}{%
\setlength{\leftmargin}{1.5em}\setlength{\labelwidth}{1.6em}\setlength{\labelsep}{2.1em}%
\setlength{\itemsep}{1pt}\setlength{\parsep}{0pt}\setlength{\topsep}{1pt}\setlength{\partopsep}{0pt}}}{\end{list}}
\newcommand{\algocomment}[1]{{\unskip\nobreak\hfill\penalty50\hskip1em\hbox{}\nobreak\hfill\emph{(#1)}}}

\title{Monotone Complementarity in Matrix Multiplication Time:\\[2pt]
\Large Long-Step Interior-Point Methods Beyond Linear Programming}
\author{Xiaoyu Li\thanks{xiaoyulics@gmail.com}}
\date{December 31, 2026}

\begin{document}
\maketitle

\begin{abstract}
We show that monotone linear complementarity problems, and with them convex quadratic programs, can be
solved in matrix multiplication time. For linear programs with $n$ variables, two independent recent
works, by Jiang, Kyng and Z\"ocklein and by Song, showed that logarithmically many matrix inversions and
$\Otil(n^2)$ further time per inversion suffice. Their interior-point methods take \emph{long steps}: a
step decreases the parameter of the central path by a constant factor, and it solves a nonlinear
fixed-point equation in place of a Newton step. The equation is derived from an orthogonality that only
linear programs have, it is written in the scaling of the current iterate, and the methods start from a
feasible point of an auxiliary program.

We show that the equation needs only monotonicity, and that its scaling, the \emph{frame}, is a free
parameter. A frame is a prediction of the point that a step aims at, and the cost of the step is the
error of the prediction, not the length of the step. Three results follow.
(i)~From the infeasible point $x=s=\rho_0\one$, a monotone linear complementarity problem is solved to
relative accuracy $\varepsilon$ in expected time
$O\big((n^{\omega+o(1)}+n^2\log n)\log(\gamma/\varepsilon)\big)$, where $\gamma\ge1$ is the factor by
which $\rho_0$ underestimates a solution. A convex quadratic program with a given bound on one optimal
solution is solved in expected time $O\big((n^{\omega+o(1)}+n^2\log n)\log(n/\varepsilon)\big)$, with the
guarantees that are known for linear programs.
(ii)~From a frame that predicts a centre with average multiplicative error $R$, the point is
computed with $O(1+\log R)$ inversions, and $R$ need not be known.
(iii)~A jump of arbitrary ratio along the central path takes $O(\log(n\Gamma))$ inversions. Here $\Gamma$
depends only on the two ends of the jump, and it is $O(1)$ when in every coordinate one of the two
variables shrinks by at most a constant factor; the algorithm is not told which one.
In (ii) and (iii) the further time per inversion is $O(n^2\log n)$. As applications, regression and
classification with piecewise linear-quadratic losses, kernel support vector machines and, through a
polyhedral lift, logistic regression are solved by reduction to (i). Times are expected values in exact
real arithmetic, and the fixed-point solver of Song is used as a black box.
\end{abstract}

\newpage
{\small\setcounter{tocdepth}{2}\tableofcontents}

\newpage

\section{Introduction}

This paper shows that monotone linear complementarity problems, and with them convex quadratic programs,
can be solved to high accuracy in matrix multiplication time: with a logarithmic number of matrix
inversions and nearly quadratic further time per inversion. For linear programs this was shown late in
2026 in two independent works, by Jiang, Kyng and Z\"ocklein \cite{JKZ26} and by Song \cite{Song26}.
Their interior-point methods take \emph{long steps}, each of which costs one matrix inversion and nearly
quadratic further time.

We show that the long step does not belong to linear programming. It needs only monotonicity. It does
not need a feasible starting point. And the number of inversions needed to cross a piece of the central
path depends on how predictable the far end of the piece is, and not on its length. All three facts come
from one observation about the equation that a long step solves. As a consequence, standard problems of
regression and classification are solved in the same time.

The introduction is organized as follows. \autoref{sec:problem} states the problem and
the measure of time. \autoref{sec:background} recalls interior-point methods and derives the long step.
\autoref{sec:questions} names three restrictions of the long step, and \autoref{sec:idea} explains the
observation that removes them. \autoref{sec:results} and \autoref{sec:results2} state the results, and
\autoref{sec:org} describes the organization of the paper.

\subsection{The problem}\label{sec:problem}

A \emph{linear program} (LP) in standard form is
\[
\min\{c^\top x:\ Ax=b,\ x\ge0\},\qquad A\in\R^{m\times n}.
\]
By LP duality, a feasible point $x$ is optimal if and only if there are $y\in\R^m$ and $s\in\R^n$ with
\begin{equation}\label{eq:kkt}
Ax=b,\qquad s=c-A^\top y,\qquad x,s\ge0,\qquad x_is_i=0\ \text{ for all }i.
\end{equation}
The first two conditions are linear. The last one is \emph{complementarity}: in every coordinate, the
variable $x_i$ or its dual slack $s_i$ is zero. Two larger classes of problems have conditions of the same
shape.
\begin{itemize}
\item A \emph{convex quadratic program} (QP) is $\min\{\tfrac12x^\top Gx+c^\top x:\ Ax=b,\ x\ge0\}$ with a
positive semidefinite matrix $G$. Its optimality conditions are \eqref{eq:kkt} with $s=Gx+c-A^\top y$.
\item A \emph{monotone linear complementarity problem} (LCP) asks for $x,s\ge0$ with $s=Mx+q$ and
$x_is_i=0$ for all $i$, where $M\in\R^{n\times n}$ satisfies $M+M^\top\succeq0$ and need not be symmetric
\cite{CPS92,KMNY91}. Convex QPs with inequality constraints, and saddle-point problems for
convex--concave quadratic functions over the nonnegative orthant, have optimality conditions of this
form.
\end{itemize}
In all three cases the linear conditions have the following property, and it is the only property that
this paper uses.

\begin{definition}[Monotone complementarity problem]\label{def:problem}
A \emph{monotone affine relation} is a set $\cL=\{(x,s)\in\R^n\times\R^n:\ Ex+Fs=e\}$, where
$E,F\in\R^{n\times n}$ and $e\in\R^n$ are such that
\[
Eu+Fv=0\quad\text{implies}\quad\ip uv\ge0.
\]
The \emph{monotone complementarity problem} for $\cL$ is to find a point $(x,s)\in\cL$ with $x,s\ge0$ and
$x_is_i=0$ for all $i$. Such a point is called a \emph{solution}.
\end{definition}

The pairs $(u,v)$ with $Eu+Fv=0$ are the directions in which a point of $\cL$ can move. For the LCP we
take $E=-M$, $F=I$, $e=q$; then $v=Mu$ and $\ip uv=u^\top Mu\ge0$. For the QP we eliminate $y$ from
\eqref{eq:kkt} (\autoref{sec:cases}); the directions have $Au=0$ and $v-Gu\in\im A^\top$, so
$\ip uv=u^\top Gu\ge0$. For LP, $G=0$ and $\ip uv=0$: the directions of $x$ and the directions of $s$ are
orthogonal. This orthogonality is special to LP, and it will matter below.

\paragraph{Why these problems.} There are three reasons to want long steps beyond LP.

\emph{Much of convex optimization is not linear.} An objective with curvature, or a model with two
sides, does not have the LP form. Convex QPs are the standard form of problems with a quadratic loss or a
quadratic risk. Examples are the training of a support vector machine \cite{CV95}, where
$G_{ij}=y_iy_jk(z_i,z_j)$ is built from the kernel values of $n$ training points; the choice of a
portfolio of minimal variance for a given return \cite{Markowitz52}, where $G$ is a covariance matrix;
least squares with sign or box constraints; and the problem that a linear model predictive controller
solves at every sampling instant \cite{OSQP}; \autoref{sec:erm} gives the bounds that follow for
problems of this kind. Monotone LCPs contain all convex QPs, and also problems
that are not the optimality conditions of a minimization problem, because $M$ is not symmetric. A saddle
point of a convex--concave quadratic function over the nonnegative orthant is an LCP with
\[
M=\begin{pmatrix}G_1&B^\top\\-B&G_2\end{pmatrix},\qquad G_1,G_2\succeq0,
\]
and the primal--dual pair of an LP is the case $G_1=0$, $G_2=0$, in which $M$ is skew-symmetric. Equilibrium
models with affine monotone costs have the same form. Frictionless contact problems in mechanics are LCPs
as they stand: $x$ is the contact force, $s$ is the gap, $M$ is a compliance matrix, and complementarity
says that a force acts only where the gap is closed \cite[Chapter~1]{CPS92}.

\emph{The instances are often dense.} A kernel matrix, a covariance matrix and a compliance matrix have
$n^2$ nonzero entries in general. For such an input, $\Otil(n^2)$ further time per inversion is nearly
linear in the size of the input, and the inversions are the only cost that remains. The short-step bounds
for these problems have further terms such as $n^{2.5-\alpha/2}$ and $n^{2+1/6}$, where $\alpha$ is the
dual exponent of matrix multiplication (\autoref{sec:related}); the long-step bounds have the single term
$n^\omega$.

\emph{The monotone LCP is the test of what a technique for LP uses.} The complexity theory of
path-following methods has been extended from LP to monotone LCPs each time, for short steps
\cite{KMY89,KMNY91} and for infeasible starts \cite{Zhang94,Guler95}. A technique extends when it rests on
monotonicity, and it does not when it rests on linear algebra that only LP has. For the long step of
\cite{JKZ26,Song26} this was not clear, as \autoref{sec:questions} explains.

Our results are bounds on the number of arithmetic operations. \autoref{sec:exp} checks them
numerically.

\paragraph{What it means to solve the problem.} Our algorithms compute with real numbers and do not
return exact solutions. They start from the point $x=s=\rho_0\one$, where the scale $\rho_0>0$ is chosen
by the user. This point is in general not on the relation: it has a residual $r^0=\rho_0(E+F)\one-e$, and
its products sum to $n\rho_0^2$. For a given $\varepsilon$, the algorithms return positive vectors $x,s$
with
\[
\norm{Ex+Fs-e}\le\varepsilon\norm{r^0}\qquad\text{and}\qquad\ip xs\le\varepsilon\,n\rho_0^2 ,
\]
so both the residual and the sum of the products are smaller than at the start by the factor
$\varepsilon$. This is the usual measure of accuracy for interior-point methods with an infeasible start
\cite{KMM93,Wright97}. For a convex QP such a pair gives a point with small infeasibility
$\norm{Ax-b}_1$ and small objective error, with explicit bounds (\autoref{cor:qp},
\autoref{thm:primal}).

\paragraph{How we measure time.} We count arithmetic operations on real numbers, as
\cite{JKZ26,Song26} do. An $n\times n$ matrix is inverted in time $n^{\omega+o(1)}$, where $\omega=9/4$ is the
exponent of matrix multiplication \cite{OpenAI26ub,OpenAI26eq}, and no faster method is known even for one
dense system of $n$ linear equations. We therefore state a running time as a number of \emph{inversions} and a
\emph{further time per inversion}. An inversion is the inversion of one $n\times n$ matrix together with
$O(1)$ products of such matrices. An algorithm runs in \emph{matrix multiplication time} if its number of
inversions is logarithmic in the required accuracy and its further time per inversion is $\Otil(n^2)$;
its total time is then $n^{\omega+o(1)}$ times that logarithm. We write all bounds with $\omega$; the
proofs do not use its value.

Throughout the paper we assume $n\ge257$. The number comes from the accuracy of the fixed-point solver
(\autoref{lem:stab}). For smaller $n$ the same proofs apply if the solver is always called in a dimension
of at least $257$, and the running times then have $257$ in place of $n$.

\subsection{Background: short steps and long steps}\label{sec:background}

\paragraph{The central path.} Interior-point methods replace the condition $x_is_i=0$ by $x_is_i=\tau$,
with a parameter $\tau>0$. If $\cL$ contains a point with $x,s>0$, then for every $\tau>0$ exactly one
point of $\cL$ has $x,s>0$ and $x_is_i=\tau$ for all $i$ (\autoref{lem:exist}). We call it the
\emph{$\tau$-centre}. The centres form the \emph{central path}. As $\tau\to0$ the path stays bounded, and
its limit points are solutions \cite{KMNY91,Guler93}. A path-following method starts near the centre for some large parameter.
It then moves repeatedly from a point near the $\tau$-centre to a point near the $\rho\tau$-centre, where
$\rho<1$ is the \emph{ratio} of the step. To decrease $\tau$ by a factor $\theta$ it takes
$\log(1/\theta)/\log(1/\rho)$ steps.

\paragraph{Short steps.} In the classical methods a step is one Newton step for the system $Ex+Fs=e$,
$x_is_i=\rho\tau$. The best bounds for such steps need $\rho=1-\Theta(1/\sqrt n)$
\cite{Renegar88,KMY89}, so accuracy $\varepsilon$ takes on the order of $\sqrt n\log(1/\varepsilon)$
steps, and each step solves a system of linear equations. Much work after \cite{Karmarkar84,Vaidya89} has
made the steps cheap, by maintaining an approximate inverse from one step to the next. For LP this led to
the time $O^*(n^\omega+n^{2.5-\alpha/2}+n^{2+1/6})$ of \cite{CLS21,vdB20}, where $\alpha$ is the dual
exponent of matrix multiplication; \cite{JSWZ21} improves the last term to $n^{2+1/18}$, and
\cite{LSZ19} extends the bound to a class of problems that contains convex QP. With the known values of
$\omega$ and $\alpha$ these times are $O^*(n^\omega)$. The number of steps is still of order $\sqrt n$.

\paragraph{Long steps.} Jiang, Kyng and Z\"ocklein \cite{JKZ26} and Song \cite{Song26} take steps of
constant ratio ($\rho\approx0.909$ and $\rho=0.95$), so $O(\log(1/\varepsilon))$ steps suffice. One
Newton step cannot make such a step. In its place, the next centre is computed to high accuracy from its
nonlinear equations, written in the following form. We derive this form here, because it is the object
of this paper. Let $(x,s)$ be the $\tau$-centre of an LP, and let $(x',s')$ be the unknown
$\rho\tau$-centre. Measure the new point in units of the old one (all operations on vectors are
entrywise):
\[
\xi=\frac{x'}{x},\qquad\sigma=\frac{x\,s'}{\rho\tau},\qquad\text{so that }\xi_i\sigma_i=1\text{ for all }i.
\]
A positive pair of numbers with product $1$ is determined by its difference: if $a=\xi-\sigma$, then
$\xi+\sigma=\sqrt{a^2+4}$. So the single vector $a\in\R^n$ determines the new centre. The linear
conditions say that $x'-x\in\ker A$ and $s'-s\in\im A^\top$. In the scaled variables, $\xi-\one$ lies in
the subspace $\ker(AX)$ and $\sigma-\one/\rho$ lies in its orthogonal complement $\im(XA^\top)$, where
$X=\diag(x)$. Let $Q$ and $P$ be the orthogonal projections onto these two subspaces. Then $P(\xi-\one)=0$
and $Q(\sigma-\one/\rho)=0$, and substituting $\xi=\tfrac12(\sqrt{a^2+4}+a)$,
$\sigma=\tfrac12(\sqrt{a^2+4}-a)$ gives
\begin{equation}\label{eq:jkz}
a = H f(a) + h, \qquad f(t)=\sqrt{t^2+4}-2 \ \text{ coordinatewise},
\end{equation}
with $H=Q-P$ and $h=-2(1/\rho-1)\,Q\one$. The matrix $H$ is a reflection: it is symmetric and orthogonal. It is available after one inversion (of
$AX^2A^\top$). Both papers solve \eqref{eq:jkz} by a randomized coordinate method in $\Otil(n^2)$ expected
time. The method needs a solution that is not too large, $\norm a_1=O(n)$; for a step of constant ratio
this follows from a stability property of the central path. For a larger solution the solver can still
be used, and its time grows quadratically with $\norm a_1$ (\autoref{lem:adaptive}). In total, an LP is
solved to accuracy $\varepsilon$ with a number of inversions that is logarithmic in $n/\varepsilon$ (in
\cite{Song26}, also in the size of the numbers) and $\Otil(n^2)$ further time per inversion;
\autoref{sec:related} quotes the exact statements.

The two works are independent of each other. In
\cite{Song26} the function is $\sqrt{t^2+\gamma_1^2}-\gamma_1$ with a parameter $\gamma_1\ge2$, which is
the same equation after scaling $a$ by $\gamma_1/2$. We follow the notation of \cite{JKZ26} and use the
solver of \cite{Song26}, which has one logarithmic factor where that of \cite{JKZ26} has four.
\autoref{sec:jkz} and \autoref{sec:song} compare our results with the two papers in detail.

\subsection{Three restrictions}\label{sec:questions}

The derivation of \eqref{eq:jkz} makes three choices. Each of them restricts the method.

\begin{enumerate}
\item \emph{Only LP.} The derivation uses that $\ker(AX)$ and $\im(XA^\top)$ are orthogonal complements,
which makes $H$ a reflection. For convex QPs and monotone LCPs the directions of $x$ and of $s$ are not
orthogonal. Does a long step exist for them? The bounds that we know for these problems are those of the
short-step methods, with their additive terms (\autoref{sec:related}).
\item \emph{Only from a centre.} A step starts at a centre. Both papers obtain the first centre from an
auxiliary LP of larger dimension, which is built from a bound on the solutions. In practice
interior-point methods start from an infeasible point such as $x=s=\rho_0\one$
\cite{Mehrotra92,KMM93,Wright97}. Can long steps start there, and what happens if $\rho_0$ is too small?
\item \emph{Only a constant ratio.} Why not $\rho=n^{-10}$ in one step? The solution of \eqref{eq:jkz}
can have $\norm a_1$ of order $n/\rho$ (\autoref{rem:tight}), and the solver pays for $\norm a_1$
quadratically. But on many pieces of a central path every coordinate $x_i$ either stays within a constant
factor or shrinks in proportion to $\tau$: this is so on the polarized segments of \cite{ADLNV22} and at
the end of the path, near a strictly complementary solution. The far end of such a piece is predictable.
Can a step use this?
\end{enumerate}

This paper answers the three questions. The answers come from asking what equation \eqref{eq:jkz} is.

\subsection{The observation: a fixed point, written in a free frame}\label{sec:idea}

\paragraph{What the equation is.}
A centre is a point that lies on two sets: the relation $\cL$ (feasibility) and the set $\{x_is_i=\tau\}$
(centrality). Both sets are monotone, and there is a classical way to intersect two monotone sets.
The condition $x_is_i=\tau$, $x,s>0$, says that $(x,-s)$ lies on the graph of the maximal monotone operator
$\partial(-\tau\sum_i\log x_i)$, and $\cL$ is monotone by assumption. Minty's parametrization
\cite{Minty62} describes the graph of a maximal monotone operator by one variable and turns the operator
into a nonexpansive map, its reflected resolvent. In these coordinates the centre is a fixed point
of the composition of two reflected resolvents, a Peaceman--Rachford operator \cite{PR55,LM79}: the map
$a\mapsto\sqrt{a^2+4}$, which is the reflected proximal map of $-\log$, followed by the Cayley transform
$g\mapsto Cg+h_0$ of $\cL$ (\autoref{fig:minty}). Equation \eqref{eq:jkz} is this fixed point, written in
the scaling of the current iterate. The matrix $C$ is nonexpansive for every monotone $\cL$, and it is
orthogonal exactly when $\ip uv=0$ on the directions of $\cL$. The solver of \cite{JKZ26} uses only
$\norm H_2\le1$ and an $\ell_1$ bound on the solution, and the solver of \cite{Song26} is stated for
matrices that need not be symmetric; so both apply to all monotone relations. This answers the first
question. For optimization problems, the description of centres as roots of one residual in Minty
coordinates, in an arbitrary metric, is due to Pereira and Goulart \cite{PG26}; our contribution is what
can be proved with it.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.45cm,y=1.45cm]
\begin{scope}
  \draw[axis] (0,0) -- (3.3,0) node[lab,below left]{$\xi$};
  \draw[axis] (0,0) -- (0,3.05) node[lab,below left]{$\sigma$};
  \draw[curve,corange] plot[domain=0.345:3.15,samples=60] (\x,{1/\x});
  \draw[curve,cblue] (0,0.2) -- (3.15,1.775);
  \node[dot=ink] at (1.228,0.814) {};
  \node[lab,anchor=west] at (0.58,2.25) {$\xi\sigma=1$};
  \node[lab,anchor=south east] at (3.15,1.86) {relation $\mathcal L$};
  \node[lab,anchor=north] at (1.228,0.66) {centre};
\end{scope}
\draw[->,ink2,line width=0.6pt] (3.75,1.5) -- (4.75,1.5);
\node[note,anchor=south] at (4.25,1.56) {$a=\xi-\sigma$};
\node[note,anchor=north] at (4.25,1.44) {$g=\xi+\sigma$};
\begin{scope}[xshift=10.25cm,x=1.0cm,y=0.9cm]
  \fill[hair!38] (0.414,2.042) -- (2.05,3.68) -- (-1.22,3.68) -- cycle;
  \fill[hair!38] (0.414,2.042) -- (-1.63,0) -- (2.46,0) -- cycle;
  \draw[axis] (-2.85,0) -- (3.0,0) node[lab,below left]{$a$};
  \draw[axis] (0,0) -- (0,4.05) node[lab,below left]{$g$};
  \draw[curve,corange] plot[domain=-2.6:2.6,samples=60] (\x,{sqrt(\x*\x+4)});
  \draw[curve,cblue] plot[domain=0.12:3.68,samples=2] ({(\x-0.2)/3-0.2},\x);
  \node[dot=ink] at (0.414,2.042) {};
  \node[lab,anchor=south west] at (-2.8,3.4) {$g=\sqrt{a^2+4}$};
  \node[lab,anchor=west] at (1.1,3.3) {$a=Cg+h_0$};
  \node[lab,anchor=north west] at (0.62,1.72) {fixed point};
\end{scope}
\end{tikzpicture}
\caption{The equation in one coordinate. Left: a centre is the intersection of the hyperbola
$\xi\sigma=1$ (centrality) with a monotone affine relation (feasibility). Right: in Minty's coordinates
$a=\xi-\sigma$, $g=\xi+\sigma$ both sets are graphs. The hyperbola is the graph of
$a\mapsto\sqrt{a^2+4}$, the reflected proximal map of $-\log$. The relation is the graph of its Cayley
transform $g\mapsto Cg+h_0$, an affine map that is nonexpansive: its graph stays inside the shaded cone
$|\Delta a|\le|\Delta g|$. The centre is the fixed point of their composition,
$a=C\sqrt{a^2+4}+h_0$, which is equation \eqref{eq:jkz}.}\label{fig:minty}
\end{figure}

\paragraph{The frame is free.}
In the derivation of \eqref{eq:jkz} the new point is measured in units of the old one: $\xi=x'/x$. Replace
$x$ by an arbitrary positive vector $d$, a \emph{frame}, so that $\xi=x'/d$ and $\sigma=ds'/(\rho\tau)$.
The equation keeps its form, with another matrix and another vector, and its solution is
$a_i=x'_i/d_i-d_i/x'_i$, where $x'$ is the target centre (\autoref{thm:frame}). If $d=x'$ then $a=0$. So
the frame is a guess of the target, and the size of the solution is the error of the guess
(\autoref{fig:frames-concept}). We call
\[
R_d=\frac1n\sum_{i=1}^n\Big(\frac{x'_i}{d_i}+\frac{d_i}{x'_i}\Big)\ \ge2
\]
the \emph{frame error}; $\norm a_1/n\le R_d\le2+\norm a_1/n$. Because the solver pays for $\norm a_1$, the
cost of a step is the cost of the frame error. The ratio $\rho$ of the step enters only through the
quality of the guess. This answers the other two questions. For an infeasible start, the point
$x=s=\rho_0\one$ is exactly central for a shifted relation, a shift of the relation changes only the
vector $h$, and a constant frame predicts the target well enough (\autoref{thm:main}). For a long jump,
the frame that equals $x$ on the coordinates that stay and $\rho x$ on the coordinates that shrink has
small error, and one probe finds out which coordinate is of which kind (\autoref{thm:jump}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.0cm,y=0.64cm]
\foreach \xs/\ttl/\expr/\ytrue/\side in {0/{a coordinate that stays}/{-0.45*(1-exp(-1.5*\x))}/-0.449/below,
                                  7.3/{a coordinate that shrinks}/{-\x+0.45*(1-exp(-1.5*\x))}/-3.551/above} {
\begin{scope}[xshift=\xs cm]
  \node[lab,anchor=south west,font=\small] at (0,1.45) {\ttl};
  \draw[guide] (4,0.4) -- (4,-4.9);
  \draw[axis] (0,-4.9) -- (5.0,-4.9);
  \draw[axis] (0,-4.9) -- (0,1.0);
  \node[note,anchor=south west] at (0.08,0.5) {$\log x_i$};
  \node[note,anchor=north] at (0,-5.0) {now};
  \node[note,anchor=north] at (4,-5.0) {target};
  \node[note,anchor=north west] at (4.45,-5.0) {$\log\frac1\tau$};
  \draw[curve,cblue,dash pattern=on 3pt off 2pt]   (0,0) -- node[lab,sloped,above,pos=0.62]{frame $x$} (4,0);
  \draw[curve,corange,dash pattern=on 3pt off 2pt] (0,0) -- node[lab,sloped,\side,pos=0.62]{frame $\sqrt\rho\,x$} (4,-2);
  \draw[curve,cgold,dash pattern=on 3pt off 2pt]   (0,0) -- node[lab,sloped,below,pos=0.62]{frame $\rho x$} (4,-4);
  \draw[curve,ink] plot[domain=0:4,samples=50] (\x,{\expr});
  \node[dot=ink] at (0,0) {};
  \node[dot=ink] at (4,\ytrue) {};
  \draw[<->,ink2,line width=0.5pt] (4.28,\ytrue) -- (4.28,-2);
  \node[note,anchor=west] at (4.36,{(\ytrue-2)/2}) {$\log\dfrac{x'_i}{d_i}$};
\end{scope}}
\end{tikzpicture}
\caption{Frames are predictions. The solid curve is the central path of one coordinate in logarithmic
scale, from the current parameter to the target. The dashed lines are the predictions of the target made
by three frames: the current point $x$ (as in \cite{JKZ26,Song26}), $\sqrt\rho\,x$, and $\rho x$. The solution of
the frame equation is $a_i=2\sinh\log(x'_i/d_i)$, so the cost of a step is governed by the gap at the
target (marked for the frame $\sqrt\rho\,x$), not by the length of the step. No frame of the form $c\,x$
is good for both kinds of coordinates (\autoref{rem:tight}). A frame that uses $x$ for the first kind and
$\rho x$ for the second is good for both, and \autoref{thm:jump} finds it without being told which
coordinate is of which kind.}\label{fig:frames-concept}
\end{figure}

\subsection{Main results}\label{sec:results}

\autoref{tab:overview} lists the results of the paper. Recall that $n\ge257$ throughout. All times are
expected values in the real-arithmetic model of \cite{JKZ26,Song26}, and so are the numbers of inversions
where they depend on a quantity that is not given. We denote a monotone complementarity problem
(\autoref{def:problem}) by its data $(E,F,e)$. In the literature this form is the horizontal LCP
\cite{Zhang94,Guler95}.

\begin{table}[t]
\caption{The results at a glance. ``Size'' is the order of the matrices that are inverted, ``inversions''
their expected number up to a constant factor, and ``time'' the further expected time per inversion up to
a logarithmic factor. $R_d$ is the frame error, $\gamma$ the factor by which $\rho_0$ underestimates a
solution, and $\Gamma$ the quantity of \autoref{thm:jump}; none of them has to be known. In the three
rows on empirical risk minimization there are $m$ samples and $p$ features, $\delta$ is the accuracy, and
$\Lambda$ is polynomial in the data.}\label{tab:overview}
\centering\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}lllll@{}}
\toprule
 & problem & size & inversions & time\\
\midrule
\cite{JKZ26,Song26} & LP, one step of constant ratio & $n$ & $1$ & $n^2$\\
\addlinespace
\autoref{thm:main} & monotone complementarity, infeasible start & $n$ & $\log\frac\gamma\varepsilon$ & $n^2$\\
\autoref{prop:simple} & the same, simple schedule & $n$ & $\log\frac1\varepsilon$ & $\gamma^2n^2$\\
\autoref{thm:primal} & convex QP, bound on one optimal solution & $n$ & $\log\frac n\varepsilon$ & $n^2$\\
\addlinespace
\autoref{thm:plq} & six piecewise linear-quadratic losses & $m+p$ & $\log\frac{n\Lambda}\delta$ & $(m+p)^2$\\
\autoref{cor:svm} & kernel support vector machine & $m$ & $\log\frac m\varepsilon$ & $m^2$\\
\autoref{thm:logistic} & logistic regression & $p+m\log^2\frac m\delta$ & $\log\frac{n\Lambda}\delta$ & $(\text{size})^2$\\
\addlinespace
\autoref{thm:log}(a) & centre from any frame & $n$ & $1$ & $n^2R_d^2$\\
\autoref{thm:log}(b) & the same & $n$ & $1+\log R_d$ & $n^2$\\
\autoref{thm:jump} & jump from $\tau$ to $\rho\tau$, any $\rho$ & $n$ & $\log(n\Gamma)$ & $n^2$\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Monotone problems from an infeasible start.}
The first result answers the first two questions of \autoref{sec:questions}. The algorithm starts at the
point $x=s=\rho_0\one$ and decreases the residual and the products $x_is_i$ at the same rate.

\begin{theorem}[Monotone complementarity from an infeasible start]\label{thm:main}
Let $(E,F,e)$ be a monotone complementarity problem that has a solution $(x^*,s^*)$, and put
$\rho^*=\max\{\norm{x^*}_\infty,\norm{s^*}_\infty\}$. Let $\rho_0>0$ be arbitrary,
$\gamma=\max\{1,\rho^*/\rho_0\}$, and let $r^0=\rho_0(E+F)\one-e$ be the residual of the point
$x=s=\rho_0\one$. Given $(E,F,e)$, $\rho_0$ and $\varepsilon\in(0,\frac12]$, but neither $\rho^*$ nor
$\gamma$, one can compute $x,s>0$ with
\[
\norm{Ex+Fs-e}\le\varepsilon\norm{r^0}\ \text{ in every norm}\qquad\text{and}\qquad
\ip xs\le\varepsilon\,n\rho_0^2
\]
in expected time
\[
O\Big(\big(n^{\omega+o(1)}+n^2\log n\big)\,\log\frac\gamma\varepsilon\Big).
\]
More precisely, for every $\theta\in(0,1)$ one can compute $x,s>0$ with
\[
Ex+Fs-e=\theta\,r^0\qquad\text{and}\qquad
\Big|\frac{x_is_i}{\theta\rho_0^2}-1\Big|\le10^{-5}\ \text{ for all }i
\]
with an expected number $O(1+\log(1/\theta)+\log\gamma)$ of inversions and $O(n^2\log n)$ further
time per inversion; then $\ip xs\le1.01\,n\theta\rho_0^2$, and the first statement is the case
$\theta=\varepsilon/1.01$.
\end{theorem}

So monotone complementarity problems are solved in matrix multiplication time, as LPs are. The output is
valid whatever $\rho_0$ is, and an underestimate of the solution by a factor $\gamma$ costs
$O(\log\gamma)$ extra inversions. A simpler schedule, which follows the infeasible path in steps of ratio
$0.9$ with the current iterate as frame, pays for the underestimate in time: the further time per
inversion has a factor $\gamma^2$ (\autoref{prop:simple}). For a convex QP whose primal solution and
dual slacks are bounded by $\rho_0$, the theorem gives explicit bounds on the infeasibility and on the
objective error, and these need no bound on the multipliers of $Ax=b$ (\autoref{cor:qp}). A bound on the
dual slacks is not needed either.

\begin{theorem}[A primal bound suffices]\label{thm:primal}
Let $G\succeq0$, let $A\in\R^{m\times n}$ with $m\le n$ (of any rank), and consider
$\min\{q(x):Ax=b,\ x\ge0\}$ with $q(x)=\tfrac12x^\top Gx+c^\top x$. Let $R>0$ be given, and suppose that
the problem has an optimal solution $x^*$ with $\norm{x^*}_\infty\le R$; this is the case if the feasible
region is nonempty and contained in $[0,R]^n$. Let $\norm G_{\max}=\max_{i,j}|G_{ij}|$. For every $\varepsilon\in(0,1)$
one can compute $\hat x>0$ with
\[
q(\hat x)\le q(x^*)+\varepsilon\big(R\norm c_\infty+R^2\norm G_{\max}\big)\qquad\text{and}\qquad
\norm{A\hat x-b}_1\le\varepsilon\Big(R\sum_{i,j}|A_{ij}|+\norm b_1\Big)
\]
in expected time
\[
O\Big(\big(n^{\omega+o(1)}+n^2\log n\big)\,\log\frac n\varepsilon\Big).
\]
More precisely, the algorithm uses an expected number $O(\log(n/\varepsilon))$ of inversions of
$2n\times2n$ matrices and $O(n^2\log n)$ further time per inversion.
\end{theorem}

For $G=0$ these are the two guarantees of Theorem~4.1 of \cite{JKZ26}, the detailed form of its main
theorem, with the same asymptotic running time. The hypotheses are weaker in two ways: one optimal
solution has to be bounded by $R$, not every feasible point, and $A$ need not have full row rank. So
\autoref{thm:primal} extends that theorem from linear to convex quadratic objectives. The initialization
reduction of \cite{JKZ26}, which adds two variables and one constraint, is replaced by a penalty
reduction, which doubles the dimension: we move the equality constraints into the objective with a large
weight and keep only the box $0\le x\le R$. For a box-constrained problem the dual slacks are bounded by
the gradient of the objective, which is known from the data (\autoref{sec:primal}). The assumption
$m\le n$ is used only to bound the logarithm of the weight and the cost of forming $A^\top A$. For LPs
with a matrix of full row rank, the hypothesis that one optimal solution is bounded by a given $R$ is
also that of \cite[Lemma~15.26]{Song26}, which gives expected time $\Otil(nd+d^\omega)$ by a different
method.

\paragraph{Applications.}
\autoref{sec:erm} applies \autoref{thm:primal} to empirical risk minimization with $m$ samples and $p$
features. Regularized regression and classification with a loss that is piecewise linear or quadratic
(lasso, elastic net, support vector machines, Huber and quantile regression) is solved to accuracy
$\delta$ with matrices of size $O(m+p)$ (\autoref{thm:plq}), and the dual of a kernel support vector
machine with matrices of size $2m$ and no assumption on the data (\autoref{cor:svm}). Logistic regression
is not a QP; a polyhedral lift reduces it to a linear program with $O(p+m\log^2(m/\delta))$ variables
(\autoref{thm:logistic}).

\subsection{Long steps from any frame, and long jumps}\label{sec:results2}

The results above rest on a statement about one step, which is the technical centre of the paper, and
the same statement gives steps of arbitrary length.

\paragraph{The tool: a centre from any frame.}
Behind these results is a statement about one step in which the frame $d$ is arbitrary
(\autoref{thm:log}). Suppose that the target centre exists, and let $R_d$ be the frame error. Then a point
of the relation that is central at the target parameter, up to the relative error $10^{-5}$, is computed
in expected time
\[
O\big(n^{\omega+o(1)}+n^2R_d^2\log(nR_d)\big)
\]
and also in expected time
\[
O\big((n^{\omega+o(1)}+n^2\log n)\log R_d\big).
\]
The number $R_d$ need not be known. The first bound uses one inversion and solves the frame equation
directly. The second comes from a homotopy inside the frame, which follows an infeasible central path of
the scaled relation. So a bad frame costs logarithmically many inversions, not quadratically much time.
In \cite{JKZ26,Song26} the frame is the current iterate, the step has constant ratio, and $R_d=O(1)$.
\autoref{thm:main} is the second bound for the constant frame $d=\rho_0\sqrt\theta\,\one$, whose error is
at most $(1+\gamma)/\sqrt\theta$.

\paragraph{Long jumps.}
The last result answers the third question. Let $(x,s)$ be a point of the relation that is central at
$\tau$ up to the relative error $0.02$, let $\rho\in(0,1]$, let $(x',s')$ be the $\rho\tau$-centre, and
put
\[
\Gamma=\max\Big\{1,\ \frac1n\sum_{i=1}^n\min\Big\{\frac{x_i}{x'_i},\frac{s_i}{s'_i}\Big\}\Big\}.
\]
\autoref{thm:jump} computes a point that is central at $\rho\tau$, up to the relative error $10^{-5}$, in
expected time $O\big((n^{\omega+o(1)}+n^2\log n)\log(n\Gamma)\big)$, without knowing $\Gamma$. The bound does not
depend on $\rho$. The quantity $\Gamma$ depends only on the two ends of the jump. It is always at most
$1.01/\sqrt\rho$, and it is $O(1)$ when, on average over the coordinates, one of $x_i$, $s_i$ shrinks by at
most a constant factor. This holds along a polarized segment in the sense of \cite{ADLNV22}, for jumps
from its first point, and near a strictly complementary solution (\autoref{cor:jump}). The algorithm is
not given the partition of the coordinates into the two kinds. It finds the partition with one probe
(\autoref{lem:classify}).

\paragraph{Further results.}
\autoref{sec:drift} determines how the size $\norm a_1$ of the solution, which we call the \emph{drift},
depends on the frame. The frame $\sqrt\rho\,x$ is the best scalar multiple of $x$, with a sharp bound
(\autoref{prop:drift}, \autoref{rem:tight}). For a frame that extrapolates every coordinate by a power
law, $a_i$ is exactly $-2\sinh$ of the integrated error of the exponents (\autoref{prop:exponents}).
Appendix~\ref{sec:pyth} identifies the stability bound behind long steps, for linear objectives, with a
Bregman Pythagorean identity that holds for every Legendre function.

\subsection{Organization}\label{sec:org}

\autoref{fig:roadmap} shows how the results depend on each other. The paper has three parts.

\emph{The long step} (Sections~\ref{sec:prelim} to~\ref{sec:centre}). \autoref{sec:prelim} fixes the
notation and states the solver that we use as a black box. \autoref{sec:fixed} derives the fixed-point
equation of a monotone relation in an arbitrary frame. \autoref{sec:centre} proves the tool,
\autoref{thm:log}.

\emph{Solving problems} (Sections~\ref{sec:stab} and~\ref{sec:erm}). \autoref{sec:stab} proves
\autoref{thm:main} and \autoref{thm:primal}. \autoref{sec:erm} derives the applications to empirical
risk minimization. It uses only the statement of \autoref{thm:primal}, so it can be read directly after
this introduction; the proof for logistic regression is in Appendix~\ref{sec:lift}.

\emph{Longer steps} (\autoref{sec:drift}). This section studies how the cost of a step depends on the
frame and proves \autoref{thm:jump}. It does not depend on the second part.

\autoref{sec:exp} reports numerical checks. \autoref{sec:related} discusses related work and compares
the paper in detail with \cite{JKZ26} and \cite{Song26}, and \autoref{sec:discussion} lists open
problems. Appendices \ref{sec:pyth} and \ref{sec:grass} are not used in the proofs.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  every node/.style={font=\footnotesize,text=ink},
  box/.style={draw=hair,line width=0.6pt,rounded corners=2pt,inner xsep=7pt,inner ysep=5pt,align=center},
  main/.style={box,draw=ink2,line width=0.8pt},
  dep/.style={->,ink2,line width=0.5pt},
  via/.style={font=\scriptsize,text=ink2,fill=white,inner sep=1.5pt,align=center},
  x=1cm,y=1cm]
\node[box,text width=10.4cm] (base) at (5.0,4.1)
  {\textbf{Ingredients.}\quad the solver of \cite{Song26} (\autoref{thm:blackbox});\quad Cayley transform
   (\autoref{lem:cayley});\\ frame equation and recovery (\autoref{thm:frame}, \autoref{lem:recover});\quad
   existence of centres (\autoref{lem:exist})};
\node[main,text width=4.1cm] (ta) at (1.9,1.9) {\autoref{thm:log}(a)\\centre from any frame,\\one inversion};
\node[main,text width=4.1cm] (tb) at (8.1,1.9) {\autoref{thm:log}(b)\\centre from any frame,\\$O(1+\log R_d)$ inversions};
\node[main,text width=4.1cm] (tj) at (1.9,-1.0) {\autoref{thm:jump}\\long jump without\\a known partition};
\node[main,text width=4.1cm] (tm) at (8.1,-1.0) {\autoref{thm:main}, \autoref{cor:qp}, \autoref{thm:primal}\\infeasible start;\\convex QP};
\draw[dep] (base.south -| ta) -- node[via]{\autoref{lem:adaptive}} (ta);
\draw[dep] (base.south -| tb) -- node[via]{\autoref{lem:comparator}--\ref{lem:alg1}} (tb);
\draw[dep] (ta) -- node[via]{\autoref{prop:drift}} (tj);
\draw[dep] (tb) -- node[via]{\autoref{lem:size}} (tm);
\node[main,text width=4.1cm] (ap) at (8.1,-3.5) {\autoref{thm:plq}, \autoref{cor:svm}, \autoref{thm:logistic}\\empirical risk minimization};
\draw[dep] (tm) -- node[via]{\autoref{lem:comparator-qp}} (ap);
\draw[dep] (tb.south west) -- node[via,pos=0.5]{\autoref{lem:classify}} (tj.north east);
\end{tikzpicture}
\caption{How the results depend on each other. The labels on the arrows name the additional lemmas that
each step uses.}\label{fig:roadmap}
\end{figure}

\section{Preliminaries}\label{sec:prelim}

This section does three things. It fixes the notation and the one inequality that monotonicity gives
(\eqref{eq:mono} below). It shows how LPs, convex QPs and LCPs become monotone affine relations
(\autoref{sec:cases}). And it states the one result from outside that we use, a solver for the
fixed-point equation, together with the way in which we call it (\autoref{sec:solver}).

\begin{table}[t]
\caption{Notation.}\label{tab:notation}
\centering\small
\begin{tabular}{@{}lp{0.74\linewidth}@{}}
\toprule
$\cL$, $\cV$ & monotone affine relation $\{(x,s):Ex+Fs=e\}$ and its direction space\\
$\Q(w)$, $\Bf(w,w')$ & $\ip xs$ and $\ip x{s'}+\ip{x'}s$ for $w=(x,s)$, $w'=(x',s')$\\
$\tau$-centre & point of $\cL$ with $x,s>0$ and $x_is_i=\tau$ for all $i$\\
\addlinespace
$d$, $D$ & a frame (any positive vector) and $\diag(d)$\\
$\xi$, $\sigma$ & scaled coordinates $x/d$ and $ds/\tau'$; a centre has $\xi_i\sigma_i=1$\\
$f$ & $f(t)=\sqrt{t^2+4}-2$, applied coordinatewise\\
$C_d$, $h_d$ & matrix and vector of the frame equation $a=C_df(a)+h_d$ (\autoref{thm:frame})\\
$a$, drift & solution $a_i=x'_i/d_i-d_i/x'_i$ of the frame equation; the drift is $\norm a_1$\\
$R_d$ & frame error $\frac1n\sum_i(x'_i/d_i+d_i/x'_i)$\\
\addlinespace
$\rho$ & ratio of a step, from parameter $\tau$ to $\rho\tau$\\
$\rho_0$, $\gamma$, $\theta$ & scale of the infeasible start; factor by which it underestimates a solution;
  accuracy\\
\bottomrule
\end{tabular}
\end{table}

Vectors are multiplied, divided and compared entrywise; $\one$ is the all-ones vector; $D=\diag(d)$.
\autoref{tab:notation} collects the notation.
Throughout $f(t)=\sqrt{t^2+4}-2$, so $|f'(t)|<1$ and $|f(t)|\le|t|$.

\begin{definition}\label{def:centre}
Let $\cL=\{(x,s):Ex+Fs=e\}$ be a monotone affine relation (\autoref{def:problem}). Its \emph{direction
space} is $\cV=\{(u,v):Eu+Fv=0\}$. For $\tau>0$, a \emph{$\tau$-centre} of $\cL$ is a point $(x,s)\in\cL$
with $x,s>0$ and $x_is_i=\tau$ for all $i$.
\end{definition}

The direction space has dimension $n$, that is, $[E\ F]$ has rank $n$ (\autoref{lem:cayley}). For pairs $w=(x,s)$, $w'=(x',s')$ we write
\[
\Q(w)=\ip xs,\qquad\Bf(w,w')=\ip x{s'}+\ip{x'}s,
\]
so that $\Q(w+w')=\Q(w)+\Q(w')+\Bf(w,w')$. If $w,w'$ lie on the same monotone affine relation then
$\Q(w-w')\ge0$, that is
\begin{equation}\label{eq:mono}
\Bf(w,w')\le\Q(w)+\Q(w').
\end{equation}
For LP this is the identity $(x-x')^\top(s-s')=0$, which is behind the formula for the duality gap.
Together with \autoref{lem:cayley}, inequality \eqref{eq:mono} carries almost every use of monotonicity
in this paper. It says that two points of the same relation that both have small products
$\Q$ cannot have large mixed products: where one of them has a large $x_i$, the other must have a small
$s_i$. Most estimates in this paper apply \eqref{eq:mono} to two well-chosen points.

\subsection{Special cases}\label{sec:cases}

We write the three problems of \autoref{sec:problem} as monotone affine relations. In an LCP the pair
$(x,s)$ is given directly. In an LP or a QP the optimality conditions contain a third vector, the
multiplier $y$ of the equality constraints. It has no sign constraint and takes no part in
complementarity, so we eliminate it: this is what the matrix $Z$ below does.

\begin{itemize}
\item \emph{Monotone LCP.} $s=Mx+q$ with $M+M^\top\succeq0$: take $E=-M$, $F=I$, $e=q$. Here
$\ip uv=u^\top Mu\ge0$.
\item \emph{Convex QP.} For $\min\{\tfrac12x^\top Gx+c^\top x:Ax=b,x\ge0\}$ with $G\succeq0$ and
$A\in\R^{m\times n}$ of full row rank, let the columns of $Z\in\R^{n\times(n-m)}$ be a basis of $\ker A$.
The KKT conditions are $Ax=b$, $s=Gx+c-A^\top y$, $x,s\ge0$, $\ip xs=0$, and $s-Gx-c\in\im A^\top$ is
equivalent to $Z^\top(s-Gx-c)=0$. So
\[
E=\begin{pmatrix}A\\-Z^\top G\end{pmatrix},\qquad F=\begin{pmatrix}0\\Z^\top\end{pmatrix},\qquad
e=\begin{pmatrix}b\\Z^\top c\end{pmatrix}.
\]
If $Au=0$ and $v-Gu=A^\top w$ then $\ip uv=u^\top Gu\ge0$. (If $m=n$ the matrix $Z$ is empty and $x$ is
determined by $Ax=b$.)
\item \emph{LP.} The case $G=0$. Then $\cV=\ker A\times\im A^\top$ and $\ip uv=0$.
\end{itemize}

The convex QP is an instance of a general elimination of free variables.

\begin{lemma}[Free variables]\label{lem:free}
Let $K\in\R^{(n+p)\times p}$ have full column rank, let $E',F'\in\R^{(n+p)\times n}$ and
$e'\in\R^{n+p}$, and suppose that $Kw+E'u+F'v=0$ implies $\ip uv\ge0$. Let the $n$ columns of
$Y\in\R^{(n+p)\times n}$ be a basis of $\ker K^\top$. Then
\[
\{(x,s):\ Kw+E'x+F's=e'\text{ for some }w\in\R^p\}=\{(x,s):\ Y^\top E'x+Y^\top F's=Y^\top e'\},
\]
and this set is a monotone affine relation.
\end{lemma}
\begin{proof}
Because $K$ has full column rank, $\ker K^\top$ has dimension $n$, so $Y^\top E'$ and $Y^\top F'$ are square.
A vector lies in $\im K$ if and only if $Y^\top$ annihilates it, which gives the equality of the two sets.
If $Y^\top(E'u+F'v)=0$ then $E'u+F'v=-Kw$ for some $w$, so $\ip uv\ge0$; the dimension condition
follows from \autoref{lem:cayley}.
\end{proof}

For the QP above, $w=y$, $K=\binom{-A^\top}{0}$, $E'=\binom GA$, $F'=\binom{-I}{0}$, $e'=\binom{-c}{b}$.
In the same way, a convex QP with constraints $A_1x=b_1$ ($A_1$ of full row rank), $A_2x\ge b_2$ and
$0\le x\le u$ is a monotone complementarity problem. Its complementary pairs are $(x,s)$, the slacks
$A_2x-b_2$ with their multipliers, and the slacks $u-x$ with theirs. Its free variables are the
multipliers of $A_1x=b_1$. Its dimension is the number of variables plus the number of inequality and
upper-bound constraints, and a bound $\rho_0$ on a solution must also bound these slacks and multipliers.

\subsection{The fixed-point solver}\label{sec:solver}

Every algorithm in this paper calls one subroutine, a solver for the equation $a=Hf(a)+h$. We do not
open it; what matters is its interface. The solver asks for a matrix $H$ that is nonexpansive and for a
number $N$ that bounds the size of $h$ and of the solution. It returns a point with a small residual, and
its time is quadratic in $N$. So $N$ is a budget: it has to be as large as the $\ell_1$ norm of the
solution, and we pay $N^2$ for it. This is the reason why the size of the solution, the drift
$\norm a_1$, is the measure of cost in all later sections. Roughly, the difficulty of the equation is
this. The map $a\mapsto Hf(a)+h$ is nonexpansive, but it is not a contraction: $|f'(t)|<1$ tends to $1$
as $|t|$ grows, so the coordinates in which the solution is large are the slow ones, and the bound on
$\norm a_1$ limits how many of them there are.

The rest of this subsection contains the statement, its derivation from the statement in \cite{Song26},
a bound on the output that the solver does not give (\autoref{lem:stab}), and the rule by which we call
the solver when we do not know that its hypotheses hold.

We use the following result as a black box. The model is exact real arithmetic with unit-cost square
roots and independent Gaussian and uniform samples. The algorithm tests the residual of its output exactly
and restarts otherwise, so the output guarantee holds with certainty and only the running time is random.

\begin{theorem}[{\cite[Lemma~3.15]{Song26}}]\label{thm:blackbox}
Let $N\ge2$, $H\in\R^{N\times N}$ and $h\in\R^N$. Suppose that $\norm H_2\le1$, $\norm h_2\le N$, and that
$a=Hf(a)+h$ has a solution $a$ with $\norm a_1\le N$. There is a randomized algorithm that finds
$\hat a$ with $\norm{Hf(\hat a)+h-\hat a}_2\le1/(227N^2)$ in expected time $O(N^2\log N)$.
\end{theorem}

\paragraph{Derivation from \cite{Song26}.} Lemma~3.15 of \cite{Song26} is stated with a parameter
$\gamma_1\ge2$ and the function $\beta_1(\zeta)=\sqrt{\zeta^2+\gamma_1^2}-\gamma_1$: for
$\mathcal A\in\R^{n\times n}$ with $\norm{\mathcal A}_2\le1$ (``symmetry of $\mathcal A$ is not required'',
Lemma~3.9 there), $\norm b_2\le\gamma_1n/2$, and a root $v_*=\mathcal A\beta_1(v_*)+b$ with
$\norm{v_*}_1\le3\gamma_1n/8$, its algorithm terminates almost surely, returns $v$ with
$\norm{\mathcal A\beta_1(v)+b-v}_2\le\gamma_1/(256n^2)$, and has expected work $O(n^2\log n)$. Take
$\gamma_1=2$, so that $\beta_1=f$, and apply it in dimension $N'=\lceil4N/3\rceil$ to the matrix
$H\oplus0$ and the vector $(h,0)$. Then $\norm{H\oplus0}_2\le1$, $\norm{(h,0)}_2\le N\le N'$, and
$(a,0)$ is a root with $\norm{(a,0)}_1\le N\le\frac34N'$. The first $N$ coordinates $\hat a$ of the output
have residual at most $1/(128N'^2)\le9/(2048N^2)<1/(227N^2)$ for the original equation, because the first
$N$ coordinates of the residual of the padded equation are the residual of the original one.

The solver gives no bound on $\hat a$. The next lemma supplies one; it is \cite[Lemma~3.7]{Song26} in our
normalization, and we include the short proof.

\begin{lemma}[Residual stability]\label{lem:stab}
Let $\norm H_2\le1$, let $a=Hf(a)+h$, and let $z\in\R^N$ have residual $r=Hf(z)+h-z$. Put
$c=\norm a_\infty+2$. If $\norm r_2\,c<2$, then
\[
\norm{z-a}_2\le\frac{\norm r_2 c^2}{2-\norm r_2 c}.
\]
In particular the solution of $a=Hf(a)+h$ is unique, and in \autoref{thm:blackbox} with $N\ge257$ the
output satisfies $\norm{\hat a-a}_2<0.003$ and $\norm{\hat a}_\infty\le N+1$.
\end{lemma}
\begin{proof}
For real $u,t$ put $g(t)=\sqrt{t^2+4}=f(t)+2$. Then
$(u-t)^2-(f(u)-f(t))^2=2\big(g(u)g(t)-ut-4\big)$, and
$\big(g(u)g(t)\big)^2-(ut+4)^2=4(u-t)^2$. Because $g(t)\le|t|+2$ and $ut+4\le(|u|+2)(|t|+2)$,
\[
(u-t)^2-(f(u)-f(t))^2=\frac{8(u-t)^2}{g(u)g(t)+ut+4}\ge\frac{4(u-t)^2}{(|u|+2)(|t|+2)}.
\]
Now $z-a+r=H(f(z)-f(a))$, so $\norm{z-a+r}_2^2\le\norm{f(z)-f(a)}_2^2$, that is
\[
-2\ip{z-a}r-\norm r_2^2\ \ge\ \sum_i\Big((z_i-a_i)^2-(f(z_i)-f(a_i))^2\Big)
\ \ge\ \sum_i\frac{4(z_i-a_i)^2}{(|z_i|+2)(|a_i|+2)}.
\]
Let $\delta=\norm{z-a}_2$. The left side is at most $2\delta\norm r_2$, and $|z_i|+2\le\delta+c$,
$|a_i|+2\le c$, so $2\delta\norm r_2\ge4\delta^2/((\delta+c)c)$. Thus $\delta(2-\norm r_2 c)\le\norm r_2 c^2$. For the
last statement, $c\le N+2$ and $\norm r_2\le1/(227N^2)$ give $\norm r_2 c^2\le(259/257)^2/227<0.0045$ and
$\norm r_2 c<10^{-4}$.
\end{proof}

\begin{remark}[The solver of \cite{JKZ26}]\label{rem:song}
Theorem~2.2 of \cite{JKZ26} is a solver for the same equation under the same three hypotheses, together
with uniqueness of the solution. It returns $\hat a$ with residual at most $N^{-5}$ and
$\norm{\hat a}_2\le512N$ in expected time $O(N^2\log^4N)$, and its proof also does not use symmetry of
$H$. Every result of this paper holds with that solver in place of \autoref{thm:blackbox}, with
$\log^4$ in place of $\log$ in the time per inversion and the tolerance $257^{-3}$ in place of $10^{-5}$
in the outputs.
\end{remark}

\paragraph{Convention: guarded runs.}
Let $S(N)=c_1N^2\log N$, with an absolute constant $c_1$, bound the expected running time in
\autoref{thm:blackbox}. Several of our procedures run the algorithm of \autoref{thm:blackbox} on inputs
for which its hypotheses are not known to hold. Such a run is \emph{guarded}, which means three things.
The run is stopped when a prescribed budget of operations is exhausted; the budget is that of the run
itself or of the procedure that makes it. A run that is stopped, that attempts an undefined operation, or
that reports failure counts as failed. And an output $z$ is accepted only after the two inequalities
\begin{equation}\label{eq:check}
\norm{Hf(z)+h-z}_2\le\frac1{227N^2}\qquad\text{and}\qquad\norm z_\infty\le N+1
\end{equation}
have been checked explicitly, which takes $O(N^2)$ time. We assume nothing else about the algorithm on
such inputs. In particular it need not terminate when no solution of small $\ell_1$ norm exists; this is
why every such run has a budget. When the hypotheses of \autoref{thm:blackbox} hold and $N\ge257$, its
output passes the check, by \autoref{lem:stab}.

\section{The long step beyond linear programming}\label{sec:fixed}

This section proves the observation of \autoref{sec:idea}: a centre is the solution of one equation in
one vector $a\in\R^n$, for every monotone relation and in every frame. The argument has two steps. A
point of the relation is determined by the sum of its two components, and the difference is a
nonexpansive function of the sum (\autoref{lem:cayley}). A positive pair with product $1$ is determined
by its difference, and the sum is $\sqrt{a^2+4}$. Substituting one into the other gives the equation
(\autoref{thm:frame}). The section ends with two tools: how to turn an approximate solution of the
equation into a point that lies exactly on the relation (\autoref{lem:recover}), and when centres exist
(\autoref{lem:exist}).

\subsection{Minty coordinates}

The case $n=1$ shows what the next lemma says (\autoref{fig:minty}). A monotone affine relation is then
a line in the plane whose direction $(u,v)$ has $uv\ge0$: it goes up, or is horizontal or vertical. Such a
line meets every line $\xi+\sigma=g$ of slope $-1$ in exactly one point. So the sum $g$ is a coordinate on
the relation. Along the relation the difference $\xi-\sigma$ changes by $u-v$ when the sum changes by
$u+v$, and $|u-v|\le|u+v|$ because $uv\ge0$. So the difference is a function of the sum that changes no
faster than the sum. The lemma says the same in $n$ dimensions.

\begin{lemma}[Cayley transform]\label{lem:cayley}
Let $E,F\in\R^{n\times n}$ be such that $Eu+Fv=0$ implies $\ip uv\ge0$, and let $e\in\R^n$,
$\cL=\{Ex+Fs=e\}$. Then $E-F$ is invertible (so $[E\ F]$ has rank $n$). For every $g\in\R^n$ there is
exactly one $(\xi,\sigma)\in\cL$ with $\xi+\sigma=g$, and
\[
\xi-\sigma\;=\;R_\cL(g)\;:=\;Cg+2(E-F)^{-1}e,\qquad C=-(E-F)^{-1}(E+F).
\]
Moreover $\norm C_2\le1$, and $C$ is orthogonal if and only if $\ip uv=0$ for all $(u,v)\in\cV$.
\end{lemma}
\begin{proof}
If $(E-F)a=0$ then $(a,-a)\in\cV$, so $-\norm a_2^2\ge0$ and $a=0$. Writing $\xi=(g+a)/2$,
$\sigma=(g-a)/2$, the condition $E\xi+F\sigma=e$ reads $(E-F)a=2e-(E+F)g$, which has the unique solution
stated. For $e=0$ the pair $(u,v)=((g+Cg)/2,(g-Cg)/2)$ lies in $\cV$, and
$\ip uv=(\norm g_2^2-\norm{Cg}_2^2)/4\ge0$. This gives $\norm C_2\le1$. Every element of $\cV$ arises in
this way (from $g=u+v$), so $\norm{Cg}_2=\norm g_2$ for all $g$ if and only if $\ip uv=0$ on $\cV$.
\end{proof}

The map $R_\cL$ is the reflected resolvent of $\cL$ viewed as a maximal monotone operator; the lemma is
Minty's theorem \cite{Minty62} in the linear case, with an elementary proof. The matrix $C$ depends only on
the relation, because $-(E-F)^{-1}(E+F)$ is unchanged when $[E\ F]$ is multiplied from the left by an
invertible matrix. It is orthogonal for LP, where it is the reflection $Q-P$, and for LCPs with
skew-symmetric $M$, where it need not be symmetric. For the other ingredient, note that for $a\in\R$ the
numbers
\begin{equation}\label{eq:xisigma}
\xi(a)=\tfrac12\big(a+\sqrt{a^2+4}\big),\qquad\sigma(a)=\tfrac12\big(\sqrt{a^2+4}-a\big)
\end{equation}
are the unique positive pair with $\xi\sigma=1$ and $\xi-\sigma=a$; here $\xi(a)$ is the proximal point of
$-\log$ at $a$, and $\xi+\sigma=\sqrt{a^2+4}$ is its reflection.

\subsection{Frames}

A frame is a choice of units: $x_i$ is measured in units of $d_i$, and $s_i$ in units of $\tau'/d_i$. The
units are chosen so that centrality at the target parameter $\tau'$ becomes $\xi_i\sigma_i=1$, whatever
$d$ is. In these units the target centre is the pair $(x'/d,\,d/x')$. It is close to the pair
$(\one,\one)$, whose difference is $0$, exactly when $d$ is close to $x'$. This is why the solution of
the equation below measures the error of the frame.

Fix a frame $d\in\R^n_{>0}$ and a target $\tau'>0$. The change of variables $\xi=D^{-1}x$,
$\sigma=Ds/\tau'$ maps $\cL$ onto the \emph{scaled relation} $\{\tE\xi+\tF\sigma=e\}$ with
\begin{equation}\label{eq:scaled}
\tE=ED,\qquad\tF=\tau'FD^{-1}.
\end{equation}
It is again monotone, because $\tE u+\tF v=0$ implies $(Du,\tau'D^{-1}v)\in\cV$ and
$\ip{Du}{\tau'D^{-1}v}=\tau'\ip uv$. The condition $x_is_i=\tau'$ becomes $\xi_i\sigma_i=1$.

\begin{theorem}[Frame equation]\label{thm:frame}
Let $\cL=\{Ex+Fs=e\}$ be a monotone affine relation, $d\in\R^n_{>0}$, $\tau'>0$, and define, with
\eqref{eq:scaled},
\[
C_d=-(\tE-\tF)^{-1}(\tE+\tF),\qquad h_d=2C_d\one+2(\tE-\tF)^{-1}e.
\]
Then $a\in\R^n$ solves
\begin{equation}\label{eq:fp}
a=C_df(a)+h_d
\end{equation}
if and only if $x=D\xi(a)$, $s=\tau'D^{-1}\sigma(a)$ is a $\tau'$-centre of $\cL$. Equation \eqref{eq:fp}
has at most one solution, and if $(x',s')$ is the $\tau'$-centre then the solution is
\[
a_i=\frac{x'_i}{d_i}-\frac{d_i}{x'_i},\qquad\text{and}\qquad
\sum_i\sqrt{a_i^2+4}=\sum_i\Big(\frac{x'_i}{d_i}+\frac{d_i}{x'_i}\Big)=nR_d.
\]
\end{theorem}
\begin{proof}
Let $a\in\R^n$ and $g=\sqrt{a^2+4}=f(a)+2\cdot\one$. The pair $(\xi(a),\sigma(a))$ is positive, has
products $1$, sum $g$ and difference $a$. By \autoref{lem:cayley} applied to the scaled relation, it lies
on the scaled relation if and only if $a=C_dg+2(\tE-\tF)^{-1}e$, which is \eqref{eq:fp}. This proves the
equivalence. For uniqueness, if $a\ne b$ both solve \eqref{eq:fp} then
$\norm{a-b}_2\le\norm{f(a)-f(b)}_2<\norm{a-b}_2$ because $\norm{C_d}_2\le1$ and $|f'|<1$. Finally
$\xi=x'/d$ and $\sigma=ds'/\tau'=d/x'$.
\end{proof}

\begin{remark}[Peaceman--Rachford]\label{rem:pr}
The map $z\mapsto C_df(z)+h_d=R(\sqrt{z^2+4})$, with $R$ the reflected resolvent of the scaled relation, is
the Peaceman--Rachford operator of the scaled relation and $\partial(-\sum_i\log\xi_i)$. The iteration
$z\leftarrow C_df(z)+h_d$ (Algorithm~1 of \cite{JKZ26} when $d=x$ and $\cL$ is an LP) is
Peaceman--Rachford splitting, and its average with the identity is Douglas--Rachford splitting. That
$z\mapsto z-C_df(z)-h_d$ is $\tfrac12$-co-coercive is the general fact that $I-T$ is $\tfrac12$-co-coercive
for nonexpansive $T$ \cite{BC17}. The curvature that drives the analysis of \cite{JKZ26} is
$1-f'(t)^2=4J'(t)(1-J'(t))$, where $J=\xi(\cdot)$ is the proximal map. For the monotone LCP,
$C_d=(I+\widetilde M)^{-1}(I-\widetilde M)$ with $\widetilde M=DMD/\tau'$; for LP, $C_d=Q_d-P_d$ with $P_d$
the orthogonal projection onto $\im(DA^\top)$, which for $d=x$ is the matrix $H$ of \eqref{eq:jkz}.
\end{remark}

\subsection{From an approximate fixed point to an exact point of the relation}

The solver returns a vector $z$ that satisfies the frame equation only up to a small residual $r$. The
pair $(\xi(z),\sigma(z))$ then has products exactly $1$, but it does not lie on the relation. The next
lemma moves it by $\pm r/2$. The new pair lies exactly on the relation, and its products differ from $1$
by about $z_ir_i/2$. So the error of the solver becomes an error in centrality and none in feasibility.
This matters for a method with many steps. Every step starts from a point that is exactly on its relation
and central up to a relative error $0.02$, and it returns a point of the same kind with error $10^{-5}$;
the errors of the steps do not add up.

\begin{lemma}[Recovery]\label{lem:recover}
In the setting of \autoref{thm:frame}, let $z\in\R^n$ and $r=C_df(z)+h_d-z$. Then
$\xi^+=\xi(z)+r/2$, $\sigma^+=\sigma(z)-r/2$ satisfy $\tE\xi^++\tF\sigma^+=e$ exactly, and
\[
\xi^+_i\sigma^+_i=1-\tfrac12z_ir_i-\tfrac14r_i^2.
\]
If $\norm z_\infty\le N+1$ and $\norm r_2\le1/(227N^2)$ for some $N\ge257$, then $\xi^+,\sigma^+>0$ and
$|\xi^+_i\sigma^+_i-1|\le1/(450N)\le10^{-5}$.
\end{lemma}
\begin{proof}
Let $g=\sqrt{z^2+4}=\xi(z)+\sigma(z)$. By definition $z+r=C_dg+2(\tE-\tF)^{-1}e=R(g)$, so by
\autoref{lem:cayley} the pair $((g+z+r)/2,(g-z-r)/2)=(\xi(z)+r/2,\sigma(z)-r/2)$ lies on the scaled
relation. The product formula follows from $\xi(z)\sigma(z)=1$ and $\sigma(z)-\xi(z)=-z$. For the last
claim, $|z_ir_i|/2\le(N+1)/(454N^2)\le1/(452N)$ and $r_i^2/4<10^{-5}N^{-4}$, whose sum is less than
$1/(450N)$; and $\xi(z)_i,\sigma(z)_i\ge1/(|z_i|+1)\ge1/(N+2)>1/(454N^2)\ge|r_i|/2$.
\end{proof}

\subsection{Existence of centres}

The frame equation has a solution exactly when the relation has a centre at the target parameter
(\autoref{thm:frame}). The next lemma says when this is the case: as soon as the relation has one positive
point.

\begin{lemma}[Centres exist]\label{lem:exist}
Let $\cL$ be a monotone affine relation that contains a point with $x,s>0$. Then $\cL$ has a unique
$\tau$-centre for every $\tau>0$. More generally, $\Phi(x,s)=x\circ s$ maps
$\cL_{>0}=\{(x,s)\in\cL:x,s>0\}$ onto $\R^n_{>0}$, and it is a local diffeomorphism.
\end{lemma}
\begin{proof}
Uniqueness is part of \autoref{thm:frame}. The set $\cL_{>0}$ is a nonempty open subset of the
$n$-dimensional affine space $\cL$. The differential of $\Phi$ at $(x,s)$ sends $(u,v)\in\cV$ to $su+xv$.
If this vanishes then $v=-(s/x)u$ and $0\le\ip uv=-\sum_i(s_i/x_i)u_i^2$, so $u=v=0$. Thus $\Phi$ is a
local diffeomorphism and its image is open in $\R^n_{>0}$. $\Phi$ is also proper: fix
$\bar w=(\bar x,\bar s)\in\cL_{>0}$ and a compact $W\subset\R^n_{>0}$. For $w=(x,s)\in\cL_{>0}$ with
$\Phi(w)\in W$, \eqref{eq:mono} gives $\Bf(w,\bar w)\le\Q(\bar w)+\Q(w)$, which is bounded on $W$; so $x$
and $s$ are bounded above, and then $x_i=\Phi_i/s_i$ and $s_i=\Phi_i/x_i$ are bounded below by positive
constants. Thus $\Phi^{-1}(W)$ is compact. A proper map into $\R^n_{>0}$ has closed image, so the image is
open, closed and nonempty in the connected set $\R^n_{>0}$.
\end{proof}

This is the standard existence statement for central paths \cite{KMNY91,Guler93}; we include the short
proof because it is the only place where a positive point of $\cL$ is used.

\section{A long step from any frame}\label{sec:centre}

This section states and proves the tool behind all later results. It says what it costs to compute the
target centre when the frame is an arbitrary guess.

\begin{theorem}[Centre from any frame]\label{thm:log}
Let $\cL$ be a monotone affine relation, $\tau'>0$, and suppose $\cL$ has a $\tau'$-centre $(x',s')$. Let
$d\in\R^n_{>0}$ be any frame, and let $R_d=\frac1n\sum_i(x'_i/d_i+d_i/x'_i)$ be its frame error. Given
$\cL$, $\tau'$ and $d$ only, one can compute $(x,s)\in\cL$ with $x,s>0$ and
$|x_is_i/\tau'-1|\le10^{-5}$ for all $i$
\begin{enumerate}
\item[(a)] in expected time $O\big(n^{\omega+o(1)}+n^2R_d^2\log(nR_d)\big)$, with one inversion; and also
\item[(b)] in expected time $O\big((n^{\omega+o(1)}+n^2\log n)\log R_d\big)$. More precisely, for every
integer $b\ge1$ this is done with an expected number $O(1+\log R_d/b)$ of inversions and
$O\big(n^22^b\log(n2^b)\big)$ further time per inversion.
\end{enumerate}
\end{theorem}

A bad guess makes the solution $a$ of the frame equation large, and there are two ways to pay for
this. The first is to pay in time (\autoref{sec:oneinv}): we solve the equation as it is, with a budget
$N$ of the order of $\norm a_1\le nR_d$, in time quadratic in $R_d$. The second is to pay in inversions
(\autoref{sec:loginv}): we never solve an equation with a large solution, and reach the target by a
sequence of $O(\log R_d)$ easy steps. In both cases $R_d$ is not known to the algorithm.

Throughout this section, $\cL$, $\tau'$, $(x',s')$, $d$ and $R_d$ are as in \autoref{thm:log}, and
$a=x'/d-d/x'$ is the solution of the frame equation.

\subsection{One inversion}\label{sec:oneinv}

The black box needs a number $N$ with $\norm a_1\le N$, and here no such number is given. We try
$N=n,2n,4n,\dots$ and accept the first output that passes the check \eqref{eq:check}. The time
grows by a factor of about $4$ from one trial to the next, so the last trial dominates. Two details make
this work. When $N$ exceeds the dimension $n$, we enlarge the equation by $N-n$ trivial coordinates, whose
solution is $0$. And a trial with too small an $N$ may not terminate, so every trial has a budget of
operations.

\begin{lemma}[Solver without a bound on the solution]\label{lem:adaptive}
Let $C\in\R^{n\times n}$ with $\norm C_2\le1$ and $h\in\R^n$ be such that $a=Cf(a)+h$ has a solution $a$.
There is a randomized procedure that, given only $C$ and $h$, returns an integer $N\ge n$ and
$z\in\R^n$ with $\norm{Cf(z)+h-z}_2\le1/(227N^2)$ and $\norm z_\infty\le N+1$, in expected time
$O(N_a^2\log N_a)$, where $N_a=\max\{n,2\norm a_1\}$.
\end{lemma}
\begin{proof}
The solution is unique, as in the proof of \autoref{thm:frame}. For $j=0,1,2,\dots$ let $N_j=2^jn$. At
level $j$ make three independent guarded runs of the algorithm of \autoref{thm:blackbox} in dimension
$N_j$ on $H=C\oplus I_{N_j-n}$ and $(h,0)$, each stopped after $2S(N_j)$ operations, and let $z$ be the
first $n$ coordinates of an output. Return $(N_j,z)$ as soon as $\norm{Cf(z)+h-z}_2\le1/(227N_j^2)$ and
$\norm z_\infty\le N_j+1$. Whatever is returned satisfies the claim, by the test.

Let $j^*$ be the first level with $N_j\ge2\norm a_1$, so $N_{j^*}\le2N_a$. For $j\ge j^*$ the hypotheses of
\autoref{thm:blackbox} hold: $\norm H_2\le1$; a padded coordinate of the equation reads $a'_i=f(a'_i)$,
whose only solution is $0$, so the padded equation has the solution $(a,0)$ with $\ell_1$ norm at
most $N_j$; and $h=a-Cf(a)$ with $|f(t)|\le|t|$ gives $\norm h_2\le2\norm a_2\le N_j$. By Markov's
inequality a run then finishes before it is stopped with probability at least $\frac12$, and its output
passes the test, by \autoref{lem:stab}. So a level $j\ge j^*$ fails with probability at most $\frac18$,
while $S(2N)/S(N)=4(1+1/\log_2N)<4.5$ for $N\ge257$. The expected total time is therefore at most
$\sum_{j\le j^*}O(S(N_j))+\sum_{i\ge1}8^{-i}O(S(N_{j^*+i}))=O(S(N_{j^*}))=O(N_a^2\log N_a)$.
\end{proof}

\begin{proof}[Proof of \autoref{thm:log}(a)]
Form $C_d$ and $h_d$ (one inversion). By \autoref{thm:frame} the equation $a=C_df(a)+h_d$ has the solution
$a$ with $\norm a_1\le nR_d$, and $\norm{C_d}_2\le1$ by \autoref{lem:cayley}. Apply \autoref{lem:adaptive}
and then \autoref{lem:recover}: $x=D\xi^+$, $s=\tau'D^{-1}\sigma^+$ lies on $\cL$, is positive, and has
$|x_is_i/\tau'-1|\le1/(450N)\le10^{-5}$. The time is $O(N_a^2\log N_a)$ with
$N_a=\max\{n,2\norm a_1\}\le2nR_d$, because $R_d\ge2$.
\end{proof}

The cost adapts to the quality of the frame, and no bound on the frame error is supplied. So any rule
that predicts the target can be used: a bad prediction costs time, and it does not cost correctness.

\subsection{Logarithmically many inversions}\label{sec:loginv}

The idea is the one behind infeasible-start methods, used inside the frame (\autoref{fig:homotopy}). In
the scaled relation the target is the $1$-centre $p$, and it may be far from the point $(\one,\one)$
where the frame expects it. We do not start at $(\one,\one)$. We start at the point $u=(\hat R\one,\hat R\one)$
for a large $\hat R$. This point is not on the scaled relation $\cR$, but it is the exact centre, at parameter
$\hat R^2$, of a relation $\cR_1$ that differs from $\cR$ only in its right-hand side. We then move the
right-hand side back to that of $\cR$ and the parameter down to $1$, at the same rate, and follow the
centres. Each step halves the parameter (in the case $b=1$) and takes the current point as its frame, up to a
scalar. Such a step is easy: if $\hat R\ge R_d$, its equation has a solution with $\norm a_1=O(n)$, however
large $R_d$ is. After $2\log_2\hat R$ steps we are at $p$.

The proof has three parts. \autoref{lem:comparator} bounds the mixed product $\Bf(w,p)$ of a point $w$ of
the homotopy with the target; this is where $\hat R\ge R_d$ is used. \autoref{lem:hstep} derives the bound
$\norm a_1=O(n)$ for one step from it. \autoref{lem:alg1} puts the steps together. The value of $\hat R$ is a
guess; the proof of \autoref{thm:log}(b) squares the guess until an attempt succeeds.

We now work in the scaled relation $\cR=\{\tE\xi+\tF\sigma=e\}$ of \eqref{eq:scaled}. Its $1$-centre is
$p=(x'/d,\,d/x')$, and $\norm{p_\xi}_1+\norm{p_\sigma}_1=nR_d$. For $\hat R\ge2$ let $u=(\hat R\one,\hat R\one)$ and, for
$t\in[0,1]$,
\[
\cR_t=\{(\xi,\sigma):\ \tE\xi+\tF\sigma=t\hat R(\tE+\tF)\one+(1-t)e\}.
\]
All $\cR_t$ have the direction space of $\cR$, $\cR_0=\cR$, and $u$ is the $\hat R^2$-centre of $\cR_1$. If
$w\in\cR_t$ and $w'\in\cR_{t'}$ then $\lambda w+(1-\lambda)w'\in\cR_{\lambda t+(1-\lambda)t'}$. The point
$tu+(1-t)p$ is a positive point of $\cR_t$, so by \autoref{lem:exist} every $\cR_t$, $t\in[0,1]$, has a
unique $\tau$-centre for every $\tau>0$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.2cm,y=1.2cm]
  \foreach \c in {4,3,2,1,0} {
    \draw[guide] ({\c/2-1.6},{\c/2+1.6}) -- ({\c/2+1.9},{\c/2-1.9});
  }
  \node[note,anchor=west] at (3.95,0.12) {$\tau=\hat R^2$};
  \node[note,anchor=west] at (1.95,-1.88) {$\tau=1$};
  \draw[axis] (-1.3,0) -- (3.3,0) node[lab,above left]{$\log\xi$};
  \draw[axis] (0,-1.75) -- (0,2.9) node[lab,below left]{$\log\sigma$};
  \draw[->,ink2,line width=0.6pt,dash pattern=on 3pt off 2pt] (0,0) -- (1.16,-1.16);
  \node[note,anchor=east,align=right] at (0.08,-1.0) {one shot:\\cost $\Otil(n^2R_d^2)$};
  \draw[curve,cblue] plot[smooth,tension=0.6] coordinates {(2,2) (2.02,0.98) (1.92,0.08) (1.68,-0.68) (1.42,-1.42)};
  \foreach \pt in {(2,2),(2.02,0.98),(1.92,0.08),(1.68,-0.68),(1.42,-1.42)} { \node[dot=cblue] at \pt {}; }
  \draw[->,cblue,line width=0.9pt] (1.42,-1.42) -- (1.29,-1.29);
  \node[dot=ink] at (1.25,-1.25) {};
  \node[dot=ink2] at (0,0) {};
  \node[lab,anchor=south west] at (2.08,2.02) {start $u=(\hat R\mathbf 1,\hat R\mathbf 1)$};
  \node[lab,anchor=south east] at (-0.06,0.04) {frame};
  \node[lab,anchor=north] at (1.2,-1.42) {target $p$};
  \node[note,anchor=west,align=left] at (2.2,1.0) {halve $\tau$: one inversion,\\an equation with drift $O(n)$};
\end{tikzpicture}
\caption{Algorithm~1 in the logarithmic coordinates of the scaled relation (schematic, one coordinate).
The grey lines are the level sets of the product $\xi\sigma=\tau$. The frame is the origin, and the target
centre $p$ lies on the line $\tau=1$ at a distance that measures the frame error. Solving the frame
equation in one shot (dashed) costs $\Otil(n^2R_d^2)$. Algorithm~1 instead starts at the far point $u$,
which is central for a shifted relation, and follows the centres of the relations $\cR_t$ while $\tau$ is
halved. Each halving costs one inversion and an equation with drift $O(n)$, and there are $2\log_2\hat R$ of
them, followed by one last call.}\label{fig:homotopy}
\end{figure}

\begin{center}
\fbox{\begin{minipage}{0.93\linewidth}
\textbf{Algorithm 1} (centre from a frame).

\smallskip
\emph{Input:} the scaled relation $\cR$ (that is, $\tE$, $\tF$, $e$), a guess $\hat R\ge2$, an integer
$b\ge1$.\\
\emph{Output:} a positive point of $\cL$ that is central at $\tau'$ up to relative error $10^{-5}$.

\smallskip
\begin{algolines}
\item $N\leftarrow\lceil17\cdot2^{b/2}n\rceil$;\quad$(\xi,\sigma)\leftarrow(\hat R\one,\hat R\one)$;\quad
$t\leftarrow1$.
\item \textbf{while} $t>\hat R^{-2}$ \textbf{do}
\begin{algobody}
\item $t^+\leftarrow\max\{2^{-b}t,\ \hat R^{-2}\}$;\quad$r\leftarrow t^+/t$;\quad
$\tau^+\leftarrow t^+\hat R^2$.\algocomment{next point of the path}
\item $\tilde d\leftarrow\sqrt r\,\xi$.\algocomment{frame}
\item Form $C$, $h$ of \autoref{thm:frame} for $\cR_{t^+}$, the frame $\tilde d$, the target
$\tau^+$.\algocomment{one inversion}
\item $z\leftarrow$ first $n$ coordinates of the output of \autoref{thm:blackbox} in dimension $N$ on
$C\oplus I_{N-n}$ and $(h,0)$, after the check.
\item $q\leftarrow Cf(z)+h-z$.\algocomment{residual}
\item $\xi\leftarrow\tilde d\circ(\xi(z)+q/2)$;\quad
$\sigma\leftarrow\tau^+(\sigma(z)-q/2)/\tilde d$;\quad$t\leftarrow t^+$.\algocomment{\autoref{lem:recover}}
\end{algobody}
\item \textbf{end while}
\item $\tilde d\leftarrow\xi$.\algocomment{now $t=\hat R^{-2}$ and the parameter is $1$}
\item Form $C$ and $h$ of \autoref{thm:frame} for $\cR$, the frame $\tilde d$ and the target
$1$.\algocomment{one inversion}
\item $z\leftarrow$ output of \autoref{thm:blackbox} as in line 6;\quad$q\leftarrow Cf(z)+h-z$.
\item $\xi\leftarrow\tilde d\circ(\xi(z)+q/2)$;\quad$\sigma\leftarrow(\sigma(z)-q/2)/\tilde d$.
\item \textbf{return} $x=D\xi$,\ $s=\tau'D^{-1}\sigma$.
\end{algolines}
\end{minipage}}
\end{center}

\begin{lemma}[Comparator]\label{lem:comparator}
Suppose $\hat R\ge R_d$. Let $t\in(0,1]$ with $\tau=t\hat R^2\ge1$, and let $w\in\cR_t$ be positive with
$\Q(w)\le\kappa n\tau$. Then $(1-t)\,\Bf(w,p)\le(\kappa+2)n\tau$. Moreover $\Bf(u,p)\le n\hat R^2$.
\end{lemma}
\begin{proof}
Let $v=tu+(1-t)p\in\cR_t$. Because $\Bf(u,p)=\hat R(\norm{p_\xi}_1+\norm{p_\sigma}_1)=n\hat RR_d\le n\hat R^2$ and $\Q(p)=n$,
\[
\Q(v)=t^2n\hat R^2+t(1-t)\Bf(u,p)+(1-t)^2n\le n\big(t\hat R^2+(1-t)^2\big)\le2n\tau.
\]
By \eqref{eq:mono}, $\Bf(w,v)\le\Q(w)+\Q(v)\le(\kappa+2)n\tau$, and
$\Bf(w,v)=t\Bf(w,u)+(1-t)\Bf(w,p)\ge(1-t)\Bf(w,p)$.
\end{proof}

\begin{lemma}[One step of Algorithm 1]\label{lem:hstep}
Suppose $\hat R\ge R_d$. Let $t\in(0,1]$, $\tau=t\hat R^2$, and let $w=(\xi,\sigma)\in\cR_t$ be positive with
$|\xi_i\sigma_i/\tau-1|\le0.02$, and suppose that $w=u$ or $t\le\frac12$.
\begin{enumerate}
\item[(i)] Let $r\in(0,1)$ with $r\tau\ge1$, and let $w'$ be the $r\tau$-centre of $\cR_{rt}$. Then
$\Bf(w,w')\le8.04\,n\tau$, and the frame $\sqrt r\,\xi$ for the target $w'$ has
$\norm a_1\le8.21\,n/\sqrt r$.
\item[(ii)] If $\tau=1$ (that is, $t=\hat R^{-2}$), then the frame $\xi$ for the target $p$ in $\cR$ has
$\norm a_1\le6.17\,n$.
\end{enumerate}
\end{lemma}
\begin{proof}
By \autoref{lem:comparator}, $\Bf(w,p)\le c\,n\tau$ with $c=1$ if $w=u$ and $c=2\cdot3.02=6.04$ if
$t\le\frac12$. The point $v=rw+(1-r)p$ lies in $\cR_{rt}$, so by \eqref{eq:mono}
\[
r\,\Bf(w',w)\le\Bf(w',v)\le\Q(w')+\Q(v)=nr\tau+r^2\Q(w)+r(1-r)\Bf(w,p)+(1-r)^2n.
\]
Dividing by $r$ and using $\Q(w)\le1.02\,n\tau$ and $1\le r\tau$,
\[
\Bf(w,w')\le n\tau\Big(1+1.02\,r+c(1-r)+\frac{(1-r)^2}{r\tau}\Big)\le n\tau(2+c)\le8.04\,n\tau.
\]
For the frame $\sqrt r\,\xi$ and the target $w'=(\xi',\sigma')$ at parameter $r\tau$, the scaled
coordinates of the target are $\hat\xi=\xi'/(\sqrt r\,\xi)$ and
$\hat\sigma=\sqrt r\,\xi\sigma'/(r\tau)$, so
\[
\norm a_1\le\sum_i(\hat\xi_i+\hat\sigma_i)=\frac1{\sqrt r}\Big(\sum_i\frac{\xi'_i\sigma_i}{\xi_i\sigma_i}
+\frac{\ip\xi{\sigma'}}{\tau}\Big)\le\frac{\Bf(w,w')}{0.98\,\tau\sqrt r}\le\frac{8.21\,n}{\sqrt r}.
\]
This proves (i). For (ii), $t=\hat R^{-2}\le\frac14$, so $\Bf(w,p)\le6.04\,n$; for the frame $\xi$ and the
target $p$ at parameter $1$ the same computation gives $\norm a_1\le\Bf(w,p)/0.98\le6.04\,n/0.98$.
\end{proof}

\begin{lemma}[Algorithm 1 with a sufficient guess]\label{lem:alg1}
If $\hat R\ge R_d$, every call of \autoref{thm:blackbox} in Algorithm~1 satisfies its hypotheses, and the
algorithm, run without any budget, returns a positive point of $\cL$ with $|x_is_i/\tau'-1|\le10^{-5}$ after at most
$\lceil2\log_2\hat R/b\rceil+1$ inversions and $O\big((1+\log \hat R/b)\,S(N)\big)$ further expected time.
\end{lemma}
\begin{proof}
By induction the current point $w\in\cR_t$ is positive with products within $10^{-5}$ of $\tau=t\hat R^2\ge1$
(exactly, for $w=u$). After the first pass through the loop $t\le\frac12$: the ratio of the first step is
$2^{-b}\le\frac12$ or $\hat R^{-2}\le\frac14$. So \autoref{lem:hstep}(i) applies to every step, with $r\ge2^{-b}$,
and gives $\norm a_1\le8.21\cdot2^{b/2}n\le N/2$; as in the proof of \autoref{lem:adaptive} the padded
system then satisfies the hypotheses of \autoref{thm:blackbox}, its output passes the check
\eqref{eq:check}, and \autoref{lem:recover} gives the next
point with products within $1/(450N)\le10^{-5}$. The loop makes $\lceil2\log_2\hat R/b\rceil$ steps. At its end
$\tau=1$, and \autoref{lem:hstep}(ii) covers the final call.
\end{proof}

\begin{proof}[Proof of \autoref{thm:log}(b)]
Let $\mathrm{cost}(\hat R)$ be $\lceil2\log_2\hat R/b\rceil+1$ times the cost of one inversion plus $S(N)$ plus the
$O(n^2)$ cost of the checks, with a constant such that, by \autoref{lem:alg1}, Algorithm~1 has expected
running time at most $\mathrm{cost}(\hat R)$ when $\hat R\ge R_d$. For $j=0,1,2,\dots$ run Algorithm~1 with the guess
$\hat R_j=2^{b2^j}$. The calls of \autoref{thm:blackbox} inside an attempt are not stopped individually; the
attempt as a whole is stopped after $4\,\mathrm{cost}(\hat R_j)$ operations, and it is abandoned if an output
fails its check. Any attempt that finishes
returns a valid point, by \autoref{lem:recover}, whatever $\hat R_j$ is. If $\hat R_j\ge R_d$ the attempt fails with
probability at most $\frac14$, by Markov's inequality. Because $\mathrm{cost}(\hat R_{j+1})\le2\,\mathrm{cost}(\hat R_j)$,
the expected total cost is $O(\mathrm{cost}(\hat R_{j^*}))$ for the first $j^*$ with $\hat R_{j^*}\ge R_d$, and
$\log_2\hat R_{j^*}\le\max\{b,2\log_2R_d\}$. This is $O(1+\log R_d/b)$ inversions and
$O(n^22^b\log(n2^b))$ further time per inversion.
\end{proof}

Because $\omega>2$, choosing $b=\lfloor c\log_2n\rfloor$ with $0<c<\omega-2$ keeps the cost per inversion
at $n^{\omega+o(1)}$ and reduces the number of inversions to $O(1+\log R_d/\log n)$.

\section{Monotone complementarity in matrix multiplication time}\label{sec:stab}

This section proves the results on infeasible starts: \autoref{thm:main}, the simple schedule
(\autoref{prop:simple}), the consequences for convex QP (\autoref{cor:qp}), and the reduction to a primal
bound (\autoref{thm:primal}). The setting is the classical one of infeasible interior-point methods
\cite{KMM93,Zhang94}. The point $w^0=(\rho_0\one,\rho_0\one)$ does not lie on the relation. But it lies
on the relation with the right-hand side $e+r^0$, where $r^0$ is its residual, and there it is exactly
central, at the parameter $\rho_0^2$. We take the residual and the parameter to zero at the same rate:
for $\theta\in(0,1]$ we look at the centre of the relation with right-hand side $e+\theta r^0$ at the
parameter $\theta\rho_0^2$. These centres form the \emph{infeasible central path}. \autoref{thm:main} returns a point at a small
$\theta$ that lies on the relation of the path and is central up to the relative error $10^{-5}$.

What is new is how we move along this path. \autoref{thm:main} does not follow it. It computes the centre
at the final $\theta$ with one call of \autoref{thm:log}(b), using a constant frame. For this we need only
a bound on the frame error, that is, on the size of the centre. This bound is \autoref{lem:size}. It
compares the centre with a solution of the problem, and this is where the factor $\gamma$ comes from.

\subsection{The infeasible central path}\label{sec:infpath}

Let $(E,F,e)$ be a monotone complementarity problem with a solution $w^*=(x^*,s^*)$, and let $\rho^*$ be the larger of
$\norm{x^*}_\infty$ and $\norm{s^*}_\infty$. Let $\rho_0>0$ be arbitrary and
$\gamma=\max\{1,\rho^*/\rho_0\}$. Put $w^0=(x^0,s^0)$ with $x^0=s^0=\rho_0\one$, let
$r^0=Ex^0+Fs^0-e$ and $\tau^0=\rho_0^2$, and for $\theta\in[0,1]$
\[
\cL_\theta=\{(x,s):Ex+Fs=e+\theta r^0\}.
\]
All $\cL_\theta$ have the same direction space $\cV$; $w^0$ is the $\tau^0$-centre of $\cL_1$, and $w^*$ is
a solution of the relation at $\theta=0$. For $\theta\in(0,1]$ the point $\theta w^0+(1-\theta)w^*$ is a
positive point of $\cL_\theta$, so $\cL_\theta$ has a unique $\tau$-centre for every $\tau>0$
(\autoref{lem:exist}). If $w_j\in\cL_{\theta_j}$ and $\sum_j\lambda_j=0=\sum_j\lambda_j\theta_j$, then
$\sum_j\lambda_jw_j\in\cV$, so $\Q(\sum_j\lambda_jw_j)\ge0$.

The next lemma says that the infeasible path does not run away: a point of $\cL_\theta$ with small products
has $\ell_1$ norm $O(\gamma n\rho_0)$, and it is nearly complementary to the solution $w^*$. The proof
compares the point with the combination $\theta w^0+(1-\theta)w^*$, which lies on the same relation
$\cL_\theta$. If $\rho_0$ is too small, the bound is worse by the factor $\gamma$ and no more.

\begin{lemma}[Size]\label{lem:size}
Let $\theta\in(0,1]$, $\tau=\theta\tau^0$, $\kappa\ge1$, and let $w=(x,s)\in\cL_\theta$ with $x,s>0$ and
$\ip xs\le\kappa n\tau$. Then
\[
\norm x_1+\norm s_1\le(\kappa+\gamma)n\rho_0\qquad\text{and}\qquad
\Bf(w,w^*)\le(1+\kappa)\gamma\,n\tau.
\]
In particular, if $\norm x_1+\norm s_1>(\kappa+1)n\rho_0$ then no solution of the problem has both components
bounded by $\rho_0$ in the maximum norm.
\end{lemma}
\begin{proof}
Apply $\Q\ge0$ to $w-\theta w^0-(1-\theta)w^*$ and expand, using $\Q(w^*)=0$:
\[
\theta\,\Bf(w,w^0)+(1-\theta)\,\Bf(w,w^*)\le\Q(w)+\theta^2\Q(w^0)+\theta(1-\theta)\Bf(w^0,w^*).
\]
Because $x^*_is^*_i=0$ and both are at most $\rho^*\le\gamma\rho_0$,
$\Bf(w^0,w^*)=\rho_0\sum_i(x^*_i+s^*_i)\le\gamma n\rho_0^2$. So the right side is at most
$n\tau(\kappa+D)$ with $D=\theta+(1-\theta)\gamma\in[1,\gamma]$. Dropping the second term on the left,
$\rho_0(\norm x_1+\norm s_1)=\Bf(w,w^0)\le n\rho_0^2(\kappa+D)$, which is the first claim. For the second,
$w^*\le\gamma w^0$ entrywise gives $\Bf(w,w^*)\le\gamma\,\Bf(w,w^0)$, so
$(\theta/\gamma+1-\theta)\,\Bf(w,w^*)\le n\tau(\kappa+D)$, that is
$\Bf(w,w^*)\le\gamma n\tau(\kappa+D)/D\le(1+\kappa)\gamma n\tau$. The last statement is the first claim
with $\gamma=1$, applied to a hypothetical solution of norm at most $\rho_0$.
\end{proof}

\begin{proof}[Proof of \autoref{thm:main}]
Let $(x',s')$ be the $\theta\tau^0$-centre of $\cL_\theta$ and use the frame $d=\rho_0\sqrt\theta\,\one$.
By \autoref{lem:size} with $\kappa=1$,
\[
R_d=\frac{\norm{x'}_1}{n\rho_0\sqrt\theta}+\frac{\rho_0\sqrt\theta\,\norm{s'}_1}{n\theta\rho_0^2}
=\frac{\norm{x'}_1+\norm{s'}_1}{n\rho_0\sqrt\theta}\le\frac{1+\gamma}{\sqrt\theta}.
\]
Apply \autoref{thm:log}(b) with $b=1$ to $\cL_\theta$, $\tau'=\theta\rho_0^2$ and this frame: it uses
an expected number $O(1+\log R_d)=O(1+\log(1/\theta)+\log\gamma)$ of inversions, and returns a positive point of $\cL_\theta$, that
is $Ex+Fs-e=\theta r^0$, with products within $10^{-5}$ of $\theta\rho_0^2$.
This is the second statement. For the first, take $\theta=\varepsilon/1.01$. Then
$\norm{Ex+Fs-e}=\theta\norm{r^0}\le\varepsilon\norm{r^0}$ and
$\ip xs\le(1+10^{-5})\,n\theta\rho_0^2\le\varepsilon\,n\rho_0^2$. Because $\varepsilon\le\frac12$, the
number of inversions is $O(1+\log(1.01/\varepsilon)+\log\gamma)=O(\log(\gamma/\varepsilon))$, and an
inversion takes time $n^{\omega+o(1)}$.
\end{proof}

\subsection{The simple schedule}

\autoref{thm:main} reaches its target with one call of \autoref{thm:log}(b), which runs a homotopy
inside the frame. The following method is the one that a reader of \cite{JKZ26,Song26} would write first.
It follows the infeasible path in steps of the constant ratio $0.9$, with the current iterate as frame, as
the feasible methods for LP do. It needs no second homotopy. Its weakness shows when $\rho_0$ is too
small: the drift of each step is proportional to $\gamma$, so the time per inversion grows like
$\gamma^2$, where \autoref{thm:main} pays $\log\gamma$ inversions. In return the method is simple, and
an iterate of large norm certifies that no solution is bounded by $\rho_0$ (\autoref{lem:size}). Let $\beta=0.02$ and $\rho=0.9$.

\begin{center}
\fbox{\begin{minipage}{0.93\linewidth}
\textbf{Algorithm 2} (infeasible long-step method, simple schedule).

\smallskip
\emph{Input:} a monotone complementarity problem $(E,F,e)$, a number $\rho_0>0$, the number of steps $k$.\\
\emph{Output:} $x,s>0$ with $Ex+Fs-e=0.9^k\,r^0$ and products within $10^{-5}$ of $0.9^k\rho_0^2$.

\smallskip
\begin{algolines}
\item $(x,s)\leftarrow(\rho_0\one,\rho_0\one)$;\quad$r^0\leftarrow\rho_0(E+F)\one-e$;\quad
$\theta\leftarrow1$.
\item \textbf{for} $j=1,\dots,k$ \textbf{do}
\begin{algobody}
\item $\theta'\leftarrow0.9\,\theta$;\quad$\tau'\leftarrow\theta'\rho_0^2$;\quad
$d\leftarrow x$.\algocomment{target and frame}
\item Form $C_d$ and $h_d$ of \autoref{thm:frame} for the relation $\cL_{\theta'}$ (right-hand side
$e+\theta'r^0$), the frame $d$ and the target $\tau'$.\algocomment{one inversion}
\item $(N,z)\leftarrow$ output of the procedure of \autoref{lem:adaptive} on $(C_d,h_d)$.
\item $q\leftarrow C_df(z)+h_d-z$.\algocomment{residual}
\item $x\leftarrow d\circ(\xi(z)+q/2)$;\quad$s\leftarrow\tau'(\sigma(z)-q/2)/d$;\quad
$\theta\leftarrow\theta'$.\algocomment{\autoref{lem:recover}}
\end{algobody}
\item \textbf{end for}
\item \textbf{return} $(x,s)$.
\end{algolines}
\end{minipage}}
\end{center}

\begin{proposition}[Simple schedule]\label{prop:simple}
Algorithm~2 returns $x,s>0$ with $Ex+Fs-e=\theta r^0$, $\theta=0.9^k$, and
$|x_is_i/(\theta\rho_0^2)-1|\le10^{-5}$, using $k$ inversions and
$O(\gamma^2n^2\log(\gamma n))$ further expected time per inversion, that is, in expected time
$O\big(k\,(n^{\omega+o(1)}+\gamma^2n^2\log(\gamma n))\big)$. Every iterate $(x,s)$ of the
algorithm satisfies $\norm x_1+\norm s_1\le(1.02+\gamma)n\rho_0$.
\end{proposition}
\begin{proof}
Let $w=(x,s)\in\cL_\theta$ be the current point, positive with $|x_is_i/\tau-1|\le\beta$, $\tau=\theta\tau^0$,
and let $w'=(x',s')$ be the $\rho\tau$-centre of $\cL_{\rho\theta}$. Apply $\Q\ge0$ to
$w'-\rho w-(1-\rho)w^*$ and drop the term $(1-\rho)\Bf(w',w^*)\ge0$:
\[
\rho\,\Bf(w',w)\le\Q(w')+\rho^2\Q(w)+\rho(1-\rho)\Bf(w,w^*).
\]
With $\Q(w')=n\rho\tau$, $\Q(w)\le1.02\,n\tau$ and \autoref{lem:size},
$\Bf(w,w')\le n\tau(1+1.02\rho+2.02(1-\rho)\gamma)$. The solution of the frame equation is $a=\xi-\sigma$
with $\xi=x'/x$ and $\sigma=xs'/(\rho\tau)$, so, because $x_is_i\ge0.98\tau$ and $\rho\le0.98$,
\[
\norm a_1\le\sum_i\frac{x'_is_i}{x_is_i}+\frac{\ip x{s'}}{\rho\tau}\le\frac{\Bf(w,w')}{\rho\tau}
\le\frac{1.918+0.202\gamma}{0.9}\,n\le2.36\,\gamma n.
\]
\autoref{lem:adaptive} and \autoref{lem:recover} give the next point, in $\cL_{\rho\theta}$, with products
within $10^{-5}$ of $\rho\tau$, in expected time $O(N_a^2\log N_a)$ with $N_a\le4.72\,\gamma n$.
The size bound is \autoref{lem:size} with $\kappa=1.02$.
\end{proof}

\subsection{Convex quadratic programs}

For a convex QP, \autoref{thm:main} returns a pair $(x,s)$ with residual $\theta r^0$ and small products.
Two things remain to be done. The first is to read the residual of the complementarity problem as a primal and a dual
infeasibility, which is a matter of notation. The second is to bound the objective error, and this is
not immediate, for two reasons. The point $x$ is not feasible, so $q(x)$ can lie below the optimal value,
and the bound must be two-sided. And we have assumed no bound on the multiplier $y^*$, which appears in
$\nabla q(x^*)$. The proof compares $x$ with the point $p=(1-\theta)x^*+\theta\rho_0\one$, which belongs to
the same shifted relation. The difference $x-p$ lies in $\ker A$, so $y^*$ drops out. The result is the
following.

\begin{corollary}[Convex QP, monotone LCP, LP]\label{cor:qp}
Let $G\succeq0$, let $A\in\R^{m\times n}$ have full row rank, and consider
$\min\{q(x):Ax=b,\ x\ge0\}$ with $q(x)=\tfrac12x^\top Gx+c^\top x$. Suppose that there are a primal solution
$x^*$ and dual slacks $s^*=Gx^*+c-A^\top y^*\ge0$ with $\ip{x^*}{s^*}=0$ and
$\norm{x^*}_\infty,\norm{s^*}_\infty\le\rho_0$. Then for every $\theta\in(0,1)$, with an expected number $O(1+\log(1/\theta))$ of
inversions and $O(n^2\log n)$ further time per inversion, that is, in expected time
$O\big((n^{\omega+o(1)}+n^2\log n)(1+\log(1/\theta))\big)$, one finds $x,s>0$ and $y$ with
\[
Ax-b=\theta(\rho_0A\one-b),\qquad Gx+c-A^\top y-s=\theta(\rho_0G\one+c-\rho_0\one),\qquad
\ip xs\le1.01\,n\theta\rho_0^2.
\]
Consequently, with $\norm G_{\max}=\max_{i,j}|G_{ij}|$,
\[
\norm{Ax-b}_1\le\theta\rho_0\sum_{i,j}|A_{ij}|\qquad\text{and}\qquad
\big|q(x)-q(x^*)\big|\le\theta\,n\rho_0\big(n\rho_0\norm G_{\max}+\norm c_\infty+2.01\,\rho_0\big).
\]
The first display also holds for the monotone LCP $s=Mx+q$, $M+M^\top\succeq0$, with residual
$s-Mx-q=\theta(\rho_0\one-\rho_0M\one-q)$, and for LP ($G=0$).
\end{corollary}

The corollary still asks for a bound on the dual slacks. \autoref{sec:primal} removes this hypothesis.

\begin{proof}[Proof of \autoref{cor:qp}]
Use the relation of \autoref{sec:cases}; $Z$ is computed with one inversion. The pair $w^*=(x^*,s^*)$ is a
solution with $\rho^*\le\rho_0$, so $\gamma=1$, and \autoref{thm:main} applies. The first block of
$Ex+Fs-e=\theta r^0$ is $Ax-b=\theta(\rho_0A\one-b)$. The second block says that $Z^\top$ annihilates
$(s-Gx-c)+\theta r_D$, where $r_D=\rho_0G\one+c-\rho_0\one$, so this vector equals $-A^\top y$ for some $y$,
found by solving a linear system. This proves the first display, and the LCP and LP cases are immediate.

For the second display put $v=\rho_0\one-x^*\in[0,\rho_0]^n$. Then
$\norm{Ax-b}_1=\theta\norm{Av}_1\le\theta\rho_0\sum_{i,j}|A_{ij}|$. Let
$(p,t)=(1-\theta)w^*+\theta w^0\in\cL_\theta$ and $u=x-p$. Because $(x,s)-(p,t)\in\cV$, we have $Au=0$ and
$\ip u{s-t}=u^\top Gu$, that is
\begin{equation}\label{eq:qpid}
u^\top Gu+\ip xt+\ip ps=\ip xs+\ip pt\le1.01\,n\theta\rho_0^2+n\theta\rho_0^2,
\end{equation}
because $\ip pt=\theta(1-\theta)\Bf(w^0,w^*)+\theta^2n\rho_0^2\le n\theta\rho_0^2$. Now $x-x^*=u+\theta v$,
and $\nabla q(x^*)=A^\top y^*+s^*$ with $A^\top y^*=Gx^*+c-s^*$, so, using $Au=0$ and $\ip{s^*}{x^*}=0$,
\begin{align*}
q(x)-q(x^*)&=\ip{\nabla q(x^*)}{x-x^*}+\tfrac12(x-x^*)^\top G(x-x^*)\\
&=\theta\ip{Gx^*+c-s^*}v+\ip{s^*}x+\tfrac12(u+\theta v)^\top G(u+\theta v).
\end{align*}
\emph{Upper bound.} $\tfrac12(u+\theta v)^\top G(u+\theta v)\le u^\top Gu+\theta^2v^\top Gv$, and
$\ip{s^*}x\le\ip tx$ because $t\ge s^*$ entrywise. By \eqref{eq:qpid},
$u^\top Gu+\ip xt\le2.01\,n\theta\rho_0^2$. Dropping $-\theta\ip{s^*}v\le0$,
\[
q(x)-q(x^*)\le\theta\big(\ip{G(x^*+\theta v)}v+\ip cv\big)+2.01\,n\theta\rho_0^2
\le\theta\,n\rho_0\big(n\rho_0\norm G_{\max}+\norm c_\infty+2.01\,\rho_0\big),
\]
because $0\le x^*+\theta v\le\rho_0\one$ and $0\le v\le\rho_0\one$.
\emph{Lower bound.} The last two terms of the identity are nonnegative, and
$\ip{Gx^*+c-s^*}v\ge-n\rho_0(n\rho_0\norm G_{\max}+\norm c_\infty+\rho_0)$.
\end{proof}

\subsection{A primal bound suffices}\label{sec:primal}

We prove \autoref{thm:primal}. The difficulty with \autoref{cor:qp} is that the multipliers of $Ax=b$, and
thus the dual slacks, are not bounded in terms of $R$. A problem whose only constraints are bounds on the
variables does not have this difficulty, so we replace the equality constraints by a penalty.

The proof has three steps. We scale the problem so that the objective and the constraints are of size
$1$ on the box. We add the penalty $\tfrac T2\norm{\widetilde Az-\tilde b}_2^2$ and write the result as a QP in standard
form. And we bound the dual slacks of this QP by an explicit number (\autoref{lem:dualbound}), so that
\autoref{cor:qp} applies. The weight $T$ has to be large, polynomial in $n/\varepsilon$, to make the
minimizer of the penalized problem nearly feasible. A large weight is harmless here, because the scale of
a problem enters the number of inversions only through a logarithm.

\paragraph{Normalization.} Let $\Omega=R\norm c_1+\tfrac12R^2\sum_{i,j}|G_{ij}|$ and
$\Sigma_A=R\sum_{i,j}|A_{ij}|+\norm b_1$, and suppose first that both are positive. Put $z=x/R$ and
\[
\tilde q(z)=\frac{q(Rz)}\Omega=\tfrac12z^\top\widetilde Gz+\tilde c^\top z,\qquad
\widetilde G=\frac{R^2G}\Omega,\quad\tilde c=\frac{Rc}\Omega,\qquad \widetilde A=\frac{RA}{\Sigma_A},\quad
\tilde b=\frac b{\Sigma_A}.
\]
Then $\tfrac12\sum_{i,j}|\widetilde G_{ij}|+\norm{\tilde c}_1=1$ and $\sum_{i,j}|\widetilde A_{ij}|+\norm{\tilde b}_1=1$.
Consequently, for $z\in[0,\zeta]^n$ with $\zeta\ge1$,
\begin{equation}\label{eq:norm}
-\zeta\le\tilde q(z)\le\zeta^2\qquad\text{and}\qquad\norm{\widetilde Az-\tilde b}_1\le\zeta .
\end{equation}
The point $z^*=x^*/R$ lies in $[0,1]^n$, satisfies $\widetilde Az^*=\tilde b$, and $\tilde q(z^*)=q(x^*)/\Omega$.

\paragraph{The penalized box problem.} Suppose $m\ge1$. Let $\delta\in(0,1]$, $T=7m/\delta^2\ge7$, and
\[
\Phi(z)=\tilde q(z)+\tfrac T2\norm{\widetilde Az-\tilde b}_2^2,\qquad z_T\in\arg\min\{\Phi(z):0\le z\le\one\}.
\]
Because $z^*$ is feasible for the box, $\Phi(z_T)\le\Phi(z^*)=\tilde q(z^*)$. In standard form, with a slack
$v=\one-z$, this is the convex QP
\[
\min\ \tfrac12(z,v)^\top G'(z,v)+c'^\top(z,v)\quad\text{subject to}\quad z+v=\one,\ \ z,v\ge0,
\]
with
\[
G'=\begin{pmatrix}\widetilde G+T\widetilde A^\top \widetilde A&0\\0&0\end{pmatrix},\qquad
c'=\begin{pmatrix}\tilde c-T\widetilde A^\top \tilde b\\0\end{pmatrix}.
\]
Its objective is $\Phi-\tfrac T2\norm{\tilde b}_2^2$, and its constraint matrix $(I\ \ I)$ has full row rank.

\begin{lemma}[Explicit dual bound]\label{lem:dualbound}
The standard-form problem has a primal solution $(z_T,\one-z_T)$ and dual slacks $(s,\mu)\ge0$,
complementary to it, with all entries of $z_T$, $\one-z_T$, $s$, $\mu$ at most $\rho_0:=3+T$. Moreover
$\max_{i,j}|G'_{ij}|\le2+T$ and $\norm{c'}_\infty\le1+T$.
\end{lemma}
\begin{proof}
Let $\nabla=\nabla\Phi(z_T)=\widetilde Gz_T+\tilde c+T\widetilde A^\top(\widetilde Az_T-\tilde b)$. With the multiplier
$y=\min\{\nabla,0\}$ of $z+v=\one$, the dual slacks are $s=\nabla-y=\max\{\nabla,0\}$ for $z$ and
$\mu=-y=\max\{-\nabla,0\}$ for $v$. Optimality of $z_T$ on the box says that $\nabla_i>0$ implies
$(z_T)_i=0$ and $\nabla_i<0$ implies $(z_T)_i=1$, which is complementarity. For the size,
$|(\widetilde Gz_T)_i|\le\sum_j|\widetilde G_{ij}|\le2$, $|\tilde c_i|\le1$, and
$|(\widetilde A^\top r)_i|\le\max_k|\widetilde A_{ki}|\,\norm r_1\le1$ for $r=\widetilde Az_T-\tilde b$, by \eqref{eq:norm}. So
$\norm\nabla_\infty\le3+T$. Finally $|\widetilde G_{ij}|\le2$,
$|(\widetilde A^\top \widetilde A)_{ij}|\le\max_k|\widetilde A_{ki}|\sum_k|\widetilde A_{kj}|\le1$ and $|(\widetilde A^\top \tilde b)_i|\le\max_k|\widetilde A_{ki}|\,\norm{\tilde b}_1\le1$.
\end{proof}

\begin{proof}[Proof of \autoref{thm:primal}]
Apply \autoref{cor:qp}, in dimension $2n$, to the standard-form problem with $\rho_0=3+T$ and
\[
\theta=\frac\delta{6.02\,n^2\rho_0^3};
\]
this takes an expected number $O(1+\log(1/\theta))$ of inversions. It returns
$(z,v)>0$ with $z+v-\one=\theta(2\rho_0-1)\one$, so that $0<z<(1+2\theta\rho_0)\one\le1.01\cdot\one$
(because $2\theta\rho_0\le1/(3.01\rho_0^2)$ and $\rho_0\ge10$), and with
\begin{align*}
\big|\Phi(z)-\Phi(z_T)\big|&\le\theta\cdot2n\rho_0\big(2n\rho_0(2+T)+(1+T)+2.01\rho_0\big)\\
&\le\theta\cdot2n\rho_0^2\,(2n\rho_0+3.01)\le6.02\,n^2\rho_0^3\,\theta=\delta,
\end{align*}
where we used \autoref{lem:dualbound}, $2+T\le\rho_0$, $1+T\le\rho_0$ and $\rho_0\ge3$. Thus
$\Phi(z)\le\Phi(z_T)+\delta\le\tilde q(z^*)+\delta$, which gives both conclusions. First,
$\tilde q(z)\le\tilde q(z^*)+\delta$. Second, by \eqref{eq:norm} with $\zeta=1.01$,
\[
\tfrac T2\norm{\widetilde Az-\tilde b}_2^2\le\tilde q(z^*)+\delta-\tilde q(z)\le1+1+1.01,
\]
so that $\norm{\widetilde Az-\tilde b}_1\le\sqrt m\,\norm{\widetilde Az-\tilde b}_2\le\sqrt{6.02\,m/T}<\delta$.
Let $\hat x=Rz$. Then $q(\hat x)\le q(x^*)+\delta\Omega$ and $\norm{A\hat x-b}_1\le\delta\Sigma_A$. Take
$\delta=\varepsilon/n^2$: because $\Omega\le nR\norm c_\infty+\tfrac12n^2R^2\norm G_{\max}$, this is the claim. The expected number of
inversions is $O(1+\log(1/\theta))=O(1+\log(n/\varepsilon))$, because $\rho_0=3+7mn^4/\varepsilon^2$ and
$m\le n$; forming $\widetilde A^\top \widetilde A$ costs $O(1)$ products of $n\times n$ matrices, once.

If $\Omega=0$ the objective vanishes and the same argument applies with $\tilde q=0$. If $\Sigma_A=0$
then, because $R>0$, we have $A=0$ and $b=0$; there are no constraints, and we apply the argument with
$T=0$ and $\rho_0=3$, where only the bound $\tilde q(z)\le\tilde q(z^*)+\delta$ is needed.
\end{proof}

The reduction costs constants: it doubles the dimension and multiplies the number of inversions by a
constant.

\section{Applications: empirical risk minimization}\label{sec:erm}

Many problems of regression and classification are convex QPs in disguise, and \autoref{thm:primal}
applies to them. This section records three consequences. The first covers all losses that are piecewise
linear or quadratic. The second is the kernel support vector machine, where no bound on the data is
needed. The third is logistic regression, which is not a QP; we reduce it to a linear program with a
polylogarithmic number of auxiliary variables per sample. The proofs use \autoref{thm:primal} as a black
box.

\paragraph{Setting and notation.} There are $m$ samples with feature vectors $\phi_i\in\R^p$ and
responses $y_i\in\R$ (labels $y_i\in\{-1,+1\}$ for classification), and a vector of coefficients
$\vartheta\in\R^p$. The problem is
\begin{equation}\label{eq:erm}
\min_{\vartheta\in\R^p}\ \mathcal F(\vartheta),\qquad
\mathcal F(\vartheta)=\sum_{i=1}^m\ell_i\big(\ip{\phi_i}\vartheta\big)+\lambda_1\norm\vartheta_1
+\frac{\lambda_2}2\norm\vartheta_2^2,
\end{equation}
with convex losses $\ell_i:\R\to\R$ and $\lambda_1,\lambda_2\ge0$. We write
$B=\max_i\norm{\phi_i}_1$ and $Y=\max\{1,\max_i|y_i|\}$. In this section and in Appendix~\ref{sec:lift} the
letters $m$, $p$, $y$, $t$ and $u$ have the meaning given here, and $n$ is the number of variables of the
QP to which \autoref{thm:primal} is applied. Lee, Song and Zhang \cite{LSZ19} treat \eqref{eq:erm} for
general losses with self-concordant barriers of the epigraphs; their parameter $n$ is of order $m+p$, as
is ours.

\subsection{A comparator form of \autoref{thm:primal}}

\autoref{thm:primal} compares its output with an optimal solution that is bounded by $R$. For the
applications it is convenient to compare with an arbitrary feasible point. Then no optimal solution has
to be bounded, or to exist.

\begin{lemma}[Comparator form]\label{lem:comparator-qp}
Consider $\min\{q(z):Az=b,\ z\ge0\}$ with $q(z)=\tfrac12z^\top Gz+c^\top z$, $G\succeq0$ and
$A\in\R^{l\times n_0}$, $l\le n_0$. Let $R>0$ be given, and let $z^\circ$ be a feasible point with
$\norm{z^\circ}_\infty\le R$. For every $\varepsilon\in(0,1)$ one can compute $\hat z>0$ with
\[
q(\hat z)\le q(z^\circ)+\varepsilon\big(R\norm c_\infty+R^2\norm G_{\max}\big)\qquad\text{and}\qquad
\norm{A\hat z-b}_1\le\varepsilon\Big(R\Big(\sum_{i,j}|A_{ij}|+3n_0\Big)+\norm b_1\Big)
\]
in expected time $O\big((n^{\omega+o(1)}+n^2\log n)\log(n/\varepsilon)\big)$, where $n=2n_0$.
\end{lemma}
\begin{proof}
Add variables $z'\in\R^{n_0}$ and the rows $z+z'=R\one$. The new QP has $2n_0$ variables and
$l+n_0\le2n_0$ rows. Its feasible region contains $(z^\circ,R\one-z^\circ)$ and lies in $[0,R]^{2n_0}$.
So it is compact, an optimal solution exists, its entries are at most $R$, and its value is at most
$q(z^\circ)$. Apply \autoref{thm:primal}. The new constraint matrix has entry sum
$\sum_{i,j}|A_{ij}|+2n_0$, the new right-hand side has $\ell_1$ norm $\norm b_1+n_0R$, and $G$ and $c$ are
padded with zeros.
\end{proof}

\subsection{Piecewise linear-quadratic losses}

A convex loss $\ell$ has a \emph{one-row lift} if
\begin{equation}\label{eq:lift}
\ell(t)=\min\big\{\psi(u):\ u\in\R^j_{\ge0},\ \ \epsilon\,t+\ip\nu u=\mu\big\}
\end{equation}
with a convex quadratic function $\psi$, a sign $\epsilon\in\{-1,+1\}$, a vector $\nu$ with entries in
$\{-1,0,+1\}$, and $\mu\in\R$. \autoref{tab:lifts} lists six losses with such lifts. In each line the
formula is checked by minimizing over $u$ for a fixed $t$; for the Huber loss
$H_\chi(r)=\min_a\{\tfrac12a^2+\chi|r-a|\}$. At the minimizer the entries of $u$ are at most $|t-y|$ for
the regression losses and at most $1+|t|$ for the two hinge losses. All six losses are nonnegative.

\begin{table}[t]
\caption{One-row lifts \eqref{eq:lift}. The response or label is $y$. The quantile loss of level
$\pi\in(0,1)$ is $q_\pi(r)=\max\{\pi r,(\pi-1)r\}$, and $H_\chi$ is the Huber loss with threshold $\chi>0$.
The last column gives the property that \autoref{lem:rounding} uses; ``smooth'' means that $\ell'$ is
$1$-Lipschitz.}\label{tab:lifts}
\centering\small\setlength{\tabcolsep}{2.5pt}
\begin{tabular}{@{}llll@{}}
\toprule
loss $\ell(t)$ & $\psi(u)$ & row & property\\
\midrule
squared, $\tfrac12(t-y)^2$ & $\tfrac12(u_1-u_2)^2$ & $t-u_1+u_2=y$ & smooth\\
absolute, $|t-y|$ & $u_1+u_2$ & $t-u_1+u_2=y$ & $1$-Lipschitz\\
quantile, $q_\pi(y-t)$ & $(1-\pi)u_1+\pi u_2$ & $t-u_1+u_2=y$ & $1$-Lipschitz\\
hinge, $\max\{0,1-yt\}$ & $u_1$ & $yt+u_1-u_2=1$ & $1$-Lipschitz\\
squared hinge, $\tfrac12\max\{0,1-yt\}^2$ & $\tfrac12u_1^2$ & $yt+u_1-u_2=1$ & smooth\\
Huber, $H_\chi(t-y)$ & $\tfrac12(u_1-u_2)^2+\chi(u_3+u_4)$ & $t-u_1+u_2-u_3+u_4=y$ & $\chi$-Lipschitz\\
\bottomrule
\end{tabular}
\end{table}

\autoref{thm:primal} returns a point that satisfies the rows only approximately. The next lemma says what
a row residual costs.

\begin{lemma}[Rounding]\label{lem:rounding}
Let $\ell$ have the one-row lift \eqref{eq:lift}, let $t\in\R$ and $u\ge0$ be arbitrary, and put
$r=\epsilon\,t+\ip\nu u-\mu$.
\begin{enumerate}
\item[(i)] If $\ell$ is $L$-Lipschitz, then $\ell(t)\le\psi(u)+L|r|$.
\item[(ii)] If $\ell\ge0$ and $\ell'$ is $1$-Lipschitz, then
$\ell(t)\le\psi(u)+\sqrt{2\psi(u)}\,|r|+\tfrac12r^2$.
\end{enumerate}
\end{lemma}
\begin{proof}
The number $t'=t-\epsilon r$ satisfies the row with the same $u$, so $\ell(t')\le\psi(u)$, and
$|t-t'|=|r|$. This gives (i). For (ii), $\ell(t)\le\ell(t')+|\ell'(t')|\,|r|+\tfrac12r^2$, and
$\ell'(t')^2\le2\ell(t')$ because $0\le\ell(t'-\ell'(t'))\le\ell(t')-\tfrac12\ell'(t')^2$. The right-hand
side increases with $\ell(t')$, and $\ell(t')\le\psi(u)$.
\end{proof}

\begin{theorem}[Piecewise linear-quadratic losses]\label{thm:plq}
In \eqref{eq:erm} let every $\ell_i$ be one of the six losses of \autoref{tab:lifts}, with its own $y_i$,
$\pi_i$ and $\chi_i$. Let $\varrho>0$ be given, and put $R=(1+B)\varrho+Y$, $L=\max\{1,\max_i\chi_i\}$,
\[
S_{\mathrm o}=R\max\{\lambda_1,L\}+R^2\max\{\lambda_2,1\},\qquad
S_{\mathrm f}=R\Big(2\sum_i\norm{\phi_i}_1+4m+3n_0\Big)+\sum_i|y_i|+m,
\]
where $n_0\le2p+4m$ is the number of variables of the lifted problem, and
$\Lambda=S_{\mathrm o}+\big(L+\sqrt{2(\mathcal F(0)+S_{\mathrm o})}+S_{\mathrm f}\big)S_{\mathrm f}$. For
every $\delta\in(0,\Lambda)$ one can compute $\hat\vartheta\in\R^p$ with
\[
\mathcal F(\hat\vartheta)\le\min\{\mathcal F(\vartheta):\ \norm\vartheta_\infty\le\varrho\}+\delta
\]
in expected time
\[
O\Big(\big(n^{\omega+o(1)}+n^2\log n\big)\,\log\frac{n\Lambda}\delta\Big),\qquad n=2n_0\le4p+8m.
\]
\end{theorem}
\begin{proof}
\emph{The lifted QP.} Its variables are $z=(\vartheta^+,\vartheta^-,u_1,\dots,u_m)\ge0$, with
$\vartheta=\vartheta^+-\vartheta^-$. Its objective is
\[
q(z)=\lambda_1\ip\one{\vartheta^++\vartheta^-}+\frac{\lambda_2}2\norm{\vartheta^+-\vartheta^-}_2^2
+\sum_i\psi_i(u_i),
\]
and its $m$ rows are $\epsilon_i\ip{\phi_i}{\vartheta^+-\vartheta^-}+\ip{\nu_i}{u_i}=\mu_i$. For every
feasible $z$ we have $q(z)\ge\mathcal F(\vartheta^+-\vartheta^-)$. The entries of $c$ are at most
$\max\{\lambda_1,L\}$ and those of $G$ at most $\max\{\lambda_2,1\}$ in absolute value, so
$R\norm c_\infty+R^2\norm G_{\max}\le S_{\mathrm o}$. The constraint matrix has entry sum at most
$2\sum_i\norm{\phi_i}_1+4m$, and the right-hand side has $\ell_1$ norm at most $\sum_i|y_i|+m$.

\emph{The comparator.} Let $\vartheta^\circ$ minimize $\mathcal F$ over the box
$\norm\vartheta_\infty\le\varrho$; then $\mathcal F(\vartheta^\circ)\le\mathcal F(0)$. Let $z^\circ$
consist of the positive and negative parts of $\vartheta^\circ$ and of the minimizers $u_i$ of the lifts.
It is feasible, $q(z^\circ)=\mathcal F(\vartheta^\circ)$, and $\norm{z^\circ}_\infty\le R$, because
$|\ip{\phi_i}{\vartheta^\circ}|\le B\varrho$.

\emph{Rounding.} Apply \autoref{lem:comparator-qp} with $\varepsilon=\delta/\Lambda$, and let
$\hat\vartheta=\hat\vartheta^+-\hat\vartheta^-$. The penalty of $\hat\vartheta$ is at most the
corresponding part of $q(\hat z)$, because $|\hat\vartheta_j|\le\hat\vartheta^+_j+\hat\vartheta^-_j$ and
the quadratic part is the same. Let $r\in\R^m$ be the vector of row residuals of $\hat z$; then
$\norm r_2\le\norm r_1\le\varepsilon S_{\mathrm f}$. Let $\Psi=\sum_i\psi_i(\hat u_i)$, so that
$\Psi\le q(\hat z)\le\mathcal F(0)+S_{\mathrm o}$. By \autoref{lem:rounding} and the Cauchy--Schwarz
inequality,
\[
\sum_i\ell_i\big(\ip{\phi_i}{\hat\vartheta}\big)\le\Psi+L\norm r_1+\sqrt{2\Psi}\,\norm r_2+\tfrac12\norm r_2^2 .
\]
Thus $\mathcal F(\hat\vartheta)\le q(\hat z)+\big(L+\sqrt{2(\mathcal F(0)+S_{\mathrm o})}+S_{\mathrm f}\big)
\varepsilon S_{\mathrm f}\le\mathcal F(\vartheta^\circ)+\varepsilon\Lambda$.
\end{proof}

The theorem covers the lasso and the elastic net (squared loss), support vector machines with the hinge
or the squared hinge loss and a ridge penalty, Huber regression, and quantile regression. Penalty weights
that depend on the coordinate, for example no penalty on an intercept, are treated in the same way. The
number $\Lambda$ is polynomial in the data, in $\varrho$ and in the penalty weights, and it enters only
through a logarithm. The dimension $n=O(m+p)$ is the parameter of \cite{LSZ19} for the same problem. For
the squared loss one can also expand the square: the lasso is then a QP with $2p$ variables whose matrix
contains the Gram matrix of the features.

\subsection{Kernel support vector machines}

The dual of a support vector machine has a bounded feasible region, so \autoref{thm:primal} applies
without any assumption on the data.

\begin{corollary}[Kernel SVM]\label{cor:svm}
Let $K\in\R^{m\times m}$ be a positive semidefinite kernel matrix, $y\in\{-1,+1\}^m$, and $c_0>0$.
Consider
\[
\min\big\{D(\nu):\ 0\le\nu\le c_0\one,\ \ip y\nu=0\big\},\qquad
D(\nu)=\tfrac12\sum_{i,j}y_iy_jK_{ij}\nu_i\nu_j-\ip\one\nu ,
\]
with optimal value $D^*$. For every $\varepsilon\in(0,1)$ one can compute $\hat\nu>0$ with
\[
D(\hat\nu)\le D^*+\varepsilon\,c_0\big(1+c_0\norm K_{\max}\big)\qquad\text{and}\qquad
\sum_i\max\{0,\hat\nu_i-c_0\}+|\ip y{\hat\nu}|\le4\,\varepsilon\,c_0m
\]
in expected time $O\big((m^{\omega+o(1)}+m^2\log m)\log(m/\varepsilon)\big)$.
\end{corollary}
\begin{proof}
With a slack $v=c_0\one-\nu$ the problem is a QP in standard form with $2m$ variables and $m+1$ rows:
$\nu+v=c_0\one$ and $\ip y\nu=0$. The feasible region contains $(0,c_0\one)$ and lies in $[0,c_0]^{2m}$,
so an optimal solution exists and is bounded by $R=c_0$. The entries of the matrix of the objective are
$\pm K_{ij}$ or $0$, and those of its vector are $-1$ or $0$. The constraint matrix has entry sum $3m$,
and the right-hand side has $\ell_1$ norm $c_0m$. Apply \autoref{thm:primal}; its second guarantee
bounds $\norm{\hat\nu+\hat v-c_0\one}_1+|\ip y{\hat\nu}|$, and $\hat v>0$.
\end{proof}

The input, a dense kernel matrix, has $m^2$ entries, so the further time per inversion is nearly linear in
the size of the input.

\paragraph{Structured instances and lower bounds.} Gu, Song and Zhang \cite{GSZ25} study the same QP when
the matrix of the objective has low rank. For a QP with $n$ variables, $l$ equality constraints and an
objective matrix of rank $k$ they give time $\Otil(n(k+l)^{(\omega+1)/2}\log(n/\varepsilon))$ with a
short-step method, hence $\Otil(mp^{(\omega+1)/2}\log(m/\varepsilon))$ for a linear SVM with $m$ samples
and $p\le m$ features, and $m^{1+o(1)}\log(1/\varepsilon)$ for the Gaussian kernel when the dimension is
$O(\log m)$ and the squared radius of the data is $o(\log m/\log\log m)$. For such instances their bounds
are much smaller than ours. \autoref{cor:svm} and \autoref{thm:plq} are for instances without this
structure. There the same authors, extending \cite{BIS17}, show that under the strong exponential time
hypothesis a Gaussian kernel SVM with squared radius $\Omega(\log^6m)$ cannot be solved to accuracy
$\exp(-\Theta(\log^2m))$ in time $m^{2-\Omega(1)}$, also in the soft-margin form of \autoref{cor:svm}. So
no algorithm improves on the further time $O(m^2\log m)$ per inversion of \autoref{cor:svm} by more than
a factor $m^{o(1)}$, and what remains above the lower bound is the cost of the inversions.

\subsection{Logistic regression}

The logistic loss $\ell(t)=\log(1+e^{-t})$ is not piecewise quadratic, and a piecewise-linear
approximation with accuracy $\delta$ needs of the order of $\delta^{-1/2}$ pieces. An \emph{extended}
formulation needs far fewer variables. The epigraph condition $v\ge\ell(t)$ is equivalent to
$e^{-t-v}+e^{-v}\le1$. We approximate $e^x$ for $x\le0$ by $(1+x/2^k)^{2^k}$, that is, by $k$ squarings,
and each squaring by a linear program with $k$ auxiliary variables, which represents a piecewise-linear
interpolant of the square with $2^k$ pieces. Extended polyhedral approximations of this kind go back to
Ben-Tal and Nemirovski \cite{BTN01}; the representation of the square is that of \cite{Yarotsky17}, and
\cite{YeXie21} study approximations of the exponential cone. Appendix~\ref{sec:lift} gives the construction and
proves that it is robust: a small violation of its rows changes the loss by little.

\begin{theorem}[Logistic regression]\label{thm:logistic}
In \eqref{eq:erm} let $\ell_i(t)=\log(1+e^{-y_it})$ with $y_i\in\{-1,+1\}$. Let $\varrho>0$ and
$\delta\in(0,1]$ be given, and put
\[
k=\Big\lceil\log_2\frac{3m}\delta\Big\rceil+1,\qquad n_0=2p+m(6k^2+4k+10),\qquad R=3+(1+2B)\varrho,
\]
$S_{\mathrm o}=R\max\{1,\lambda_1\}+R^2\lambda_2$,
$S_{\mathrm f}=R\big(2^{1-k}\sum_i\norm{\phi_i}_1+8n_0\big)+2n_0$ and
$\Lambda=S_{\mathrm o}+m^2S_{\mathrm f}$. One can compute $\hat\vartheta\in\R^p$ with
\[
\mathcal F(\hat\vartheta)\le\min\{\mathcal F(\vartheta):\ \norm\vartheta_\infty\le\varrho\}+\delta
\]
in expected time
\[
O\Big(\big(n^{\omega+o(1)}+n^2\log n\big)\,\log\frac{n\Lambda}\delta\Big),\qquad
n=2n_0=O\Big(p+m\log^2\frac m\delta\Big).
\]
\end{theorem}

No minimizer of $\mathcal F$ has to exist, so linearly separable data are allowed. For
$\delta\ge m^{-O(1)}$ the time is $(m+p)^{\omega+o(1)}$ up to logarithmic factors, with a logarithmic
dependence on $\varrho$, on $B$ and on the penalty weights. For smaller $\delta$ the dimension of the
matrices grows with $\log^2(1/\delta)$: the theorem gives $O(\log(n\Lambda/\delta))$ inversions, but of
matrices of this larger size. A long step that works on the logistic loss directly, with matrices of size
$m+p$, would need a solver for the entropic analogue of the fixed-point equation
(\autoref{sec:discussion}).

\section{How long can a step be?}\label{sec:drift}

By \autoref{thm:log}(a), the cost of a step is governed by the drift $\norm a_1$ of its frame. This
section studies how the drift depends on the frame, for frames that are built from the current point $x$
and the ratio $\rho$ of the step. It answers three questions. How good is the best frame that knows only
$\rho$? It is $\sqrt\rho\,x$, with drift of order $n/\sqrt\rho$, and no scalar multiple of $x$ does
better (\autoref{prop:drift}(a), \autoref{rem:tight}). What does a frame gain if it knows which
coordinates shrink? Beyond a term $O(n)$, it pays only for the coordinates that it has put on the wrong
side (\autoref{prop:drift}(b)). And what is the drift of a frame that gives every coordinate its own exponent?
It is a hyperbolic sine of the accumulated error of the exponents (\autoref{prop:exponents}). The last
subsection finds the right partition with one probe, and this proves \autoref{thm:jump}. In this section
$\cL$ is a monotone affine relation that contains a positive point, so all its centres exist
(\autoref{lem:exist}).

\subsection{Frames built from the current point}\label{sec:scalar}

The picture behind the next proposition is the following. From the $\tau$-centre to the $\rho\tau$-centre
every product $x_is_i$ falls by the factor $\rho$, so $(x'_i/x_i)(s'_i/s_i)=\rho$: in every coordinate
the fall is shared between $x_i$ and $s_i$. Monotonicity bounds the sum of all the ratios $x'_i/x_i$ and
$s'_i/s_i$ by about $2n$ (\eqref{eq:l1} below), so on average no component grows. What monotonicity does
not tell is how the fall is shared in each coordinate, and a frame is a guess of exactly this. The frame
$x$ guesses that $s_i$ takes all of the fall, the frame $\rho x$ that $x_i$ takes all of it, and the
frame $\sqrt\rho\,x$ that they share it equally.

\begin{proposition}[Drift bounds]\label{prop:drift}
Let $w=(x,s)\in\cL$ with $x,s>0$ and $|x_is_i/\tau-1|\le\beta<1$, let $\rho\in(0,1]$ and let $w'=(x',s')$
be the $\rho\tau$-centre of $\cL$. Then
\begin{equation}\label{eq:l1}
\sum_i\Big(\frac{x'_i}{x_i}+\frac{s'_i}{s_i}\Big)\le\frac{n(1+\beta+\rho)}{1-\beta}.
\end{equation}
\begin{enumerate}
\item[(a)] For the frame $d=\sqrt\rho\,x$:\quad
$\norm a_1\le\dfrac{(1+\beta)\,n(1+\beta+\rho)}{(1-\beta)\sqrt\rho}$; and if $\beta=0$, then
$\norm a_1\le n(1-\rho)/\sqrt\rho$.
\item[(b)] For a partition $B\sqcup\Bc=[n]$ and the frame $d_B=x_B$, $d_{\Bc}=\rho x_{\Bc}$:
\[
\norm a_1\le\frac1{1-\beta}\Big((1+\beta)\,n(1+\beta+\rho)+\sum_{i\in B}\frac{x_i}{x'_i}
+\sum_{i\in\Bc}\frac{s_i}{s'_i}\Big).
\]
\end{enumerate}
\end{proposition}
\begin{proof}
By \eqref{eq:mono}, $\Bf(w,w')\le\Q(w)+\Q(w')\le n\tau(1+\beta+\rho)$. Because
$x'_is_i=(x'_i/x_i)x_is_i\ge(1-\beta)\tau\,x'_i/x_i$ and likewise for $s'$, \eqref{eq:l1} follows. In all
cases $|a_i|\le x'_i/d_i+d_i/x'_i$, and we use $x_i/x'_i=x_is'_i/(\rho\tau)$, which lies between
$(1-\beta)(s'_i/s_i)/\rho$ and $(1+\beta)(s'_i/s_i)/\rho$.
(a) $x'_i/d_i=(x'_i/x_i)/\sqrt\rho$ and $d_i/x'_i=\sqrt\rho\,x_i/x'_i\le(1+\beta)(s'_i/s_i)/\sqrt\rho$;
sum and use \eqref{eq:l1}. If $\beta=0$ then $g_i:=\sqrt{a_i^2+4}=x'_i/d_i+d_i/x'_i$ has
$\sum_ig_i\le n(1+\rho)/\sqrt\rho$, and $|a_i|=\sqrt{g_i^2-4}$ is a concave function of $g_i\ge2$, so
$\norm a_1\le n\sqrt{(1+\rho)^2/\rho-4}=n(1-\rho)/\sqrt\rho$.
(b) For $i\in B$, $x'_i/d_i=x'_i/x_i$ and $d_i/x'_i=x_i/x'_i$. For $i\in\Bc$,
$d_i/x'_i=\rho x_i/x'_i\le(1+\beta)s'_i/s_i$ and $x'_i/d_i=x'_i/(\rho x_i)\le(1-\beta)^{-1}s_i/s'_i$.
Sum and use \eqref{eq:l1}.
\end{proof}

In (b) only the ratios $x_i/x'_i$ on $B$ and $s_i/s'_i$ on $\Bc$ have to be paid for: the opposite ratios
are bounded in sum by \eqref{eq:l1}, for every $\rho$.

\begin{remark}[Sharpness and minimax optimality of (a)]\label{rem:tight}
For the relation $\{s=\one\}$ ($E=0$, $F=I$, $e=\one$) the $\tau$-centre is $x=\tau\one$, so
$x'/x=\rho\one$ and the frame $\sqrt\rho\,x$ has $\norm a_1=n(1-\rho)/\sqrt\rho$: the bound of (a) for
$\beta=0$ is attained. In this example the frame $x$ has drift $n(1-\rho^2)/\rho$ and the frame $\rho x$
has drift $0$, and for the relation $\{x=\one\}$ the roles of $x$ and $\rho x$ are exchanged. For a
scalar $c>0$ the frame $c\,x$ has drift $n|c/\rho-\rho/c|$ on the first example and $n|1/c-c|$ on the
second; the larger of the two is minimized at $c=\sqrt\rho$. So no rule that chooses one scalar multiple
of $x$ from $\rho$ alone has drift $o(n/\sqrt\rho)$ on both examples as $\rho\downarrow0$. Doing better
requires information about which coordinates move.
\end{remark}

\begin{corollary}[Inversions versus first-order work]\label{cor:tradeoff}
Let $(x,s)\in\cL$ be positive with $|x_is_i/\tau-1|\le0.02$, let $\kappa\ge1$ and let $K\ge1$ be an integer.
A positive point of $\cL$ with $|x_is_i/(\tau/\kappa)-1|\le10^{-5}$ can be computed with $K$ inversions
and $O\big(n^2\kappa^{1/K}\log(n\kappa^{1/K})\big)$ further expected time per inversion, that is, in
expected time $O\big(K\,(n^{\omega+o(1)}+n^2\kappa^{1/K}\log(n\kappa^{1/K}))\big)$.
\end{corollary}
\begin{proof}
Take $K$ steps of ratio $\rho=\kappa^{-1/K}$ with the frame $d=\sqrt\rho\,x$. By
\autoref{prop:drift}(a) with $\beta=0.02$, $\norm a_1\le2.11\,n/\sqrt\rho$, so the procedure of \autoref{lem:adaptive}, used as in the proof of \autoref{thm:log}(a), takes time
$O(N_a^2\log N_a)$ with $N_a\le4.22\,n/\sqrt\rho$, and the point returned satisfies the hypothesis of the
next step.
\end{proof}

For $K=1$ this is a method that factors once and pays $\Otil(n^2\kappa)$, the regime of ADMM-type methods
\cite{ABIP}; for $K=\Theta(\log\kappa)$ it is the regime of \cite{JKZ26}.

\subsection{Exponents}

A frame of the form $x\circ\rho^\alpha$ predicts that the coordinate $x_i$ moves like $\tau^{\alpha_i}$
during the step. The next proposition compares this prediction with the true exponent of the central
path, $\epsilon_i=\mathrm d\log x_i/\mathrm d\log\tau$, for which it gives a closed formula. The result is
an identity, not a bound: the solution of the frame equation is $-2\sinh$ of the error of the exponent,
integrated over the step in logarithmic scale. So an error in the exponents is harmless as long as the
error times the length $\log(1/\rho)$ of the step is $O(1)$, and it costs exponentially after that.

\begin{proposition}[Drift and exponents]\label{prop:exponents}
Let $\tau\mapsto(x(\tau),s(\tau))$ be the central path of $\cL$ and let
$\epsilon(\tau)=\mathrm d\log x(\tau)/\mathrm d\log\tau\in\R^n$ be its vector of exponents. Then
\[
\epsilon(\tau)=\tfrac12\big(\one+C_{x(\tau)}\one\big),
\]
where $C_{x(\tau)}$ is the matrix of \autoref{thm:frame} for the frame $d=x(\tau)$ and $\tau'=\tau$
(for LP, $\epsilon=\Pi\one$ with $\Pi$ the projection onto $\ker(AX)$). Let $\rho\in(0,1]$,
$L=\log(1/\rho)$, $\alpha\in\R^n$, and $d=x(\tau)\circ\rho^{\alpha}$. Then the solution of the frame equation
for the target $\rho\tau$ is
\[
a_i=-2\sinh\Big(\int_0^L\big(\epsilon_i(\tau e^{-\ell})-\alpha_i\big)\,\mathrm d\ell\Big),
\qquad\text{so}\qquad
\norm a_1\le2\sum_i\sinh\Big(L\sup_{0\le\ell\le L}\big|\epsilon_i(\tau e^{-\ell})-\alpha_i\big|\Big).
\]
\end{proposition}
\begin{proof}
The path is differentiable because $\Phi$ in \autoref{lem:exist} is a local diffeomorphism. Write
$\dot{}$ for $\mathrm d/\mathrm d\log\tau$, $\dot x=x\circ\epsilon$ and $\dot s=s\circ\epsilon'$.
Differentiating $x\circ s=\tau\one$ gives $\epsilon+\epsilon'=\one$, and $(\dot x,\dot s)\in\cV$. In the
frame $d=x$, $\tau'=\tau$, the scaled direction is $(D^{-1}\dot x,D\dot s/\tau)=(\epsilon,\epsilon')$,
because $x\circ s=\tau\one$. By \autoref{lem:cayley} applied to the scaled direction space, the unique
pair in it with sum $\one$ has difference $C_x\one$; thus $\epsilon=\frac12(\one+C_x\one)$. For the second
claim, $\log(x_i(\rho\tau)/d_i)=\log x_i(\rho\tau)-\log x_i(\tau)+\alpha_iL
=-\int_0^L(\epsilon_i(\tau e^{-\ell})-\alpha_i)\,\mathrm d\ell$, and $a_i=2\sinh\log(x'_i/d_i)$ by
\autoref{thm:frame}.
\end{proof}

The frame $x$ of \cite{JKZ26} is $\alpha=0$, the frame $\sqrt\rho\,x$ is $\alpha=\frac12\one$, and the
partition frame is $\alpha=\one_{\Bc}$. For the \emph{tangent frame} $\alpha=\epsilon(\tau)$, which costs
one extra inversion, the proposition gives $\norm a_1\le2\sum_i\sinh(L\,\mathrm{osc}_i)$ with
$\mathrm{osc}_i=\sup_{0\le\ell\le L}|\epsilon_i(\tau e^{-\ell})-\epsilon_i(\tau)|$; so from an exact
centre a step of length $L=\log(1/\rho)$ costs two inversions and $\Otil(n^2)$ further time whenever all
exponents move by at most $1/L$ along the step. The
statement is about an exact centre: the points our algorithms return are central only up to relative error
$10^{-5}$, and an error $\delta$ in the exponents is multiplied by $L$ inside the hyperbolic sine. Also,
the tangent frame does not subsume the partition frame: on a segment where the partition frame has small
drift, the exponents at its start need not be close to $0$ or $1$. (For $n=1$ and $s=x-1$ one has
$\epsilon(1)\approx0.28$ although $x$ changes by less than a factor $1.62$ on $\tau\in(0,1]$.) The next
subsection removes the need to know a partition in a different way.

\subsection{Long jumps without a known partition}

We state the result on long jumps and then explain the idea of its proof.

\begin{theorem}[Long jump without a known partition]\label{thm:jump}
Let $\cL$ be a monotone affine relation and $(x,s)\in\cL$ a positive point with $|x_is_i/\tau-1|\le0.02$.
Let $\rho\in(0,1]$, let $(x',s')$ be the $\rho\tau$-centre of $\cL$, and let
\[
\Gamma=\max\Big\{1,\ \frac1n\sum_{i=1}^n\min\Big\{\frac{x_i}{x'_i},\frac{s_i}{s'_i}\Big\}\Big\}.
\]
Given $\cL$, $(x,s)$, $\tau$ and $\rho$, but not $\Gamma$, one can compute a positive point of $\cL$ with
$|x_is_i/(\rho\tau)-1|\le10^{-5}$ in expected time
\[
O\big((n^{\omega+o(1)}+n^2\log n)\,\log(n\Gamma)\big),
\]
which does not depend on $\rho$. More precisely, the algorithm uses an expected number $O(\log(n\Gamma))$ of
inversions and $O(n^2\log n)$ further time per inversion.
\end{theorem}

The quantity $\Gamma$ depends only on the two endpoints. It is at most $1.01/\sqrt\rho$ always, because the
smaller of two numbers is at most their geometric mean and
$(x_i/x'_i)(s_i/s'_i)=x_is_i/(\rho\tau)\le1.02/\rho$. So the theorem never needs more than
$O(\log n+\log(1/\rho))$ inversions. And $\Gamma$ is $O(1)$ when every coordinate has, on average, one of
$x_i$, $s_i$ that does not shrink by more than a constant factor. This holds along a polarized segment in
the sense of \cite{ADLNV22}, for jumps from its first point, and near a strictly complementary solution
(\autoref{cor:jump}). No partition is given to the algorithm.

The proof needs a frame with small drift for a jump of arbitrary ratio $\rho$. By
\autoref{prop:drift}(b) the partition frame is such a frame, if we know for every coordinate whether
$x_i$ or $s_i$ takes the fall. The idea is to look. We go a short way down the central path, to a probe
point at the parameter $\eta\tau$, where $\eta$ is polynomially small in $n$ and in a guess $\Gamma_0$ of $\Gamma$
but does not depend on $\rho$. At the probe we compare how far $x_i$ and $s_i$ have fallen. Under the
hypothesis $\Gamma\le \Gamma_0$, the one that falls in the end has already fallen much further than the other one
ever will, so the comparison is right for every coordinate (\autoref{lem:classify},
\autoref{fig:probe}). The probe costs $O(\log(1/\eta))=O(\log(n\Gamma_0))$ inversions with steps of constant
ratio. The jump itself, from the original point with the partition frame, costs $O(1+\log \Gamma_0)$ more. The
ratio $\rho$ appears in neither count.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.98cm,y=0.6cm]
\foreach \xs/\ttl/\ex/\es/\verdict in {
   0/{$x_i/x'_i\le s_i/s'_i$}/{-0.5*(1-exp(-\x))}/{-\x+0.5*(1-exp(-\x))}/{$y_i/x_i>z_i/s_i$: put $i$ in $\widehat B$},
   6.9/{$s_i/s'_i\le x_i/x'_i$}/{-\x+0.5*(1-exp(-\x))}/{-0.5*(1-exp(-\x))}/{$z_i/s_i>y_i/x_i$: leave $i$ out}} {
\begin{scope}[xshift=\xs cm]
  \draw[guide] (2.4,0.3) -- (2.4,-5.2);
  \draw[guide] (5,0.3) -- (5,-5.2);
  \draw[axis] (0,-5.2) -- (5.7,-5.2);
  \draw[axis] (0,-5.2) -- (0,0.9);
  \node[lab,anchor=south west,font=\small] at (0.1,0.85) {\ttl};
  \draw[curve,cblue] plot[domain=0:5,samples=50] (\x,{\ex});
  \draw[curve,corange,dash pattern=on 4pt off 2pt] plot[domain=0:5,samples=50] (\x,{\es});
  \node[note,anchor=north] at (0,-5.3) {$\tau$};
  \node[note,anchor=north] at (2.4,-5.3) {probe $\eta\tau$};
  \node[note,anchor=north] at (5,-5.3) {target $\rho\tau$};
  \node[note,anchor=north west] at (0.1,-5.95) {\verdict};
\end{scope}}
\node[lab,anchor=south west] at (3.05,-0.4) {$\log(x_i(\cdot)/x_i)$};
\node[lab,anchor=south west] at (3.35,-2.75) {$\log(s_i(\cdot)/s_i)$};
\node[lab,anchor=south west] at (9.95,-2.75) {$\log(x_i(\cdot)/x_i)$};
\node[lab,anchor=south west] at (9.95,-0.4) {$\log(s_i(\cdot)/s_i)$};
\node[dot=cblue] at (2.4,-0.455) {};
\node[dot=corange] at (2.4,-1.945) {};
\begin{scope}[xshift=6.9cm]
  \node[dot=cblue] at (2.4,-1.945) {};
  \node[dot=corange] at (2.4,-0.455) {};
\end{scope}
\end{tikzpicture}
\caption{How one probe finds the partition (schematic). Along the central path the two curves of a
coordinate add up to $\log(\tau'/\tau)$, so one of them must fall. If the average of the smaller of the
two total falls is bounded, as the hypothesis $\Gamma\le \Gamma_0$ says, then at the probe parameter
$\eta\tau=\tau/(4\Gamma_0n^2)^2$ the curve that will fall has already fallen by much more than the other one
ever will. Comparing $y_i/x_i$ with $z_i/s_i$ at the probe therefore classifies every coordinate
(\autoref{lem:classify}).}\label{fig:probe}
\end{figure}

\begin{lemma}[A probe classifies the coordinates]\label{lem:classify}
In the setting of \autoref{thm:jump}, let $\Gamma_0\ge \Gamma$, $\eta=(4\Gamma_0n^2)^{-2}$, and suppose $\rho<\eta$. Let
$(y,z)\in\cL$ be positive with $|y_iz_i/(\eta\tau)-1|\le0.02$. Then for every $i$:
\[
\frac{x_i}{x'_i}\le\frac{s_i}{s'_i}\ \Longrightarrow\ \frac{y_i}{x_i}>\frac{z_i}{s_i},
\qquad\qquad
\frac{s_i}{s'_i}\le\frac{x_i}{x'_i}\ \Longrightarrow\ \frac{z_i}{s_i}>\frac{y_i}{x_i}.
\]
Consequently, for $\widehat B=\{i:y_i/x_i\ge z_i/s_i\}$,
\[
\sum_{i\in\widehat B}\frac{x_i}{x'_i}+\sum_{i\notin\widehat B}\frac{s_i}{s'_i}
=\sum_i\min\Big\{\frac{x_i}{x'_i},\frac{s_i}{s'_i}\Big\}\le n\Gamma.
\]
\end{lemma}
\begin{proof}
Let $x_i/x'_i\le s_i/s'_i$. Every term of the sum defining $\Gamma$ is at most the sum, so
$x_i/x'_i\le n\Gamma\le n\Gamma_0$. By \eqref{eq:mono} for $(y,z)$ and $w'$,
$z_ix'_i\le\Bf((y,z),w')\le1.02\,n\eta\tau+n\rho\tau<2.02\,n\eta\tau$. Thus, with $x_is_i\ge0.98\tau$,
\[
\frac{z_i}{s_i}<\frac{2.02\,n\eta\tau}{x'_is_i}=\frac{2.02\,n\eta\tau}{x_is_i}\cdot\frac{x_i}{x'_i}
\le\frac{2.02}{0.98}\,n^2\Gamma_0\,\eta<\frac{0.13}{\Gamma_0n^2}.
\]
On the other hand $(y_i/x_i)(z_i/s_i)=y_iz_i/(x_is_i)\ge0.98\,\eta/1.02$, so
\[
\frac{y_i}{x_i}>\frac{0.96\,\eta\cdot0.98}{2.02\,n^2\Gamma_0\,\eta}>\frac{0.46}{\Gamma_0n^2}>\frac{z_i}{s_i}.
\]
The second implication is the same
with the roles of $x$ and $s$ exchanged. Both hypotheses cannot hold for the same $i$, because the
conclusions exclude each other. So $i\in\widehat B$ implies that $s_i/s'_i\le x_i/x'_i$ fails, that is, the
minimum is $x_i/x'_i$; and $i\notin\widehat B$ implies that the minimum is $s_i/s'_i$.
\end{proof}

\begin{proof}[Proof of \autoref{thm:jump}]
\emph{With a bound.} Suppose first that a number $\Gamma_0\ge \Gamma$ is given, and let $\eta=(4\Gamma_0n^2)^{-2}$. If
$\rho\ge\eta$, use \autoref{cor:tradeoff} with $\kappa=1/\rho$ and $K=\max\{1,\lceil\log_2(1/\rho)\rceil\}
=O(\log(n\Gamma_0))$, so that $\kappa^{1/K}\le2$. Otherwise compute in the same way a probe $(y,z)\in\cL$ with
$|y_iz_i/(\eta\tau)-1|\le10^{-5}$, using $O(\log(n\Gamma_0))$ inversions. Let $\widehat B$ be as in
\autoref{lem:classify} and take the frame $d_i=x_i$ for $i\in\widehat B$ and $d_i=\rho x_i$ for
$i\notin\widehat B$. By \autoref{prop:drift}(b) with $\beta=0.02$ and \autoref{lem:classify},
$\norm a_1\le(1.02\cdot2.02\,n+n\Gamma)/0.98\le3.13\,\Gamma n$, so the frame error is $R_d\le2+3.13\,\Gamma_0$. Apply
\autoref{thm:log}(b) with $b=1$: an expected number $O(1+\log \Gamma_0)$ of further inversions. Let
$\mathrm{cost}(\Gamma_0)$ be an upper bound of the form $c\log(n\Gamma_0)$ (inversions, each with its further
time) for the expected cost of this procedure when $\Gamma_0\ge \Gamma$.

\emph{Without a bound.} For $j=0,1,2,\dots$ run the procedure with the guess $\Gamma_0=n^{2^j}$, stopped after
$4\,\mathrm{cost}(\Gamma_0)$; the final point is accepted only after its products have been checked. Any
attempt that finishes returns a valid point, because \autoref{thm:log}(b) returns valid points for every
frame. If $\Gamma_0\ge \Gamma$ the attempt fails with probability at most $\frac14$, and $\mathrm{cost}$ at most
doubles from one guess to the next, because $\log(n\cdot n^{2^j})=(2^j+1)\log n$. So the expected total
cost is $O(\mathrm{cost}(\Gamma_0^*))$ for the first adequate guess $\Gamma_0^*$, and
$\log(n\Gamma_0^*)\le2\log n+2\log \Gamma$.
\end{proof}

\begin{corollary}[Near a strictly complementary solution]\label{cor:jump}
Let $(x,s)\in\cL$ be positive with $|x_is_i/\tau-1|\le0.02$, let $(x^*,s^*)$ be a strictly complementary
solution of $\cL$, $B=\{i:x^*_i>0\}$, and
$\gamma_*=\max\{\max_{i\in B}x_i/x^*_i,\ \max_{i\notin B}s_i/s^*_i\}$. Then $\Gamma\le\max\{1,\gamma_*\}$ for
every $\rho\in(0,1]$. So from such a point every further point of the central path is reached with an expected number
$O(\log(n\max\{1,\gamma_*\}))$ of inversions, and neither $B$ nor $\gamma_*$ has to be known.
\end{corollary}
\begin{proof}
By \eqref{eq:mono} for $w^*$ and $w'$, $\Bf(w^*,w')\le n\rho\tau$; dividing by $x'_is'_i=\rho\tau$ gives
$\sum_{i\in B}x^*_i/x'_i+\sum_{i\notin B}s^*_i/s'_i\le n$. Thus
$\sum_i\min\{x_i/x'_i,s_i/s'_i\}\le\sum_{i\in B}x_i/x'_i+\sum_{i\notin B}s_i/s'_i\le\gamma_*n$.
\end{proof}

In the language of \cite{ADLNV22}, if the segment of the central path between the parameters $\tau$ and
$\rho\tau$ is $\gamma'$-polarized with partition $(B,\Bc)$, meaning that $x'_i\ge\gamma'x_i$ on $B$ and
$s'_i\ge\gamma's_i$ on $\Bc$ for the points of the segment, then $\Gamma\le1/\gamma'$ for the jump from its first
point.

\section{Experiments}\label{sec:exp}

This section tests the statements of \autoref{sec:centre}, \autoref{sec:stab} and \autoref{sec:drift}
on instances where all quantities can be computed, and it shows how far the measured quantities are from
the bounds. It also checks the lemmas behind the lift of the logistic loss. It is not a study of running times. The tables
report the quantities that the theorems bound: numbers of inversions, the drift $\norm a_1/n$, residuals
and centrality errors. In place of the black box, the inner solver is the Peaceman--Rachford iteration
$z\leftarrow C_df(z)+h_d$, stopped at a residual of $10^{-9}$ to $10^{-11}$, or the coordinate mirror
descent of \cite{JKZ26} with its sampling and step rule, an adaptive normalization, and an explicitly
maintained residual ($O(n)$ per coordinate step). Several instances have fewer than $257$ variables;
the assumption $n\ge257$ concerns only the black box. All runs are in double precision. Code and data
accompany this paper.

The paragraphs below test, in this order: Algorithm~2 and the bounds for convex QP
(\autoref{prop:simple}, \autoref{cor:qp}); the reduction to a primal bound (\autoref{thm:primal}); a
start with a wrong $\rho_0$ (\autoref{lem:size}); Algorithm~1 from bad frames (\autoref{thm:log}(b));
jumps without a partition (\autoref{thm:jump}); why the $\ell_1$ norm of the solution is the right
measure of the cost of the inner solve; the drift formulas of \autoref{sec:drift}; and the lemmas of
Appendix~\ref{sec:lift}. The last paragraph reports a heuristic.

\paragraph{Algorithm 2 on monotone LCPs and convex QPs.}
Random instances with a planted complementary solution of norm at most $2$:
$M=U^\top U/n+(V-V^\top)/(2\sqrt n)$ with Gaussian $U\in\R^{n/2\times n}$, $V\in\R^{n\times n}$ for LCP (one
instance with $U\in\R^{1\times n}$, so that $M$ is nearly skew); $G=U^\top U/n$ and Gaussian
$A\in\R^{n/3\times n}$ for QP; $\rho_0=2$; $k=175$ steps ($\theta\approx10^{-8}$). The results are in
\autoref{tab:alg2}.

\begin{table}[t]
\caption{Algorithm~2 on random monotone LCPs and convex QPs, $k=175$ steps. ``Drift'' is the largest
$\norm a_1/n$ over the steps (the bound of \autoref{prop:simple} is $2.36$). The residual ratio is
$\norm{Ex+Fs-e}/\norm{r^0}$ at the end, to be compared with $\theta=0.9^{175}=9.8\cdot10^{-9}$; the
centrality error is $\max_i|x_is_i/\tau-1|$ at the end. Iterations are those of the Peaceman--Rachford
inner solver. In all runs $\norm{C_d}_2=1$ to six digits.}\label{tab:alg2}
\centering\small
\begin{tabular}{@{}l S[table-format=3.0] S[table-format=1.1] S[table-format=1.3] S[table-format=1.1e-1]
  S[table-format=1.1e-2]@{}}
\toprule
problem & {$n$} & {iterations} & {drift} & {residual} & {centrality}\\
 & & {per step} & & {ratio} & {error}\\
\midrule
monotone LCP & 100 & 9.6 & 0.113 & 9.8e-9 & 3.3e-11\\
 & 200 & 9.7 & 0.107 & 9.8e-9 & 3.9e-11\\
 & 400 & 9.8 & 0.118 & 9.8e-9 & 2.5e-11\\
\addlinespace
nearly skew LCP & 200 & 9.8 & 0.110 & 9.8e-9 & 4.3e-11\\
\addlinespace
convex QP & 100 & 9.6 & 0.087 & 9.8e-9 & 5.3e-11\\
 & 200 & 9.7 & 0.099 & 9.8e-9 & 3.6e-11\\
 & 400 & 9.9 & 0.104 & 9.8e-9 & 2.7e-11\\
\bottomrule
\end{tabular}
\end{table}

The residual ratio equals $\theta$, and the observed drift is far below the bound of
\autoref{prop:simple}. For the QPs the objective error and the infeasibility decrease proportionally to
$\theta$ and stay below the bounds of \autoref{cor:qp} (for $n=400$ and $\theta\approx10^{-8}$: objective
error $6.2\cdot10^{-6}$, infeasibility $3.0\cdot10^{-5}$, against bounds of order $10^{-2}$ and
$8.3\cdot10^{-4}$).

\paragraph{A primal bound only.} We ran the reduction of \autoref{sec:primal} on three LPs and three
convex QPs ($n=20$ and $30$, $m=8$ and $12$) with a planted optimal solution of norm at most $R=1$ and
multipliers $y^*$ of size up to $194$, taking steps of ratio $\frac12$ with the frame $\sqrt{1/2}\,x$;
we used $\delta=0.1$ for both sizes and also $\delta=0.02$ for $n=20$. In all six runs the output satisfied
$\hat x>0$, $q(\hat x)\le q(x^*)+\delta\Omega$ and
$\norm{A\hat x-b}_1\le\delta\Sigma_A$; the infeasibility was between $0.4\%$ and $5\%$ of its bound, and
$q(\hat x)$ was below $q(x^*)$, as can happen at an infeasible point. The weight $T$ was between
$5.6\cdot10^3$ and $1.4\cdot10^5$. The runs took $52$ to $69$ inversions, with about $21$
Peaceman--Rachford iterations per step and inner drift $0.71$ (in units of the dimension $2n$).

\paragraph{An underestimated $\rho_0$.} \autoref{tab:rho0} shows Algorithm~2 started with values of
$\rho_0$ from $0.02$ to $8$ on an instance whose solution has norm at most $2$.

\begin{table}[t]
\caption{Algorithm~2 with a wrong $\rho_0$, on an LCP with $n=200$ whose planted solution has norm at
most $2$; $60$ steps. ``Size'' is the largest value of $(\norm x_1+\norm s_1)/(2.02\,n\rho_0)$; a value
above $1$ certifies that no solution has norm at most $\rho_0$ (\autoref{lem:size}).}\label{tab:rho0}
\centering\small
\begin{tabular}{@{}S[table-format=1.2] S[table-format=1.2] S[table-format=2.2] c S[table-format=1.1e-1]@{}}
\toprule
{$\rho_0$} & {drift} & {size} & {certificate at step} & {residual ratio}\\
\midrule
0.02 & 6.76 & 31.6 & 1 & 1.8e-3\\
0.1 & 1.39 & 6.3 & 1 & 1.8e-3\\
0.5 & 0.30 & 1.27 & 9 & 1.8e-3\\
\addlinespace
1 & 0.16 & 0.94 & -- & 1.8e-3\\
2 & 0.12 & 0.94 & -- & 1.8e-3\\
8 & 0.12 & 0.94 & -- & 1.8e-3\\
\bottomrule
\end{tabular}
\end{table}

The residual ratio equals $\theta=0.9^{60}$ in every row. With $\rho_0$ too small by a factor $100$ the
drift grows to $6.8n$, below the bound $2.36\gamma n$, and the size test certifies after the first step
that $\rho_0$ is too small.

\paragraph{Algorithm 1: centres from bad frames.} On a monotone LCP with a non-symmetric matrix ($n=80$) we
took frames $d=x'\circ\exp(\text{noise})$ with Gaussian noise of standard deviation $0.5$ to $7$, the guess
$\hat R$ equal to $R_d$ rounded up to a power of two, and $b=1$ (\autoref{tab:alg1}).

\begin{table}[t]
\caption{Algorithm~1 from frames $d=x'\circ\exp(\text{noise})$ on a monotone LCP with a non-symmetric
matrix, $n=80$, $b=1$. The one-shot drift is $\norm a_1/n$ for the frame equation of
\autoref{thm:log}(a); the inner drift is the largest $\norm a_1/n$ among the equations that Algorithm~1
solves (the bound of \autoref{lem:hstep} is $11.6$); the last column is the relative error of the
computed $x$ against a Newton reference.}\label{tab:alg1}
\centering\small\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}S[table-format=1.1] S[table-format=1.1e1] S[table-format=1.2e1] S[table-format=2.0]
  S[table-format=1.2] S[table-format=1.0e-2]@{}}
\toprule
{noise} & {$R_d$} & {one-shot} & {inversions} & {inner} & {error of $x$}\\
 & & {drift} & & {drift} & \\
\midrule
0.5 & 2.3 & 0.96 & 5 & 0.41 & 3e-12\\
2 & 1.5e1 & 1.4e1 & 9 & 0.60 & 7e-11\\
4 & 3.5e2 & 3.5e2 & 19 & 0.64 & 3e-11\\
7 & 5.2e7 & 5.2e7 & 53 & 0.78 & 1e-13\\
\bottomrule
\end{tabular}
\end{table}

The number of inversions is $2\log_2\hat R+1$ as in \autoref{lem:alg1}, and every inner equation has drift
below $n$. The one-shot equation has drift about $nR_d$.

\paragraph{Jumps without a partition.} On five random LPs ($n=24$ to $40$, small enough for $\rho<\eta$ to
be reachable in double precision) we took a jump of ratio $\rho=10^{-11}$ from the start of the central
path and one of ratio $\rho\approx3\cdot10^{-10}$ from a later point. Here $\Gamma$ was between $1.1$ and $6.5$;
in all ten cases the probe classified every coordinate in agreement with the optimal partition, the sum in
\autoref{lem:classify} was equal to $n\Gamma$, and the partition frame had drift between $0.4n$ and $6.4n$,
below $3.13\,\Gamma n$.

\paragraph{What the inner solve costs.} On an LP with $n=200$ we planted frames with prescribed drift.
\autoref{fig:energy} shows that the number of coordinate steps is proportional to the drift energy
$\sum_i(2+|a_i|)^2$ (log--log slope $1.10$), while the Peaceman--Rachford iteration follows the worst
coordinate (slope $0.97$, with outliers). This is the distinction on which \cite{JKZ26} rests.

\begin{figure}[t]
\centering
\includegraphics[width=\linewidth]{fig_energy_law.pdf}
\caption{What the inner solve costs, for planted frames on an LP with $n=200$ (each point is one frame;
residual $10^{-8}$). Left: coordinate mirror descent, against the drift energy. Right: the
Peaceman--Rachford iteration, against the worst coordinate. Lines are least-squares fits in log--log
scale.}\label{fig:energy}
\end{figure}

\paragraph{Frames along the path, and exponents.} \autoref{fig:frames} shows the drift energy, normalized
by $4n$ (the value for a perfect frame), of a step of ratio $\rho$ in four frames, on exact central paths
of three LPs. For the frame $\sqrt\rho\,x$ the measured $\norm a_1/n$ is $9.90$ at $\rho=10^{-2}$ and
$99.99$ at $\rho=10^{-4}$, equal to the sharp bound $(1-\rho)/\sqrt\rho$ of \autoref{prop:drift}(a). On the
central path of a monotone LCP with a non-symmetric matrix ($n=60$) the formula
$\epsilon=\frac12(\one+C_x\one)$ agrees with finite differences to $3\cdot10^{-6}$, and the identity of
\autoref{prop:exponents} holds to the same accuracy; for a step of ratio $\rho=10^{-2}$ the frame $x$ has
drift $66n$, the frame $\sqrt\rho\,x$ has drift $9.0n$, and the tangent frame has drift $0.8n$.

\begin{figure}[t]
\centering
\includegraphics[width=\linewidth]{fig_frames_energy.pdf}
\caption{Drift energy $\sum_i(2+|a_i|)^2$ of a step of ratio $\rho$ in four frames, divided by its value
$4n$ for a perfect frame, on exact central paths of three LPs. Solid lines with markers: median over the
start points on the path; dotted lines: worst start point. The inertial frame extrapolates with the
exponents of the previous step; the partition frame uses the optimal partition.}\label{fig:frames}
\end{figure}

\paragraph{The polyhedral lift.} We checked the statements of Appendix~\ref{sec:lift} that carry constants.
The identity of \autoref{lem:sawtooth} holds to $10^{-16}$ for $r\le10$. In \autoref{lem:sawlp} the left
side did not exceed the right side in $2\cdot10^4$ random sequences. For $k=1,\dots,16$ and $x$ down to
$-10^7$, the number $2^k(\exp_k(x)-e^x)$ was at least $-0.33$ and $2^k(\widetilde{\exp}_k(x)-e^x)$ was at
most $0.15$; the bounds of \autoref{lem:expblock}(b) are $-1$ and $\frac14$. \autoref{lem:rounding} held in
$4\cdot10^4$ random cases for each of the six losses of \autoref{tab:lifts}.

\paragraph{A heuristic: inertial frames.} We also tried the frame $d=x\circ\rho^{\alpha}$ in which
$\alpha$ is the vector of secant exponents of the previous step, clipped to $[0,1]$: if that step went
from $(x^-,\tau^-)$ to $(x,\tau)$, then $\alpha_i=\log(x_i/x^-_i)/\log(\tau/\tau^-)$. The step length is
doubled after a success and halved after a failure. Reducing $\tau$ by $10^8$ took $5$
or $7$ inversions on $18$ random dense LPs ($n=100$ to $800$), against $175$ for the schedule $\rho=0.9$
and $9$ to $13$ factorizations for Mehrotra's predictor--corrector method \cite{Mehrotra92}. The inner
work was $1000$ to $7000$ units of $n^2$ flops per instance, which at these sizes exceeds the total work
of Mehrotra's method. On small instances of the ``long and winding'' LPs of \cite{ABGJ18} the rule needed
$6$ to $12$ inversions (up to $4$ failed), and Mehrotra's method $6$ to $11$. A bound for this rule is an
open problem.

\section{Related work}\label{sec:related}

The introduction named the works on which this paper builds. This section places the results in the
literature in four groups. It then compares the paper in detail with the two works on long steps for LP,
\cite{JKZ26} (\autoref{sec:jkz}) and \cite{Song26} (\autoref{sec:song}).

\paragraph{Fast dense LP and ERM.} The algorithms of \cite{CLS21,vdB20} solve LPs in time
$O^*(n^\omega+n^{2.5-\alpha/2}+n^{2+1/6})$, and \cite{JSWZ21} improves the last term to $n^{2+1/18}$.
Lee, Song and Zhang \cite{LSZ19} obtain $O^*((n^\omega+n^{2.5-\alpha/2}+n^{2+1/6})\log(n/\delta))$ for
empirical risk minimization $\min_x\sum_if_i(A_ix+b_i)$ with convex $f_i$ on blocks of constant dimension.
A convex QP can be brought to this form by factoring the quadratic \cite[Proposition~C.1]{GSZ25}, and a monotone LCP is the convex QP
$\min\{x^\top(Mx+q):Mx+q\ge0,\ x\ge0\}$; so, after suitable reductions, bounds of that shape were available
for the problems of \autoref{thm:main}. With the known values of $\omega$ and $\alpha$ the
additive terms do not exceed $n^\omega$. The works \cite{JKZ26} and \cite{Song26} remove the additive terms for LP:
\cite[Theorem~4.1]{JKZ26} gives
$O((d+n)^{\omega+o(1)}\log(n/\varepsilon)+n^2\log^4n\log(n/\varepsilon))$ for standard-form LPs with a
bounded feasible region, and \cite[Theorem~1.1]{Song26} gives expected time
$O((n^\omega+n^2\log n)\log(nW/\varepsilon))$ for LPs with box constraints and $d\le n=O(d)$ independent
equality constraints. The second version of \cite{Song26} adds the bounds
$\Otil(\sqrt{\operatorname{nnz}(A)\,nd}+d^\omega)$ and $O((nd\log n+d^\omega)\log(nW/\varepsilon))$ for
$d\le n$. \autoref{thm:main} and \autoref{thm:primal} remove the additive terms for monotone complementarity problems and
convex QPs, and \autoref{sec:erm} treats the instances of the class of \cite{LSZ19} that are QPs, and
logistic regression. For LCPs with sufficient matrices, a
class larger than the monotone one, \cite{MVV26} gives iteration bounds for Newton-based methods.

\paragraph{Complementarity.} Path-following methods for monotone LCPs go back to \cite{KMY89,MA89,KMNY91};
the horizontal form and infeasible starts are treated in \cite{Zhang94,Guler95,KMM93}, and the existence of
central paths for monotone complementarity problems in \cite{Guler93}. The smoothing function
$\sqrt{a^2+4\tau}$ is that of Chen, Harker, Kanzow and Smale \cite{CH93,Kanzow96,Smale87}, as noted in
\cite{JKZ26}.

\paragraph{Operator splitting.} Peaceman--Rachford and Douglas--Rachford splitting
\cite{PR55,DR56,LM79,EB92} applied to barrier-penalized LPs and conic programs is the basis of ADMM-based
interior-point methods \cite{ABIP,ABIPplus}, which factor one matrix and have iteration bounds polynomial
in $1/\varepsilon$. Pereira and Goulart \cite{PG26} give a unified view of splitting and interior-point
methods for convex conic QPs: they parametrize the complementarity relation by Minty's variable in a metric
$R$, obtain the orthant formula $s_i=\frac12(v_i+\sqrt{v_i^2+4\mu/r_i})$, and prove local convergence
results for Douglas--Rachford and Newton iterations in a fixed metric. For optimization problems, the description of centres in \autoref{sec:fixed} is theirs. They do not treat monotone relations
that are not optimization problems, infeasible paths, global complexity, or the dependence of the cost on
the metric. The divergence $\sum_i(2\cosh v_i-2)$ of Permenter's
log-domain interior-point methods \cite{Permenter20,Permenter22} equals $\sum_if(a_i)$ in our notation.

\paragraph{Long steps and the geometry of the central path.} Layered least squares methods \cite{VY96}
and the straight-line complexity of \cite{ADLNV22} bound the number of iterations by combinatorial
properties of the path, and discover polarizing partitions from the iterates. The hypothesis of
\autoref{thm:jump} involves only the endpoints of a jump, and its conclusion is a number of matrix
inversions. Finite termination near the optimal face is classical \cite{Ye92}.

\subsection{Relation to the paper of Jiang, Kyng and Z\"ocklein}\label{sec:jkz}

This paper started from \cite{JKZ26}, and it uses the notation of that paper. We record what that paper
contains, what overlaps with ours, and what does not.

\emph{What \cite{JKZ26} contains.} The paper treats LPs in standard form with a matrix of full row rank
and a bounded feasible region. Its main theorem (Theorem~4.1 there, the detailed form of Theorem~1.1)
gives the two guarantees that we quote in \autoref{thm:primal}, in expected time
$O((d+n)^{\omega+o(1)}\log(n/\varepsilon)+n^2\log^4n\log(n/\varepsilon))$. One step (Lemma~4.2 there)
takes a strictly feasible primal--dual point with $0.98\,\tau\le x_is_i\le\tau$ to such a point at the
parameter $0.909\,\tau$. It forms $H=Q-P$ and $h=-2Q(x\circ s/\tau'-\one)$ in the scaling of the current
iterate (Lemma~2.1 there), calls a solver for $a=Hf(a)+h$ once, and recovers a strictly feasible point
from the approximate solution. The solver (Theorem~2.2 there) is a coordinate mirror descent with
importance sampling and a cleanup step. Its analysis rests on co-coercivity and on a relative form of
strong monotonicity, and its implementation on samplers and row-query data structures; it runs in
expected time $O(n^2\log^4n)$. The method starts from a strictly feasible point of an auxiliary LP with
$n+2$ variables and $d+1$ constraints, by the reduction of \cite{YTM94,CLS21}. The model is exact real
arithmetic, and the paper expects that finite precision costs polylogarithmic factors. It notes that the
parametrization by $a$ is that of the smoothing functions of Chen, Harker, Kanzow and Smale.

\emph{What overlaps.} For LP, with the frame equal to the current iterate and a constant ratio, the
content of \autoref{thm:frame} and of \autoref{lem:recover} is in \cite{JKZ26}: equation \eqref{eq:jkz}
is its Lemma~2.1 for an exact centre, and our derivation in \autoref{sec:background} follows it.
The bound on $\norm a_1$ for such a step, and the identity
$\sum_i(x'_i/x_i+s'_i/s_i)=n(1+\rho)$ behind it, are there as well; \autoref{prop:drift} and
\autoref{cor:barrier} extend them. The iteration $z\leftarrow Hf(z)+h$ of \autoref{rem:pr} is
Algorithm~1 of \cite{JKZ26}. The form of the guarantees in \autoref{thm:primal} is that of its
Theorem~4.1. Its solver can replace the one that we use (\autoref{rem:song}).

\emph{What does not.} The paper \cite{JKZ26} is about linear programs only. The matrix of its
equation is always a reflection, and it does not treat monotone complementarity problems or quadratic
objectives. It uses the language of monotone operators to analyse the solver, but it does not identify
the equation as the fixed-point equation of a Peaceman--Rachford operator of the feasible set and the
barrier. Its frame is always the current iterate: there is no frame that predicts the target, no bound
on the cost in terms of the distance between frame and target, and so no analogue of
\autoref{thm:log}. It has no path of shifted relations in place of the auxiliary LP, no step whose ratio
is not a constant, and none of the results of \autoref{sec:drift} or of the appendices. The solver, its
analysis and its data structures are the main technical work of \cite{JKZ26}; we use a solver as a black
box.

\subsection{Relation to the paper of Song}\label{sec:song}

We use the solver of \cite{Song26}, and Part~I of that paper derives the long step for LP as
\cite{JKZ26} does; the two works are independent. The paper is long: its second version has more than
$400$ pages. We record what it contains, what overlaps with this paper, and what does not, for both of
its arXiv versions. In short, the overlap is the case of LP with the current iterate as frame, together
with the solver. Monotone problems, frames that predict the target, and the infeasible path are not there.

\emph{What \cite{Song26} contains.} Part~I, which is already in the first version, treats LPs with box
constraints and $d\le n=O(d)$ in expected time $O((n^\omega+n^2\log n)\log(nW/\varepsilon))$. Each step
multiplies the path parameter by $0.95$ and solves $v=\mathcal A\beta_1(v)+b$, where
$\beta_1(\zeta)=\sqrt{\zeta^2+\gamma_1^2}-\gamma_1$ and $\mathcal A$ is the reflection of \eqref{eq:jkz};
for $\gamma_1=2$ this is \eqref{eq:jkz}. The paper proves that the solution exists and is unique, bounds
its $\ell_1$ and $\ell_\infty$ norms and the sum $\sum_i\beta_1(v_i)$, corrects an approximate solution
to a strictly feasible pair, and solves the equation in expected time $O(n^2\log n)$ (Lemmas~3.5--3.7,
Theorem~3.8 and Lemma~3.15 there). The start is a strictly feasible point of an augmented LP. The second
version adds a bound $\Otil(\sqrt{\operatorname{nnz}(A)\,nd}+d^\omega)$ for sparse matrices (Part~II; the
first version has $d^{5/2}$ in place of $d^\omega$), the bound
$O((nd\log n+d^\omega)\log(nW/\varepsilon))$ for $2\le d\le n$ (Part~III), and algorithms for exact
minimum-cost maximum flow in nearly linear time (Parts~IV and~V). Parts~II and~III use steps of ratio
$1-\Theta(1/\log)$ and $0.99$, scalar maps with coordinate-dependent targets in wide neighbourhoods,
scalings of the current iterate (in Part~II divided by weights of Lewis type), and inner systems with
non-symmetric operators that are solved only on average and then corrected. Parts~IV and~V follow the
path of a circulation LP with steps of ratio $\frac14$, applying the projection through a hierarchy of
cuts instead of a matrix inverse. In Part~V the step is again a fixed-point equation with a reflection,
for a modified scalar function, and it is written in any diagonal scale $w$ with
$t/s_i\le w_i\le x_i$, where $(x,s)$ is the current point of a wide neighbourhood and $t$ its parameter
(Lemma~43.3 there, with the bound $\norm{v_*}_1\le5M$ in dimension $M$; Part~IV has the same freedom).
In all parts the primal iterates may be infeasible inside a step or up to a tracked residual, but every
method starts from an explicit feasible point, of an augmented LP where necessary.

\emph{What overlaps.} For LP, with the frame equal to the current iterate and a constant ratio,
\autoref{thm:frame}, \autoref{lem:exist}, \autoref{lem:recover} and the bound of \autoref{prop:drift} are
in Part~I of \cite{Song26} as well as in \cite{JKZ26}; the identity behind the norm bounds of \cite{Song26}
(equation~(4) there) is the identity of \autoref{cor:barrier} for a point that is not exactly central.
The solver of \cite{Song26} is our black box (\autoref{thm:blackbox}), and \autoref{lem:stab} is Lemma~3.7 there; that the
equation can be solved for non-symmetric contractions is stated there explicitly. That the equation can be written in a scale other
than the current iterate is in Lemma~43.3 of the second version, for scales between $t/s$ and $x$ at a
point that is not central; at a centre this interval is the single point $x$. Finally,
\cite[Lemma~15.26]{Song26} solves standard-form LPs under a bound on one optimal solution, which is the
hypothesis of \autoref{thm:primal} for $G=0$ and full row rank.

\emph{What does not.} The paper \cite{Song26} is about linear programs and flows only. It does
not treat monotone complementarity problems or quadratic objectives, and the matrix of its fixed-point
equation is always a reflection (the non-symmetric operators of its Parts~II and~III come from sketching
a projection). Its scales stay between $t/s$ and $x$: there is no frame that predicts the target, such
as $\sqrt\rho\,x$ or the partition frames of \autoref{sec:drift}, no bound on the cost in terms of the
distance between frame and target, and so no analogue of \autoref{thm:log}. It has no path of shifted
relations in place of an augmented problem, no step whose ratio is not a constant, and none of the
results of \autoref{sec:drift} or the appendices. Its treatment of box constraints is by exact
elimination of slack pairs, not by a penalty.

\section{Open problems}\label{sec:discussion}

The picture of this paper is that a long step is a prediction followed by a correction, and that the
correction is cheap when the prediction is good. Our results say what a prediction of a given quality
costs. They say less about how to predict: \autoref{thm:jump} covers one situation, in which a probe
finds the prediction. The open problems below are of four kinds. Problem~(1) asks how many predictions a
whole central path needs. Problems~(2) and~(3) ask for larger classes of problems. Problems~(4) and~(5)
concern the solver that we use as a black box, and problem~(6) the reduction of \autoref{sec:primal}.

(1) Bound the number of inversions needed to follow the whole central path by a complexity measure of the
path, for instance by the number of jumps with $\Gamma=O(1)$ needed to cover it; \autoref{thm:jump} gives the
cost of each such jump but not their number.
(2) Sufficient matrices: for $P_*(\kappa)$ relations the Cayley transform is no longer nonexpansive, and
\autoref{thm:blackbox} does not apply as stated.
(3) Barriers that are not separable. On symmetric cones \autoref{thm:frame} and the stability bounds have
direct analogues, with $\sqrt{a^2+4}$ as a spectral function, but the coordinate method does not apply.
More generally, a long step for blocks of constant dimension with self-concordant barriers, the setting
of \cite{LSZ19}, would solve the problems of \autoref{sec:erm} for every loss with matrices of size
$m+p$ and without a lift.
(4) A solver for the entropic case whose cost is governed by the budget of \autoref{cor:entropy}.
(5) Finite precision, which \cite{JKZ26} also leave open; and whether the remaining logarithmic factor of
\autoref{thm:blackbox} can be removed.
(6) A version of \autoref{thm:primal} for monotone LCPs that are not optimization problems, where no
objective is available to carry a penalty.

\paragraph{Methodology.} This paper was produced with AI systems under the direction of the author. Claude
(Anthropic), used through Claude Code, proposed the research direction, derived the results, wrote the proofs, the text
and the code, ran the experiments and searched the literature. GPT-6.3 Astra Pro (OpenAI) and Gemini (Google) reviewed
drafts, and statements and proofs were corrected and sharpened after these reviews. The proofs were checked by AI
systems and, in part, by the experiments of \autoref{sec:exp}. They have not been checked by an independent
human expert.

\appendix

\section{The polyhedral lift of the logistic loss}\label{sec:lift}

This appendix proves \autoref{thm:logistic}. It builds a system of linear inequalities in $O(k^2)$
variables whose least feasible value of one variable is $e^x$ up to an error $2^{-k}$, and it shows that
the system is robust: if its rows are violated by a small amount, the value changes by a controlled
amount. Robustness is needed because \autoref{thm:primal} satisfies equality constraints only
approximately.

\paragraph{The square as a linear program.} Let $\operatorname{tent}(z)=\min\{2z,\,2-2z\}$, and let
$\operatorname{tent}^{(s)}$ be its $s$-fold composition. For $r\ge0$ let $\operatorname{sq}_r$ be the
piecewise-linear interpolant of $z\mapsto z^2$ on $[0,1]$ at the nodes $j2^{-r}$, and put
$\Delta_r=\mathrm{id}-\operatorname{sq}_r$ and $W_r=\mathrm{id}+\Delta_r$.

\begin{lemma}[\cite{Yarotsky17}]\label{lem:sawtooth}
On $[0,1]$ we have $\Delta_r=\sum_{s=1}^r4^{-s}\operatorname{tent}^{(s)}$, so that
$\Delta_r=\tfrac14\,W_{r-1}\circ\operatorname{tent}$ for $r\ge1$. Moreover
$z^2\le\operatorname{sq}_r(z)\le z^2+4^{-r-1}$; the function $\operatorname{sq}_r$ is convex and
nondecreasing and maps $[0,1]$ into $[0,1]$; and $W_r$ is nondecreasing and $2$-Lipschitz on $[0,1]$.
\end{lemma}
\begin{proof}
On each interval of length $2^{1-r}$ between two nodes of $\operatorname{sq}_{r-1}$, the difference
$\operatorname{sq}_{r-1}-\operatorname{sq}_r$ is the hat function of height $4^{-r}$, and
$\operatorname{tent}^{(r)}$ is the hat function of height $1$ on the same intervals. Because
$\operatorname{sq}_0=\mathrm{id}$, this gives the formula for $\Delta_r$, and the second formula follows
from $\operatorname{tent}^{(s)}=\operatorname{tent}^{(s-1)}\circ\operatorname{tent}$. The interpolation
error of $z^2$ with step $2^{-r}$ is at most $4^{-r}/4$. The slopes of $\operatorname{sq}_r$ lie in
$[2^{-r},2-2^{-r}]$, and so do those of $W_r=2\,\mathrm{id}-\operatorname{sq}_r$.
\end{proof}

\begin{lemma}[Robust sawtooth inequality]\label{lem:sawlp}
Let $\varsigma\ge0$, $\zeta_0\in[0,1]$, and $0\le\zeta_s\le\operatorname{tent}(\zeta_{s-1})+\varsigma$ for
$s=1,\dots,r$. Then $\sum_{s=1}^r4^{-s}\zeta_s\le\Delta_r(\zeta_0)+\varsigma$. For $\varsigma=0$, equality
holds for $\zeta_s=\operatorname{tent}^{(s)}(\zeta_0)$.
\end{lemma}
\begin{proof}
Induction on $r$; the case $r=0$ is trivial. Let $\bar\zeta=\min\{\zeta_1,1\}$. The sequence
$(\bar\zeta,\zeta_2,\dots,\zeta_r)$ satisfies the hypothesis, because $\operatorname{tent}(\zeta_1)<0=
\operatorname{tent}(1)$ if $\zeta_1>1$. So
$\sum_{s=2}^r4^{-(s-1)}\zeta_s\le\Delta_{r-1}(\bar\zeta)+\varsigma$. Because
$\zeta_1\le\bar\zeta+\varsigma$, we get
$\sum_{s=1}^r4^{-s}\zeta_s\le\tfrac14\big(W_{r-1}(\bar\zeta)+2\varsigma\big)$. Now
$\bar\zeta\le\min\{1,\operatorname{tent}(\zeta_0)+\varsigma\}$, and $W_{r-1}$ is nondecreasing and
$2$-Lipschitz, so $W_{r-1}(\bar\zeta)\le W_{r-1}(\operatorname{tent}(\zeta_0))+2\varsigma$. With
\autoref{lem:sawtooth} the sum is at most
$\tfrac14W_{r-1}(\operatorname{tent}(\zeta_0))+\varsigma=\Delta_r(\zeta_0)+\varsigma$. The case of
equality is the formula of \autoref{lem:sawtooth}.
\end{proof}

\paragraph{The block for the exponential.} Let $k\ge1$, and let $x$ be an affine function of other
variables. The block $\mathrm{Exp}_k(x\to\alpha)$ has the variables $v_0,\dots,v_k\ge0$ and
$\zeta_{j,s}\ge0$ for $1\le j,s\le k$, with $\zeta_{j,0}=v_{j-1}$, and the rows
\begin{align*}
&\text{(E1)}\quad 1+x/2^k\le v_0, &&\text{(S1)}\quad \zeta_{j,s}\le2\,\zeta_{j,s-1},\\
&\text{(S2)}\quad \zeta_{j,s}\le2-2\,\zeta_{j,s-1}, &&\text{(S3)}\quad v_{j-1}-\textstyle\sum_{s=1}^k4^{-s}\zeta_{j,s}\le v_j,\\
&\text{(E2)}\quad v_k\le\alpha .
\end{align*}
With one slack variable for each row, the block has $3k^2+2k+3$ nonnegative variables and $2k^2+k+2$
equality rows. Let $\exp_k(x)=\max\{0,1+x/2^k\}^{2^k}$.

\begin{lemma}[The block computes the exponential]\label{lem:expblock}
\begin{enumerate}
\item[(a)] For $x>0$ the block is infeasible. For $x\le0$ the least feasible $\alpha$ is
$\widetilde{\exp}_k(x)=\operatorname{sq}_k^{(k)}\big(\max\{0,1+x/2^k\}\big)$, and it is attained with all
$v_j$ and $\zeta_{j,s}$ in $[0,1]$.
\item[(b)] For $x\le0$:\quad $e^x-2^{-k}\le\exp_k(x)\le\widetilde{\exp}_k(x)\le e^x+2^{-k}/4$.
\item[(c)] Suppose that the variables are nonnegative and that every row holds up to an error
$\varsigma\ge0$, that is, with $\varsigma$ added to its right-hand side. Then $x\le1.5\cdot2^k\varsigma$ and
$\alpha\ge e^{\min\{x,0\}}-2^{-k}-5\cdot2^k\varsigma$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Row (S2) with $s=1$ and $\zeta_{j,1}\ge0$ give $v_{j-1}\le1$ for $j\le k$, which contradicts (E1) if
$x>0$. Let $x\le0$. By \autoref{lem:sawlp} with $\varsigma=0$, the least $v_j$ for a given
$v_{j-1}\in[0,1]$ is $v_{j-1}-\Delta_k(v_{j-1})=\operatorname{sq}_k(v_{j-1})$. This function is
nondecreasing, so it is optimal to minimize stage by stage.

(b) The inequality $1+z\le e^z$ gives $\exp_k(x)\le e^x$. For $z\in[-\log2,0]$ we have
$(1+z)e^{-z}\ge1-z^2$: the difference vanishes at $0$ and its derivative $z(2-e^{-z})$ is not positive
there. So for $z=x/2^k$ in this range, $\exp_k(x)/e^x\ge(1-z^2)^{2^k}\ge1-x^2/2^k$, and
$e^x-\exp_k(x)\le x^2e^x/2^k\le0.55\cdot2^{-k}$. For $x<-2^k\log2$ we have $e^x\le2^{-2^k}\le2^{-k}$. For
the upper bound let $v^*_j=(v^*_0)^{2^j}$ with $v^*_0=\max\{0,1+x/2^k\}$, and let
$\hat v_j=\operatorname{sq}_k(\hat v_{j-1})$, $\hat v_0=v^*_0$. Then
$0\le\hat v_j-v^*_j\le4^{-k-1}+2(\hat v_{j-1}-v^*_{j-1})$, so $\hat v_k-v^*_k\le2^k4^{-k-1}$.

(c) Row (S2) with $s=1$ gives $v_{j-1}\le1+\varsigma/2$ for $j\le k$, and then (E1) gives
$x\le1.5\cdot2^k\varsigma$. Put $\bar v_j=\min\{v_j,1\}$. In stage $j$ the sequence
$(\bar v_{j-1},\zeta_{j,1},\dots,\zeta_{j,k})$ satisfies the hypothesis of \autoref{lem:sawlp} with
$2\varsigma$ in place of $\varsigma$. So by (S3),
$v_j\ge\bar v_{j-1}-\Delta_k(\bar v_{j-1})-3\varsigma=\operatorname{sq}_k(\bar v_{j-1})-3\varsigma
\ge\bar v_{j-1}^2-3\varsigma$, and the same bound holds for $\bar v_j$. By (E1),
$\bar v_0\ge v^*_0-\varsigma$ with $v^*_0=\max\{0,1+\min\{x,0\}/2^k\}$. If
$\bar v_{j-1}\ge v^*_{j-1}-e_{j-1}$, then $\bar v_{j-1}^2\ge(v^*_{j-1})^2-2e_{j-1}$, because both numbers
lie in $[0,1]$. So the errors satisfy $e_j=2e_{j-1}+3\varsigma$, $e_0=\varsigma$, and
$e_k\le4\cdot2^k\varsigma$. With (E2), $\alpha\ge v_k-\varsigma\ge\exp_k(\min\{x,0\})-(4\cdot2^k+1)\varsigma$,
and (b) gives the claim.
\end{proof}

\paragraph{The lifted logistic loss.} For a score $t$, the lifted system has the variables
$\mu,\alpha,\alpha'\ge0$, the blocks $\mathrm{Exp}_k(-t-\mu\to\alpha)$ and $\mathrm{Exp}_k(-\mu\to\alpha')$,
and the row $\alpha+\alpha'\le1$. With slacks it has $6k^2+4k+10$ nonnegative variables and
$4k^2+2k+5$ equality rows. The score $t$ enters one row, with the coefficient $2^{-k}$.

\begin{lemma}[The lift of the logistic loss]\label{lem:loglift}
Let $\ell(t)=\log(1+e^{-t})$ and $k\ge1$.
\begin{enumerate}
\item[(a)] For every $t$ the lifted system has a solution with $\mu\le\ell(t)+2^{-k}$ in which all
variables and slacks are at most $3+2|t|$.
\item[(b)] If the variables are nonnegative and every row holds up to an error $\varsigma\ge0$, then
$\ell(t)\le\mu+2^{1-k}+\varsigma+11.5\cdot2^k\varsigma$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Take $\mu=\ell(t)+c_k$ with $c_k=-\log(1-2^{-k-1})\le2^{-k}$. Then $-t-\mu\le0$ and
$-\mu\le0$, and by \autoref{lem:expblock}(b)
\[
\widetilde{\exp}_k(-t-\mu)+\widetilde{\exp}_k(-\mu)\le e^{-\mu}(1+e^{-t})+2^{-k}/2=e^{-c_k}+2^{-k-1}=1 .
\]
So the system is feasible with $\alpha$, $\alpha'$ and the block variables in $[0,1]$. The variable $\mu$
is at most $|t|+2$, and the slack of a row (E1) is at most $1+(|t|+\mu)/2^k$.

(b) Let $x_1=-t-\mu$ and $x_2=-\mu$. By \autoref{lem:expblock}(c) and the row $\alpha+\alpha'\le1$,
\[
e^{\min\{x_1,0\}}+e^{\min\{x_2,0\}}\le1+\varsigma+2^{1-k}+10\cdot2^k\varsigma ,
\]
and $x_j\le\min\{x_j,0\}+1.5\cdot2^k\varsigma$. So
$\ell(t)-\mu=\log(e^{x_1}+e^{x_2})\le1.5\cdot2^k\varsigma+\varsigma+2^{1-k}+10\cdot2^k\varsigma$.
\end{proof}

\begin{proof}[Proof of \autoref{thm:logistic}]
\emph{The lifted problem.} Its variables are $\vartheta^+,\vartheta^-\ge0$ and, for every sample, the
variables of the lifted system for the score $t_i=y_i\ip{\phi_i}{\vartheta^+-\vartheta^-}$. Its objective is
\[
q(z)=\lambda_1\ip\one{\vartheta^++\vartheta^-}+\frac{\lambda_2}2\norm{\vartheta^+-\vartheta^-}_2^2+\sum_i\mu_i .
\]
It has $n_0=2p+m(6k^2+4k+10)$ variables and $m(4k^2+2k+5)\le n_0$ rows. Every row has entries of absolute
sum at most $5$, apart from the entries $\pm2^{-k}y_i\phi_i$ in one row for each sample, and a right-hand
side of absolute value at most $2$. So the quantities of \autoref{lem:comparator-qp} are at most
$S_{\mathrm o}$ and $S_{\mathrm f}$.

\emph{The comparator.} Let $\delta_0=2^{1-k}$; by the choice of $k$,
$\delta/(6m)<\delta_0\le\delta/(3m)$. Let $\vartheta^\circ$ minimize $\mathcal F$ over the box. By
\autoref{lem:loglift}(a) it has a feasible lifted point $z^\circ$ with
$q(z^\circ)\le\mathcal F(\vartheta^\circ)+m\delta_0/2$ and $\norm{z^\circ}_\infty\le R$, because
$|t_i|\le B\varrho$.

\emph{Rounding.} \autoref{lem:comparator-qp} gives $\hat z>0$ with
$q(\hat z)\le q(z^\circ)+\varepsilon S_{\mathrm o}$ in which every row is violated by at most
$\varsigma\le\varepsilon S_{\mathrm f}$. Let $\hat\vartheta=\hat\vartheta^+-\hat\vartheta^-$. By
\autoref{lem:loglift}(b) with $2^k=2/\delta_0$,
$\ell_i(\ip{\phi_i}{\hat\vartheta})\le\hat\mu_i+\delta_0+24\,\varsigma/\delta_0$, and the penalty of
$\hat\vartheta$ is at most its part of $q(\hat z)$. Thus
\[
\mathcal F(\hat\vartheta)\le q(\hat z)+m\delta_0+\frac{24\,m\,\varsigma}{\delta_0}
\le\mathcal F(\vartheta^\circ)+\frac32m\delta_0+\varepsilon S_{\mathrm o}
+\frac{144\,m^2\varepsilon S_{\mathrm f}}\delta .
\]
The first error term is at most $\delta/2$. With
$\varepsilon=\min\{\delta/(4S_{\mathrm o}),\,\delta^2/(576\,m^2S_{\mathrm f})\}$ the other two are at most
$\delta/4$ each, and $\log(n/\varepsilon)=O(\log(n\Lambda/\delta))$.
\end{proof}

\section{Stability as a Pythagorean identity}\label{sec:pyth}

This appendix is not used in the proofs. It explains where the stability bound behind long steps comes
from, and shows that the bound is not special to the logarithm. The bound \eqref{eq:l1} says that the
next centre is not far from the current one, in the sense that the ratios $x'_i/x_i$ and $s'_i/s_i$ have
a bounded sum. For LP this is an identity \cite{JKZ26}, and the reason is the following. The central path
is the regularization path of a barrier function $\varphi$. The next point of such a path is the Bregman
projection, onto the feasible affine space, of a point $p$ that can be computed from the current point.
A Bregman projection satisfies a Pythagorean identity, and this identity is the stability bound. For the
logarithmic barrier $p=\rho x$, which is one of the frames of \autoref{sec:drift}. For the entropy, the
same argument gives an identity between Kullback--Leibler divergences and R\'enyi entropies
(\autoref{cor:entropy}).

For linear objectives the stability bound \eqref{eq:l1} has a structural explanation that is not tied to
the logarithmic barrier. Let $\varphi$ be a Legendre function on an open convex set
$\Omega\subseteq\R^n$ (strictly convex, differentiable, with $\nabla\varphi:\Omega\to\nabla\varphi(\Omega)$
a bijection), let $D_\varphi(u,v)=\varphi(u)-\varphi(v)-\ip{\nabla\varphi(v)}{u-v}$, and consider the
regularization path
\[
x_\varepsilon=\arg\min\{c^\top x+\varepsilon\varphi(x):\ Ax=b,\ x\in\Omega\},\qquad\varepsilon>0.
\]

\begin{proposition}[Path points are Bregman projections]\label{prop:pyth}
Let $\varepsilon>0$, $\rho\in(0,1]$, and suppose $x_\varepsilon$ and $x_{\rho\varepsilon}$ exist and
$\nabla\varphi(x_\varepsilon)/\rho\in\nabla\varphi(\Omega)$. Let
$p=(\nabla\varphi)^{-1}\big(\nabla\varphi(x_\varepsilon)/\rho\big)$. Then
$x_{\rho\varepsilon}=\arg\min\{D_\varphi(u,p):Au=b,\ u\in\Omega\}$, and for every $x\in\Omega$ with $Ax=b$,
\[
D_\varphi(x,p)=D_\varphi(x,x_{\rho\varepsilon})+D_\varphi(x_{\rho\varepsilon},p).
\]
\end{proposition}
\begin{proof}
Optimality of $x_\varepsilon$ gives $c+\varepsilon\nabla\varphi(x_\varepsilon)\in\im A^\top$, that is
$c+\rho\varepsilon\nabla\varphi(p)\in\im A^\top$. A point $u$ with $Au=b$ minimizes $D_\varphi(\cdot,p)$ if
and only if $\nabla\varphi(u)-\nabla\varphi(p)\in\im A^\top$, which is then equivalent to
$c+\rho\varepsilon\nabla\varphi(u)\in\im A^\top$, the optimality condition of $x_{\rho\varepsilon}$. The
three-point identity
$D_\varphi(x,p)=D_\varphi(x,u)+D_\varphi(u,p)+\ip{\nabla\varphi(u)-\nabla\varphi(p)}{x-u}$ has a vanishing
last term for $u=x_{\rho\varepsilon}$, because $x-u\in\ker A$.
\end{proof}

The point $p$ is the current point with its dual coordinates divided by $\rho$. The identity bounds how far
the next path point is from this prediction, and from the current point, by the single number
$D_\varphi(x_\varepsilon,p)$, the \emph{budget} of the step.

\begin{corollary}[Barriers]\label{cor:barrier}
If $\Omega$ is an open convex cone and $\varphi(tx)=\varphi(x)-\nu\log t$ for all $t>0$, then
$p=\rho x_\varepsilon$ and
\[
D_\varphi(x_\varepsilon,x_{\rho\varepsilon})+D_\varphi(x_{\rho\varepsilon},\rho x_\varepsilon)
=\nu\Big(\frac1\rho-1+\log\rho\Big).
\]
For $\varphi=-\sum_i\log x_i$ this is the identity $\sum_i\big(x'_i/x_i+s'_i/s_i\big)=n(1+\rho)$ of
\cite{JKZ26}, where $s=\varepsilon/x$; see also equation~(4) of \cite{Song26}.
\end{corollary}
\begin{proof}
Differentiating the homogeneity relation gives $\nabla\varphi(tx)=\nabla\varphi(x)/t$ and
$\ip{\nabla\varphi(x)}x=-\nu$. Thus $p=\rho x_\varepsilon$ and
$D_\varphi(x,\rho x)=\nu\log\rho-\tfrac{1-\rho}\rho\ip{\nabla\varphi(x)}x=\nu(1/\rho-1+\log\rho)$. For the
logarithm, $D_\varphi(u,v)=\sum_i(u_i/v_i-\log(u_i/v_i)-1)$, and the identity becomes
$\sum_i\big(x'_i/(\rho x_i)+x_i/x'_i\big)=n(1/\rho+1)$; multiply by $\rho$ and use
$s'_i/s_i=\rho x_i/x'_i$.
\end{proof}

\begin{corollary}[Entropy]\label{cor:entropy}
Let $\varphi(x)=\sum_i(x_i\log x_i-x_i)$ on $\R^n_{>0}$ and suppose the constraints $Ax=b$ imply
$\sum_ix_i=1$. Then $p=x_\varepsilon^{1/\rho}$ entrywise, and with $\bar p=p/\sum_ip_i$,
$x=x_\varepsilon$, $x'=x_{\rho\varepsilon}$,
\[
\mathrm{KL}(x\,\|\,x')+\mathrm{KL}(x'\,\|\,\bar p)=\mathrm{KL}(x\,\|\,\bar p)
=\Big(\frac1\rho-1\Big)\big(H(x)-H_{1/\rho}(x)\big),
\]
where $H$ is the Shannon entropy and $H_\alpha$ the R\'enyi entropy of order $\alpha$ ($H_1=H$).
\end{corollary}
\begin{proof}
$\nabla\varphi=\log$, so $p=x^{1/\rho}$. For probability vectors $u$,
$D_\varphi(u,p)=\mathrm{KL}(u\|\bar p)-\log Z-1+Z$ with $Z=\sum_ip_i$, so the constant cancels in
\autoref{prop:pyth}. Finally $\mathrm{KL}(x\|\bar p)=(1-1/\rho)\sum_ix_i\log x_i+\log Z$ and
$\log Z=(1-1/\rho)H_{1/\rho}(x)$.
\end{proof}

For entropic optimal transport, $x'$ is thus obtained from the tempered plan by matrix scaling, which is
the usual warm start of $\varepsilon$-scaling; \autoref{cor:entropy} gives its exact budget, at most
$(1/\rho-1)\log n$. 

\begin{remark}[Quadratic objectives]\label{rem:qp-pyth}
For the objective $c^\top x+\tfrac12x^\top Gx+\varepsilon\varphi(x)$ with $G\succeq0$, the same
computation gives $\rho\varepsilon(\nabla\varphi(u)-\nabla\varphi(p))\in G(x_\varepsilon-u)+\im A^\top$ for
$u=x_{\rho\varepsilon}$, so
\[
D_\varphi(x_\varepsilon,p)=D_\varphi(x_\varepsilon,u)+D_\varphi(u,p)
+\frac{(x_\varepsilon-u)^\top G(x_\varepsilon-u)}{\rho\varepsilon}.
\]
This is the optimization form of the inequality \eqref{eq:mono}, which is all that the monotone setting
provides.
\end{remark}

\begin{remark}[Short steps and long steps]\label{rem:budget}
For $\rho=1-\delta$ the budget in \autoref{cor:barrier} is $\nu\delta^2/2+O(\nu\delta^3)$. For
self-concordant barriers Newton's method recenters from a sufficiently small constant budget, which
corresponds to steps $\delta=\Theta(1/\sqrt\nu)$ and the classical $O(\sqrt\nu\log(1/\varepsilon))$
iteration bound \cite{NN94}; the solver of \autoref{thm:blackbox} tolerates a budget of order $n=\nu$ for
the logarithmic barrier, which corresponds to $\delta=\Theta(1)$.
\end{remark}

\section{The central path as a flow on the Grassmannian}\label{sec:grass}

This appendix is not used in the proofs either. It records a way to look at the long step for LP in
which the data disappear. Once an LP is written in the units of a centre, nothing is left of
$A$, $b$ and $c$ but one subspace, and a step along the central path replaces this subspace by another
one. So the central path is a curve in the space of subspaces, and the proposition below shows that it
follows a differential equation with no free parameter. The velocity of the flow is the vector of
exponents of \autoref{prop:exponents}, so the question how well a frame can predict a step is a question
about this one flow.

At a centre of an LP, the frame $d=x$ reduces the data $(A,b,c)$ to the subspace $L=\ker(AX)$: the
scaled problem is $\min\{\one^\top\xi:\xi\in(\one+L)\cap\R^n_{\ge0}\}$ with centre $\xi=\one$. The
rest of the central path depends only on $L$, and is an autonomous flow on the Grassmannian.

\begin{proposition}\label{prop:grass}
Let $x(\tau)$ be the central path of an LP with a strictly feasible primal--dual pair and constraint matrix
$A$ of full row rank, and let $\Pi(t)$ be the orthogonal projection onto $\ker(AX(e^{-t}))$. Then
\[
\dot\Pi=\big[\Pi,\big[\Pi,\diag(\Pi\one)\big]\big].
\]
\end{proposition}
\begin{proof}
Write $u=\log x$, $v=\log s$ and differentiate $u+v=-t\one$: $\dot u+\dot v=-\one$. Because
$X\dot u\in\ker A$ we have $\dot u\in L=\ker(AX)$, and because $S\dot v\in\im A^\top$ and $S=e^{-t}X^{-1}$ we
have $\dot v\in X\im A^\top=L^\perp$. Thus $\dot u=-\Pi\one$ (in agreement with \autoref{prop:exponents}).
The subspace moves as $L(t+\delta)=X(t+\delta)^{-1}X(t)L(t)$, that is, with generator
$V=-\diag(\dot u)=\diag(\Pi\one)$. If the columns of $B$ span a subspace and $\dot B=VB$ with $V$
symmetric, differentiating $\Pi=B(B^\top B)^{-1}B^\top$ gives
$\dot\Pi=V\Pi+\Pi V-2\Pi V\Pi=[\Pi,[\Pi,V]]$.
\end{proof}

An exact step of \cite{JKZ26} is the time-$\log(1/0.9)$ map of this flow, $L\mapsto\xi^{-1}L$ with
$\xi\in(\one+L)\cap\rho(\one+L^\perp)^{-1}$. Stationary points include the subspaces that split into
coordinate blocks on each of which $\one$ lies in $L$ or in $L^\perp$; these correspond to the layered
structures of \cite{VY96}.

\bibliographystyle{alpha}
\bibliography{refs}
\end{document}